\documentclass[11pt,a4paper,twoside]{article}
\usepackage{amsmath,amsthm,amssymb,mathtools}
\IfFileExists{ts1cmr.fd}{}{\DeclareFontSubstitution{TS1}{lmr}{m}{n}}
\usepackage{geometry,fancyhdr,booktabs,tikz}
\usetikzlibrary{decorations.markings}
\usepackage[colorlinks=true,linkcolor=black,citecolor=black,urlcolor=black,
  bookmarksnumbered=true,hyperfootnotes=false]{hyperref}
\hypersetup{pdftitle={Bellissard's Conjecture and the Dry Ten Martini Problem for the Critical Almost Mathieu Operator},
pdfauthor={W. Y. Liu, Yiran Lv, Yanhui Qu, Pengyu Wang},
pdfsubject={Hausdorff dimension and gap opening for the critical almost Mathieu operator},
pdfkeywords={Bellissard's conjecture, Dry Ten Martini problem, almost Mathieu operator, Hausdorff dimension, Gauss map, gap heights, comb domains}}
\allowdisplaybreaks[2]
\makeatletter
\renewcommand\section{\@startsection{section}{1}{\z@}%
 {-3.0ex\@plus-0.6ex\@minus-.2ex}{1.55ex\@plus.2ex}{\centering\normalfont\large\scshape}}
\renewcommand\subsection{\@startsection{subsection}{2}{\z@}%
 {-2.7ex\@plus-.6ex\@minus-.2ex}{.8ex\@plus.2ex}{\normalfont\normalsize\bfseries}}
\renewcommand\@seccntformat[1]{\csname the#1\endcsname.\enspace}
\makeatother
\newtheoremstyle{main}{8pt plus 2pt minus 1pt}{8pt plus 2pt minus 1pt}{\itshape}{}{\bfseries}{.}{.45em}{}
\theoremstyle{main}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{proposition}[theorem]{Proposition}
\newtheorem*{bellcor}{Corollary}
\newtheorem*{kappaconjecture}{Conjecture}
\theoremstyle{definition}

\newtheorem*{remark}{Remark}
\newtheorem*{kappaquestion}{Question}
\newtheorem*{qcdefinition}{Definition}
\numberwithin{equation}{section}
\newcommand{\HH}{\mathbb H}
\newcommand{\RR}{\mathbb R}
\newcommand{\ZZ}{\mathbb Z}
\newcommand{\DD}{\dim_{\rm H}}
\newcommand{\dist}{\operatorname{dist}}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\dd}{\,d}
\newcommand{\arxivlink}[1]{\href{https://arxiv.org/abs/#1}{\texttt{arXiv:#1}}}
\newlength{\DiagramWidth}
\newlength{\DiagramHeight}
\makeatletter
\long\def\@makecaption#1#2{%
  \vskip6pt\noindent\makebox[\linewidth][c]{%
  \parbox{\DiagramWidth}{\small\textbf{#1.}\enspace#2}}\par}
\newenvironment{fixedfigure}
  {\par\addvspace{\intextsep}\noindent\begin{minipage}{\linewidth}\def\@captype{figure}}
  {\end{minipage}\par\addvspace{\intextsep}}
\makeatother
\definecolor{FigInk}{RGB}{40,59,77}
\definecolor{FigBlue}{RGB}{18,88,161}
\definecolor{FigOrange}{RGB}{185,72,13}
\definecolor{FigGreen}{RGB}{0,108,84}
\colorlet{FigGray}{FigInk!62}
\colorlet{FigWash}{FigBlue!9}
\colorlet{FigWarm}{FigOrange!9}
\tikzset{
  paper diagram/.style={x=1cm,y=1cm,>=stealth,font=\footnotesize,
    line cap=round,line join=round,color=FigInk,
    every node/.style={inner sep=1.5pt}},
  paper axis/.style={draw=FigInk!80,line width=.48pt},
  paper tick/.style={font=\scriptsize,text=FigInk,inner sep=1.5pt},
  paper guide/.style={draw=FigGray,line width=.46pt,densely dashed},
  paper slit/.style={draw=FigGray,line width=.85pt,line cap=butt},
  paper arrow/.style={draw=FigInk,line width=.75pt,->},
  paper graph/.style={draw=FigBlue,line width=.9pt},
  paper edge/.style={draw=FigBlue,line width=1.05pt},
  paper domain/.style={fill=FigWash,draw=FigBlue,line width=.85pt},
  paper point/.style={fill=FigGreen,draw=white,line width=.35pt},
  paper focus/.style={fill=FigOrange,draw=white,line width=.4pt},
  paper hole/.style={fill=white,line width=.85pt}
}
\newsavebox{\DiagramBox}
\newenvironment{paperdiagram}
  {\begin{lrbox}{\DiagramBox}\ignorespaces}
  {\unskip\end{lrbox}%
   \typeout{Diagram size: \the\wd\DiagramBox\space by
      \the\dimexpr\ht\DiagramBox+\dp\DiagramBox\relax}%
   \noindent\makebox[\linewidth][c]{%
      \vbox to \DiagramHeight{\vfil
        \hbox to \DiagramWidth{\hfil\usebox{\DiagramBox}\hfil}%
      \vfil}}\par}

\begin{document}
\thispagestyle{plain}
\begin{center}
{\Large\bfseries Bellissard's Conjecture and the Dry Ten Martini Problem\\[3pt]
 for the Critical Almost Mathieu Operator\par}
\vspace{11pt}
{\normalsize\scshape W.~Y. Liu,\quad Yiran Lv,\quad Yanhui Qu\quad and\quad Pengyu Wang\par}
\end{center}
\medskip
\begingroup\small
\begin{list}{}{\setlength{\leftmargin}{7mm}\setlength{\rightmargin}{7mm}}
\item\relax
\textsc{Abstract.}
We prove Bellissard's conjecture for the critical almost Mathieu operator.
There is a constant $\kappa\in(0,1/2]$ such that the spectrum $\Sigma_\alpha$
has Hausdorff dimension $\kappa$ for Lebesgue almost every frequency $\alpha$.
We also give a new proof of the Dry Ten Martini theorem at criticality.
For every irrational $\alpha$ and every nonzero integer $k$, there is an
open spectral gap on which the integrated density of states equals $\{k\alpha\}$.
Both proofs rest on a comparison of gap heights at $\alpha$ and
$\alpha/(1+\alpha)$. We interlace the absolute critical values of two
Chambers polynomials at rational approximants and pass to the limit at
each fixed label. For each irrational frequency, the heights are
nonincreasing in the absolute value of the label. The infinitely many
bounded gaps have labels of arbitrarily large absolute value. Thus
every nonzero label has positive height. The same comparison yields a summability
estimate for the errors in matching rescaled slit heights. This allows us to use local
quasiconformal maps between the associated comb domains to prove that
$\DD\Sigma_\alpha$ depends only on the continued fraction tail of $\alpha$.
Ergodicity of the Gauss map gives almost sure constancy, and known
dimension bounds give the stated range of $\kappa$.

\end{list}
\endgroup
\begingroup
\renewcommand\thefootnote{}
\footnotetext{\textit{Date.} 15 December 2026. Revised 23 December 2026.\par
}
\endgroup

\section{Introduction}\label{intro}

\subsection{Background and main results}

The almost Mathieu operator (AMO) arises in the study of an electron
moving on a two-dimensional lattice in a uniform magnetic field
\cite{Peierls,Harper}. It acts on $\ell^2(\ZZ)$ by
\begin{equation}\label{eq:amo}
 (H_{\lambda,\alpha,\theta}u)_n
 =u_{n+1}+u_{n-1}+2\lambda\cos(2\pi(n\alpha+\theta))u_n,\qquad n\in\ZZ .
\end{equation}
Here $\lambda>0$ is the coupling constant, $\alpha$ is the frequency and
$\theta\in\mathbb T\coloneqq\RR/\ZZ$ is the phase.
In the magnetic model, $\alpha$ is the flux through a unit cell in
units of the flux quantum. For a description of the Hofstadter
butterfly we refer to Bellissard's survey~\cite{Bellissard}.

Write $\mathcal I\coloneqq[0,1]\setminus\mathbb Q$.
For $\alpha\in\mathcal I$, the operators corresponding to the phases
$\theta+m\alpha$, $m\in\ZZ$, are unitarily equivalent. Since these phases
are dense in $\mathbb T$ and
\[
 d_{\rm H}\big(\sigma(H_{\lambda,\alpha,\theta}),
               \sigma(H_{\lambda,\alpha,\theta'})\big)
 \le \|H_{\lambda,\alpha,\theta}-H_{\lambda,\alpha,\theta'}\|
 \le 4\pi\lambda\,\dist_{\mathbb T}(\theta,\theta'),
\]
the spectrum is independent of $\theta$. Here the first inequality
follows by applying the resolvent identity to self-adjoint operators.
Denote the common spectrum by
$\Sigma_{\lambda,\alpha}$. We consider the case $\lambda=1$ and write
\[
 \Sigma_\alpha\coloneqq\Sigma_{1,\alpha},\qquad
 D(\alpha)\coloneqq\DD\Sigma_\alpha .
\]

We are interested in two questions about $\Sigma_\alpha$. How does
$D(\alpha)$ depend on $\alpha$? Is every label allowed by the gap
labelling theorem realized by an open gap? We begin with the dimension
question and return to the second one in Section~\ref{sec:dry}.

The equation $H_{1,\alpha,\theta}u=Eu$ is also known as Harper's
equation. Helffer and Sj\"ostrand~\cite{HS} studied
its spectrum by semiclassical methods. Another approach is to replace
$\alpha$ by its continued fraction convergents $p_n/q_n$ and study
the bands of the corresponding periodic operators~\cite{AvMS,Last}.
At a rational frequency one takes the union of the spectra over all
phases. In Section~\ref{sec:fin4} we follow a fixed gap label along
arbitrary sequences of rational frequencies tending to $\alpha$.

Using periodic approximation, Last~\cite{Last} proved that
$\Sigma_\alpha$ has zero Lebesgue measure whenever the partial quotients
of $\alpha$ are unbounded. Avila and Krikorian~\cite{AK} settled the
remaining case of bounded type. See also \cite[Theorem~1.2]{BJK}.
Since $\Sigma_\alpha$ has no isolated points (see Section~2.1), it is
a Cantor set for every $\alpha\in\mathcal I$.

Early numerical and heuristic arguments suggested that the box
dimension of $\Sigma_\alpha$ might be $1/2$ for almost every $\alpha$
(see \cite[p.~2 of the preprint]{LS} and \cite[Section~1.1]{QW}).
For $\alpha=(\sqrt5-1)/2$, Wilkinson and Austin~\cite{WA} obtained
a numerical value of about $0.498$ and conjectured that the box
dimension is strictly less than $1/2$ for every irrational $\alpha$.

For some frequencies the Hausdorff dimension and the upper box
dimension $\overline{\dim}_{\rm B}$ of the same spectrum take the
extreme values $0$ and $1$, respectively. Indeed, if
\[
                 \limsup_{n\to\infty}\frac{\log q_{n+1}}{q_n}>0,
\]
then $D(\alpha)=0$ by Avila, Last, Shamis and Zhou~\cite[Theorem~1(1)]{ALSZ},
whereas $\overline{\dim}_{\rm B}\Sigma_\alpha=1$ by Jitomirskaya and
Zhang~\cite[Theorem~4]{JZ}. Earlier, Last and Shamis~\cite[Theorem~1]{LS}
had shown that $D(\alpha)=0$ on a dense $G_\delta$ set.

Last~\cite{Last} proved that $D(\alpha)\le 1/2$ if $q_{n+1}>q_n^4$
for infinitely many $n$. Becker, Jitomirskaya and
Krasovsky~\cite[Theorem~1.1]{BJK} established this bound for every
$\alpha\in\mathcal I$.
They also obtained the bound $\overline{\dim}_{\rm B}\Sigma_\alpha
\le 1/2$ for Lebesgue almost every $\alpha$~\cite[Theorem~1.2]{BJKbox}.

What is known about lower bounds? Helffer, Liu, Qu and
Zhou~\cite[Theorem~1.1]{HLQZ} proved that the set of frequencies for
which $D(\alpha)>0$ is dense and has positive Hausdorff dimension.
In \cite[Theorem~1.3]{HLQZsmall} they further showed that for any
$0<\delta<1$ there is a dense set $F_\delta\subset\mathcal I$ of
positive Hausdorff dimension such that
\[
              0<D(\alpha)\le\overline{\dim}_{\rm B}\Sigma_\alpha\le\delta,
              \qquad \alpha\in F_\delta .
\]
Thus the positive values of
$D(\alpha)$ can be arbitrarily small. On the other hand, Qu and
Wang~\cite[Theorem~1.1]{QW} proved that there is an absolute constant
$d_0>0$ such that $D(\alpha)\ge d_0$ for Lebesgue almost every $\alpha$.

Do almost all frequencies give the same Hausdorff dimension?
Bellissard conjectured that they do. We shall first address a
more precise question. Changing the first partial quotient of
$\alpha$ changes every convergent $p_n/q_n$ with $n\ge1$. Does it
also change $D(\alpha)$?

Let $G$ be the Gauss map on $\mathcal I$. Namely, for
$\alpha=[0;a_1,a_2,\ldots]$,
\[
 G\alpha\coloneqq\{1/\alpha\}=[0;a_2,a_3,\ldots],
 \qquad \{x\}\coloneqq x-\lfloor x\rfloor .
\]
We say that $\alpha$ and $\alpha'$ have a common tail if
$G^m\alpha=G^n\alpha'$ for some $m,n\ge0$. Here $m$ and $n$ need not
be equal. The following formulation of Bellissard's conjecture in
terms of continued fractions is recorded in \cite[p.~2]{BJK}.

\begin{theorem}[Tail invariance]\label{th:tail}
For any $\alpha\in\mathcal I$, we have $D(G\alpha)=D(\alpha)$.
Equivalently, if $\alpha,\alpha'\in\mathcal I$ have a common tail, then
$D(\alpha)=D(\alpha')$. Consequently there exists a constant $\kappa$
such that $D(\alpha)=\kappa$ for Lebesgue almost every $\alpha\in\mathcal I$.
\end{theorem}

\pagebreak[2]
As an immediate consequence we obtain the following assertion of
Bellissard, communicated to Last around 1995 (see \cite[p.~2 of the preprint]{LS}).

\begin{bellcor}[Bellissard's conjecture]
There exists a constant $\kappa\in(0,1/2]$ such that
\[
             \DD\Sigma_\alpha=\kappa
       \quad\text{for Lebesgue almost every }\alpha\in\mathcal I .
\]
\end{bellcor}

\begin{proof}
Let $X$ be the full measure set in Theorem~\ref{th:tail} and
let $X_0$ be the full measure set on which the lower bound in
\cite[Theorem~1.1]{QW} holds. By \cite[Theorem~1.1]{BJK},
for every $\alpha\in X\cap X_0$ we have
\[
             0<d_0\le D(\alpha)=\kappa\le 1/2.
\]
The almost sure assertion follows since $X\cap X_0$ has full measure.
\end{proof}

\begin{remark}
The value of $\kappa$ is not determined here. For a given $\alpha$,
there are only countably many frequencies having a common tail with
$\alpha$. Thus almost sure constancy alone gives no information on such
a class. For example, by the first assertion of Theorem~\ref{th:tail},
for any integers $j,k\ge1$,
\[
 D([0;j,k,1,1,\ldots])=D([0;k,1,1,\ldots])
     =D\bigl((\sqrt5-1)/2\bigr).
\]
\end{remark}

Now we fix the frequency and consider the dimension of a part of the
spectrum. Our second result is as follows.

\begin{theorem}[Local Hausdorff dimension]\label{th:local}
Let $\alpha\in\mathcal I$. For any open interval $J$ with
$J\cap\Sigma_\alpha\ne\varnothing$, we have
\[
                     \DD(\Sigma_\alpha\cap J)=D(\alpha).
\]
Equivalently, every nonempty relatively open subset of $\Sigma_\alpha$
has Hausdorff dimension $D(\alpha)$.
\end{theorem}

Indeed, any nonempty relatively open set contains some nonempty
$\Sigma_\alpha\cap J$ and is contained in $\Sigma_\alpha$.
In particular, for any $E\in\Sigma_\alpha$, the local Hausdorff dimension
$\lim_{\delta\downarrow0}\DD(\Sigma_\alpha\cap(E-\delta,E+\delta))$
exists and is equal to $D(\alpha)$.

\subsection{Gap heights and the comparison theorem}

To explain the relation between the above two results, we introduce
the height of a spectral gap. We shall also use rational approximations
of the frequency. For this reason, for any $x\in\RR$ we set
\[
 \Sigma_x\coloneqq\bigcup_{\theta\in\mathbb T}\sigma(H_{1,x,\theta}).
\]
Denote by $\mathcal N_x$ the density of states measure (DOS) defined by
\begin{equation}\label{eq:dos}
 \int f\dd\mathcal N_x\coloneqq
 \int_{\mathbb T}\langle\delta_0,f(H_{1,x,\theta})\delta_0\rangle\dd\theta,
 \qquad f\in C([-4,4]),
\end{equation}
where $\{\delta_n:n\in\ZZ\}$ is the standard basis of $\ell^2(\ZZ)$.
We shall see that $\supp\mathcal N_x=\Sigma_x$. Define
\begin{equation}\label{eq:pot}
 N_x(E)\coloneqq\mathcal N_x((-\infty,E]),\qquad
 g_x(z)\coloneqq\int\log|z-t|\dd\mathcal N_x(t).
\end{equation}
We call $N_x(E)$ the rank of $E$. The rank is constant on each gap.

Let $\alpha\in\mathcal I$. By Lemma~\ref{lem:levels}, for each bounded gap there
exists a unique $k\in\ZZ\setminus\{0\}$ such that its rank is $\{k\alpha\}$.
We call $k$ the label of the gap. Conversely, for any $k\ne0$, let
\begin{equation}\label{eq:h}
 h_{\alpha,k}\coloneqq\max\{g_\alpha(E):N_\alpha(E)=\{k\alpha\}\}.
\end{equation}
This definition makes sense even if the gap corresponding to $k$ is
closed. Indeed, in this case the level set consists of one spectral point
and $h_{\alpha,k}=0$. If the gap is open, the maximum is attained at a
unique point in the gap and is positive. By symmetry,
$h_{\alpha,k}=h_{\alpha,-k}$.

The reason for considering the height is the following. Under the change
of coordinates introduced in Section~2.2, the two endpoints of a gap are
mapped to the same point on the real axis. The gap itself gives rise to
a vertical slit. The position of the slit is determined by the rank,
and its length is exactly the quantity in \eqref{eq:h}. Thus we can
compare two such domains by comparing the heights at corresponding ranks.

For $\alpha\in\mathcal I$ define
\begin{equation}\label{eq:S}
 \beta\coloneqq S\alpha\coloneqq\frac{\alpha}{1+\alpha},\qquad
 1-\beta=\frac1{1+\alpha},\qquad
 \ell_k\coloneqq k+\lfloor k\alpha\rfloor \quad(k\ge1).
\end{equation}
Our main technical result is the following.

\begin{theorem}[Ordering and comparison of gap heights]\label{th:heights}
For any $\alpha\in\mathcal I$, the sequence $(h_{\alpha,k})_{k\ge1}$
is nonincreasing. Moreover, with the notation in \eqref{eq:S}, for any
$k\ge1$ we have
\begin{equation}\label{eq:heights}
 \frac{h_{\beta,\ell_k+1}}{1-\beta}
       \le h_{\alpha,k}\le
 \frac{h_{\beta,\ell_k}}{1-\beta}.
\end{equation}
\end{theorem}

We point out that the two inequalities in \eqref{eq:heights} play
different roles even for $k=1$. Consider $T(u)=\beta+(1-\beta)u$.
At frequency $\alpha$, the ranks $\alpha$ and $1-\alpha$ correspond
to the labels $1$ and $-1$, respectively. Since
\[
           T(\alpha)=2\beta,\qquad T(1-\alpha)=1-\beta,
\]
the corresponding labels at frequency $\beta$ are $2$ and $-1$.
As $\ell_1=1$, the rescaled heights at these two labels give precisely
the lower and upper bounds for $h_{\alpha,1}$ in \eqref{eq:heights}.

\subsection{The Dry Ten Martini problem at criticality}\label{sec:dry}

The Ten Martini theorem of Avila and Jitomirskaya~\cite{AJ} says that
$\Sigma_{\lambda,\alpha}$ is a Cantor set for every $\lambda>0$ and
every irrational $\alpha$. In particular, gaps accumulate at every
spectral point. This leaves open a more precise question. Given a
nonzero integer $k$, must there be a gap on which the integrated
density of states takes the prescribed value $\{k\alpha\}$?
This is the \emph{Dry Ten Martini problem}.

Avila, You and Zhou~\cite[Theorem~1.1]{AYZnc} proved the dry statement
for all positive noncritical couplings. The critical case requires
a separate argument, since an open gap may in principle collapse as
$\lambda\to1$. Borgnia and Faust~\cite[Theorem~1.5]{Borgnia} give a
proof for all nonzero couplings by studying the height at a fixed label
as the coupling varies. Avila, You and Zhou gave a new dynamical proof
of the Dry Ten Martini problem~\cite{AYZ}.
Here we give a different proof at $\lambda=1$.

\begin{theorem}[Dry Ten Martini theorem at criticality]\label{th:dry}
For every $\alpha\in\mathcal I$ and every $k\in\ZZ\setminus\{0\}$,
the critical almost Mathieu operator has an open gap of label $k$.
More precisely,
\[
  \{E:N_\alpha(E)=\{k\alpha\}\}=[E_k^-,E_k^+],
  \qquad E_k^-<E_k^+,
\]
and $(E_k^-,E_k^+)$ is a bounded component of $\RR\setminus\Sigma_\alpha$.
Equivalently, $h_{\alpha,k}>0$ for all $k\ne0$.
\end{theorem}

Together with gap labelling, Theorem~\ref{th:dry} gives a bijection
between $\ZZ\setminus\{0\}$ and the bounded gaps of $\Sigma_\alpha$.
The key point is that Theorem~\ref{th:heights} orders the heights
\emph{at fixed frequency and fixed coupling}. If one label $k$ were
missing, every label $m$ with $|m|\ge |k|$ would be missing as well.
Thus, under this ordering, infinitely many open gaps force every
allowed label to occur. We give the proof in
\hyperlink{proof-dry}{Section~\ref*{sec:ordering}}.

\subsection{Proof strategy and notation}

Let us explain the main ideas of the proof. We first assume Theorem~\ref{th:heights}
and prove Theorems~\ref{th:tail} and~\ref{th:local} in Section~3
using the preliminary results of Section~2. The two arguments share
Proposition~\ref{prop:rankintervals}. In Section~3.4 reflection in
the energy variable will allow us to prove Theorem~\ref{th:tail}
directly, without using Theorem~\ref{th:local}. We then devote
Sections~4--6 to the proof of Theorem~\ref{th:heights}.

\smallskip\noindent
\textit{(i) From the heights to the dimensions.}
For fixed $\alpha$, we translate the ranks by $m\alpha$ modulo one.
On each interval of continuity the label $k$ is changed to $k+m$.
By the monotonicity in Theorem~\ref{th:heights}, the sequence of the $s$th powers
of the heights has bounded variation for every $s>0$.
For the change of frequency $\alpha\mapsto S\alpha$ we use the map $T$
defined above. We pair the labels $k$ and $-k$. By \eqref{eq:heights},
$h_{\alpha,k}^s$ lies between the two rescaled powers at the corresponding
labels. It therefore cancels in the sum of the two absolute differences,
and the resulting series is bounded by a telescoping series.

In either case we are led to Proposition~\ref{prop:rankintervals}. The difficulty in its proof
is that the affine map matching the ranks need not send one comb into
the other. We increase its vertical scale by a factor slightly larger
than one. Combining the summability estimate with the inverse bound
in Lemma~\ref{lem:comb}, we cover the preimages of the remaining slit
segments by disks whose radii are summable to every positive power. A further small deformation allows us to compare the boundary
values outside a set of Hausdorff dimension zero.

\smallskip\noindent
\textit{(ii) From rational frequencies to irrational frequencies.}
Take a reduced fraction $r/p$ close to $\alpha$, with $p$ even, and put
$q=p+r$. We compare the absolute critical values of the Chambers
polynomials at $r/p$ and $p/q$. The use of $p/q$ is convenient for
the transfer matrices, whereas the equivalent frequency $r/q$ is
convenient for the labels. At frequency $r/q$, the indices $j$ and
$j+r$ correspond to consecutive labels modulo $q$ whenever $1\le j<p$. Lemma~\ref{f:lim} allows
us to pass to the limit at a fixed label. We obtain \eqref{eq:heights}
first and deduce the monotonicity by reflection. Section~\ref{sec:ordering}
then proves Theorem~\ref{th:dry}. The dimension arguments in Section~3
use Theorem~\ref{th:heights} directly and do not require gap opening.

\smallskip\noindent
\textit{(iii) The finite comparison.}
We introduce a two-variable trace $\mathcal P(y,\tau)$. After rescaling
$y$, we recover $P_{r/p}$ as $\tau\downarrow0$. On an energy curve
$(Y(E),\tau(E))$ the same trace equals $P_{p/q}(2E)$.
For each fixed $\tau>0$ we locate the zeros of $y\mapsto\mathcal P(y,\tau)$
and the unique maximum of its absolute value between consecutive zeros.
Section~\ref{sec:angular} tracks the zeros $y_j(\tau)$ and the peak values
$H_j(\tau)$ as $\tau$ varies. Section~\ref{sec:energycurve} constructs
the curve using the monodromy matrix of Buslaev and Fedotov~\cite{BF}.

The two speed estimates make each difference $Y(E)-y_j(\tau(E))$
strictly increasing, so the curve meets each zero branch at most once.
The trace identity and the intermediate value theorem rule out skipped
indices. The central zero fixes the indexing. Between consecutive zeros
the curve also meets the continuous graph of the angular maximizer.
This gives a lower bound for the corresponding energy peak, while
the angular maximum gives an upper bound throughout the interval.
For $1\le k<p/2$ and $1\le j<p$ with $j\equiv kr\pmod p$,
$H_j$ and $H_{p-j}$ have the same limit at $0+$. The former is
strictly increasing and the latter strictly decreasing. Using the lower
bound at index $j$ and the upper bound at index $p-j$ gives \eqref{f:ineq}.

\smallskip
We collect the main notation below. In $\Sigma_x$, $N_x$ and $g_x$,
the subscript $x$ denotes a frequency. In Section~4, $x$ denotes energy
and we write the rational frequencies explicitly.

\begin{center}\small
\renewcommand{\arraystretch}{1.10}
\begin{tabular}{@{}p{.255\linewidth}p{.70\linewidth}@{}}
\toprule
Notation & Meaning\\
\midrule
$\mathcal N_x,N_x,g_x$ & DOS, distribution function and logarithmic potential\\
$F_\alpha,\Phi_\alpha,\Omega_\alpha$ & Logarithmic integral, comb map and its image\\
$h_\alpha(u),h_{\alpha,k}$ & Height at rank $u$ and at rank $\{k\alpha\}$\\
$\beta,1-\beta,\ell_k$ & Frequency, scale and index in \eqref{eq:S}\\
$T,\Sigma_\gamma(I)$ & Affine map on ranks and spectral set over $I$\\
$P_{a/b},C_{a/b,j}$ & Chambers polynomial and absolute critical value after zero $j$\\
$\mu_{a/b},\widehat N_{a/b}$ & Normalized counting measure of the zeros and its distribution function\\
$T_{a/b},M(z),K(\theta)$ & Period transfer matrix, monodromy matrix and auxiliary matrix (\S5)\\
$\omega,\tau,y_j(\tau)$ & Angle $\pi r/p$, deformation parameter and angular zero\\
\bottomrule
\end{tabular}
\end{center}

\subsection{The value of the Bellissard constant}\label{sec:value}

Theorem~\ref{th:tail} shows that the dimension is almost surely constant.
The ergodic argument leaves the value of this constant undetermined.

\begin{kappaquestion}
Is there an explicit formula for the almost sure Hausdorff dimension
$\kappa$ of the critical almost Mathieu spectrum?
\end{kappaquestion}

Numerical calculations with rational approximants suggest that
\[
                         \kappa\approx 0.44399 .
\]
For a reduced fraction $a/b\in(0,1)$ consider the sum
\[
 Z_{a/b}(s)=\sum_{P_{a/b}(E)=0}\bigl|P'_{a/b}(E)\bigr|^{-s},
 \qquad s>0,
\]
where $P_{a/b}$ is the Chambers polynomial in \eqref{f:Ch}.
As a numerical proxy for $\kappa$, we estimate a zero of a weighted
average of differences of $\log Z_{a/b}(s)$ along continued fraction
expansions. We use secant interpolation at $s=0.4439$ and $s=0.4440$,
with sampling for denominators above $512$ and extrapolation up to a
denominator cutoff of $2048$. The estimate lies about $4.5\times10^{-4}$
below $4/9$. We do not prove convergence of this numerical procedure
to $\kappa$ or give a rigorous error bound. The sign of $4/9-\kappa$
therefore remains open.

\begin{kappaconjecture}
The Bellissard constant satisfies $\kappa<4/9$.
\end{kappaconjecture}

\subsection{Related work and use of AI}\label{sec:ai}

We obtained the first draft around two weeks ago. While preparing
the manuscript, we learned of Xiarui Zhan's work on Bellissard's
conjecture~\cite{Zhan}. The two approaches are quite different.
Our approach also gives a new proof of the celebrated Dry Ten Martini
theorem at criticality.

We used AI in an essential way, guided by two key ideas.
The first was to use comb domains as a bridge to compare the Hausdorff
dimensions of spectra. This idea dates back to a conversation between
the third author and Professor Kotani in 2015. The second was to seek
a quasi-bi-Lipschitz equivalence between the two spectra $\Sigma_\alpha$
and $\Sigma_{G(\alpha)}$. This idea was inspired by the third author's
joint work with Jie Cao on Sturmian Hamiltonians~\cite{CQ}. It led us
to the local quasiconformal comparisons in Section~\ref{sec:rankdimension},
which suffice to prove equality of Hausdorff dimensions.

\clearpage
\section{The density of states and the logarithmic coordinate}\label{sec:log}

\subsection{The density of states and its level sets}

In this subsection we collect some properties of $\mathcal N_x$, $N_x$
and $g_x$. Since both rational and irrational frequencies occur in
Section~4, we specify where the irrationality is needed.

Let $(Cu)_n=(-1)^nu_n$ and $(U_ju)_n=u_{n+j}$. Both operators
are unitary. Conjugation by $C$ changes the sign of the two shifts,
and a translation of the phase by half a period changes the sign of
the potential. Hence
\[
 CH_{1,x,\theta+1/2}C^{-1}=-H_{1,x,\theta},\qquad
 U_jH_{1,x,\theta}U_j^{-1}=H_{1,x,\theta+jx}.
\]
Since $C\delta_0=\delta_0$, by first replacing $\theta$ by $\theta+1/2$
in \eqref{eq:dos} we get
\[
 \int f(t)\dd\mathcal N_x(t)
 =\int_{\mathbb T}\langle\delta_0,f(-H_{1,x,\theta})\delta_0\rangle\dd\theta
 =\int f(-t)\dd\mathcal N_x(t).
\]
Thus $\mathcal N_x$ is symmetric. Moreover,
$H_{1,1-x,\theta}=H_{1,x,-\theta}$. Consequently
$\Sigma_{1-x}=\Sigma_x$ and $\mathcal N_{1-x}=\mathcal N_x$.

We claim that $\supp\mathcal N_x=\Sigma_x$. Indeed, the union defining
$\Sigma_x$ is compact by norm continuity in $\theta$ and compactness of
$\mathbb T$. If an open interval $J$ is disjoint from $\Sigma_x$, then
$f(H_{1,x,\theta})=0$ for any $f\in C_c(J)$ and any $\theta$.
It follows that $\mathcal N_x(J)=0$. Conversely, let
$E\in\sigma(H_{1,x,\theta_0})\cap J$. Take $0\le f\in C_c(J)$ with
$f(E)>0$. Then $A\coloneqq f(H_{1,x,\theta_0})$ is a nonzero positive
operator. There exists $j\in\ZZ$ such that
$\langle\delta_j,A\delta_j\rangle>0$, since otherwise
$A^{1/2}\delta_j=0$ for all $j$. By covariance,
\[
 \langle\delta_0,f(H_{1,x,\theta_0+jx})\delta_0\rangle
 =\langle\delta_j,A\delta_j\rangle>0.
\]
The integrand in \eqref{eq:dos} is therefore positive near
$\theta_0+jx$ by continuity, so $\mathcal N_x(J)>0$.

\smallskip\noindent
\textit{The Thouless formula.}
Let $L_x(E)$ denote the phase-averaged Lyapunov exponent of
\eqref{eq:amo} at $\lambda=1$. More precisely, put
\[
 A_E(t)\coloneqq\begin{pmatrix}E-2\cos t&-1\\1&0\end{pmatrix},\qquad
 M_n(E,x,\theta)\coloneqq
 A_E(2\pi(\theta+(n-1)x))\cdots A_E(2\pi\theta).
\]
Then
\[
 L_x(E)\coloneqq\lim_{n\to\infty}\frac1n
           \int_{\mathbb T}\log\|M_n(E,x,\theta)\|\dd\theta ,
\]
where the limit exists by subadditivity. The hopping coefficients are one.
The identity relating $L_x$ to the logarithmic potential of the DOS
goes back to Thouless~\cite{Thouless}. Avron and Simon
\cite[Theorem~4.4 and the first remark following it, p.~384]{AvronSimon}
proved an almost-everywhere version. We need the ergodic Thouless
formula at every energy, as stated in
\cite[Theorem~3.16, p.~1703]{Damanik}. Averaging this formula over
the ergodic components gives
\begin{equation}\label{eq:zero}
 g_x(E)=\int\log|E-t|\dd\mathcal N_x(t)=L_x(E)\ge0
               \qquad(x,E\in\RR).
\end{equation}
The inequality follows from $\det M_n=1$.

For irrational $x$ the rotation is ergodic, so the formula applies directly.
For $x=a/b$ in lowest terms, apply the same formula on each orbit
with the ergodic probability measure
$\mu_\theta=b^{-1}\sum_{j=0}^{b-1}\delta_{\theta+jx}$, and integrate
in $\theta$. Indeed, $\int_{\mathbb T}\mu_\theta\dd\theta$ is Lebesgue
measure, so the orbit DOS measures average to $\mathcal N_x$ by
\eqref{eq:dos}. On the potential side apply Tonelli's theorem to
$\log(|E|+5)-\log|E-t|$, and on the Lyapunov side use dominated
convergence, since $0\le n^{-1}\log\|M_n\|\le\log(|E|+4)$.

Now let $\alpha\in\mathcal I$. Bourgain and Jitomirskaya
\cite[Corollary~2]{BJ} use the sampling function $\lambda\cos(2\pi\theta)$,
so our critical coupling corresponds to $\lambda=2$ in their notation.
Their result gives
\[
                g_\alpha(E)=L_\alpha(E)=0,\qquad E\in\Sigma_\alpha.
\]
We use this last assertion only for irrational frequencies.

\smallskip\noindent
\textit{The level sets of $N_x$.}
Since $g_x(E)$ is finite for each real $E$, $\mathcal N_x$ has no
atoms. Hence $N_x$ is continuous. An isolated point of
$\Sigma_x=\supp\mathcal N_x$ would be an atom of $\mathcal N_x$.
Thus $\Sigma_x$ has no isolated points. For $0<u<1$, $N_x^{-1}(u)$
is a nonempty compact interval, possibly reduced to one point. Its
interior has zero $\mathcal N_x$-measure, hence misses $\Sigma_x$.
If an endpoint were outside the support, $N_x$ would be constant on
a neighborhood of that endpoint, contrary to maximality of the level
interval. In particular, $\#(N_x^{-1}(u)\cap\Sigma_x)\le2$. For the
two extreme ranks, writing $e_-=\min\Sigma_x$ and $e_+=\max\Sigma_x$,
we have
\[
 \Sigma_x\cap N_x^{-1}(0)=\{e_-\},\qquad
 \Sigma_x\cap N_x^{-1}(1)=\{e_+\}.
\]
Indeed each neighborhood of either endpoint has positive measure,
and neither endpoint carries an atom. By symmetry and continuity,
$N_x(-E)=1-N_x(E)$ for all $E$.

Since $g_x$ is the decreasing limit of the continuous functions obtained
by replacing $\log|z-t|$ by $\max\{\log|z-t|,-M\}$, it is upper
semicontinuous. We may therefore define
\[
                 h_x(u)\coloneqq\max_{N_x(E)=u}g_x(E),\qquad 0<u<1 .
\]
Figure~\ref{fig:gapheight} illustrates the definition for an open gap.
If $N_x^{-1}(u)$ is a singleton $\{E\}$, then $h_x(u)=g_x(E)$.

For $\alpha\in\mathcal I$, $g_\alpha$ is continuous off the spectrum.
At $E\in\Sigma_\alpha$ we have $g_\alpha(E)=0$, while
$g_\alpha(x+iy)\ge g_\alpha(x)\ge0$ by \eqref{eq:zero}.
Thus upper semicontinuity gives continuity there as well.
For $E$ in a bounded gap $(a,b)$, the distance to the support
is locally bounded away from zero. Differentiating twice under the
integral, we obtain
\[
 g_\alpha''(E)=-\int\frac{\dd\mathcal N_\alpha(t)}{(E-t)^2}<0,\qquad
 g_\alpha(a)=g_\alpha(b)=0.
\]
Consequently the maximum on $[a,b]$ is positive and is attained at
a unique point of $(a,b)$. We have proved that $h_\alpha(u)>0$ if
and only if $N_\alpha^{-1}(u)$ is nondegenerate. By the symmetries
proved above,
\[
 h_{\alpha,k}=h_\alpha(\{k\alpha\})=h_{\alpha,-k}=h_{1-\alpha,k}.
\]

\begin{figure}[!htbp]
\centering
\begin{paperdiagram}
\begin{tikzpicture}[paper diagram,x=.963cm,y=.78cm]
 \fill[FigWarm] (7.5483,0) rectangle (12.0345,4.2059);
 \foreach \ab in {7.5483,12.0345} \draw[paper guide] (\ab,0)--(\ab,4.2059);
 \draw[FigOrange,densely dashed,line width=.46pt] (0,4.2059)--(7.5483,4.2059);
 \draw[FigBlue,densely dashed,line width=.46pt] (0,2.06)--(9.8998,2.06)--(9.8998,0);
   \foreach \bt/\tp in {0/2.36,2.84/5.32}{
     \draw[paper axis,->] (0,\bt)--(14.18,\bt) node[right,inner sep=1.6pt] {$E$};
     \draw[paper axis,->] (0,\bt)--(0,\tp);}
 \node[anchor=west,inner sep=1pt] at (.10,5.30) {$N_r(E)$};
 \node[anchor=west,inner sep=1pt] at (.10,2.39) {$g_r(E)$};
 \foreach \Y/\lab in {0/0,0.9698/0.25,2.84/0,3.3925/0.25,3.945/0.50,4.4975/0.75,5.05/1}
   \draw[paper axis] (0,\Y)--(-.065,\Y) node[paper tick,left] {$\lab$};
 \node[left,FigBlue,inner sep=2pt] at (0,2.06) {$h_r(u)$};
 \node[above,FigOrange,inner sep=1.5pt] at (.36,4.2059) {$u$};
 \foreach \X/\lab in {1.7207/-2,4.3828/-1,7.045/0,9.7072/1,12.3693/2}
   \draw[paper axis] (\X,2.84)--(\X,2.775) node[paper tick,below] {$\lab$};
 \draw[draw=FigInk,line width=.72pt] plot coordinates {
     (0.13,2.84) (0.1323,2.8871) (0.1361,2.8871) (0.1373,2.9161) (0.1489,2.9161) 
     (0.1527,2.9632) (0.1903,2.9632) (0.1921,2.9922) (0.1966,2.9922) (0.1974,3.0102) 
     (0.2008,3.0102) (0.2024,3.0393) (0.3108,3.0393) (0.3162,3.0863) (0.3301,3.0863) 
     (0.3326,3.1154) (0.3424,3.1154) (0.3472,3.1624) (0.739,3.1624) (0.741,3.1915) 
     (0.7447,3.1915) (0.7458,3.2095) (0.7533,3.2095) (0.7561,3.2385) (0.7987,3.2385) 
     (0.7999,3.2565) (0.8025,3.2565) (0.8031,3.2676) (0.8059,3.2676) (0.8071,3.2856) 
     (0.8415,3.2856) (0.8441,3.3147) (0.8517,3.3147) (0.8526,3.3326) (0.8558,3.3326) 
     (0.8576,3.3617) (1.7424,3.3617) (1.7481,3.4088) (1.7591,3.4088) (1.7622,3.4378) 
     (1.7824,3.4378) (1.7835,3.4558) (1.7866,3.4558) (1.7871,3.4669) (1.7889,3.4669) 
     (1.7898,3.4849) (1.9156,3.4849) (1.9186,3.5139) (1.925,3.5139) (1.9265,3.5319) 
     (1.9339,3.5319) (1.9369,3.561) (2.0158,3.561) (2.0166,3.579) (2.0184,3.579) 
     (2.0188,3.59) (2.0214,3.59) (2.0224,3.608) (2.0416,3.608) (2.0439,3.6371) 
     (2.0512,3.6371) (2.0555,3.6841) (6.5417,3.6841) (6.5434,3.7132) (6.5462,3.7132) 
     (6.5471,3.7312) (6.5551,3.7312) (6.5578,3.7603) (6.5869,3.7603) (6.5882,3.7782) 
     (6.5913,3.7782) (6.5919,3.7893) (6.5945,3.7893) (6.5957,3.8073) (6.6602,3.8073) 
     (6.6637,3.8364) (6.6729,3.8364) (6.6745,3.8544) (6.6802,3.8544) (6.6831,3.8834) 
     (7.0091,3.8834) (7.0102,3.9014) (7.0123,3.9014) (7.0129,3.9125) (7.0175,3.9125) 
     (7.0192,3.9305) (7.0424,3.9305) (7.0476,3.9595) (7.0708,3.9595) (7.0725,3.9775) 
     (7.0771,3.9775) (7.0777,3.9886) (7.0798,3.9886) (7.0809,4.0066) (7.4069,4.0066) 
     (7.4098,4.0356) (7.4155,4.0356) (7.4171,4.0536) (7.4263,4.0536) (7.4298,4.0827) 
     (7.4943,4.0827) (7.4955,4.1007) (7.4981,4.1007) (7.4987,4.1118) (7.5018,4.1118) 
     (7.5031,4.1297) (7.5322,4.1297) (7.5349,4.1588) (7.5429,4.1588) (7.5438,4.1768) 
     (7.5466,4.1768) (7.5483,4.2059) (12.0345,4.2059) (12.0388,4.2529) (12.0461,4.2529) 
     (12.0484,4.282) (12.0676,4.282) (12.0686,4.3) (12.0712,4.3) (12.0716,4.311) 
     (12.0734,4.311) (12.0742,4.329) (12.1531,4.329) (12.1561,4.3581) (12.1635,4.3581) 
     (12.165,4.3761) (12.1714,4.3761) (12.1744,4.4051) (12.3002,4.4051) (12.3011,4.4231) 
     (12.3029,4.4231) (12.3034,4.4342) (12.3065,4.4342) (12.3076,4.4522) (12.3278,4.4522) 
     (12.3309,4.4812) (12.3419,4.4812) (12.3476,4.5283) (13.2324,4.5283) (13.2342,4.5574) 
     (13.2374,4.5574) (13.2383,4.5753) (13.2459,4.5753) (13.2485,4.6044) (13.2829,4.6044) 
     (13.2841,4.6224) (13.2869,4.6224) (13.2875,4.6335) (13.2901,4.6335) (13.2913,4.6515) 
     (13.3339,4.6515) (13.3367,4.6805) (13.3442,4.6805) (13.3453,4.6985) (13.349,4.6985) 
     (13.351,4.7276) (13.7428,4.7276) (13.7476,4.7746) (13.7574,4.7746) (13.7599,4.8037) 
     (13.7738,4.8037) (13.7792,4.8507) (13.8876,4.8507) (13.8892,4.8798) (13.8926,4.8798) 
     (13.8934,4.8978) (13.8979,4.8978) (13.8997,4.9268) (13.9373,4.9268) (13.9411,4.9739) 
     (13.9527,4.9739) (13.9539,5.0029) (13.9577,5.0029) (13.96,5.05)};
 \draw[FigOrange,line width=1.15pt] (7.5483,4.2059)--(12.0345,4.2059);
 \foreach \X in {7.5483,12.0345} \fill[FigOrange] (\X,4.2059) circle (1.8pt);
 \node[FigOrange,above=2pt] at (9.7914,4.2059) {$N_r^{-1}(u)=[a,b]$};
 \draw[draw=FigInk,line width=.72pt] plot coordinates {
     (0.13,0.0028) (0.13,0.0003) (0.13,0.0137) (0.1301,0) (0.1313,0.0581) 
     (0.1322,0) (0.1341,0.0945) (0.1373,0.0003) (0.1387,0.1109) (0.1428,0.1514) 
     (0.1473,0.1084) (0.1489,0.0004) (0.1501,0.0474) (0.1527,0.0003) (0.1567,0.1774) 
     (0.163,0.2331) (0.1705,0.25) (0.1788,0.2309) (0.1858,0.1727) (0.1903,0.0003) 
     (0.1943,0.0761) (0.1966,0.0002) (0.1992,0.067) (0.2024,0.0003) (0.2057,0.1699) 
     (0.2154,0.2846) (0.2317,0.3599) (0.2435,0.3828) (0.2544,0.389) (0.2663,0.3819) 
     (0.2791,0.357) (0.2967,0.279) (0.3073,0.1652) (0.3108,0.0003) (0.3142,0.0512) 
     (0.3162,0.0004) (0.3176,0.0864) (0.3229,0.125) (0.3285,0.085) (0.3301,0.0003) 
     (0.3318,0.0279) (0.3326,0.0003) (0.3377,0.1071) (0.3424,0.0004) (0.3444,0.0547) 
     (0.347,0) (0.3497,0.1616) (0.3574,0.2844) (0.3722,0.4014) (0.3934,0.4989) 
     (0.4211,0.5771) (0.4553,0.635) (0.4912,0.6677) (0.511,0.6765) (0.5321,0.6796) 
     (0.5558,0.6758) (0.5779,0.6654) (0.618,0.6284) (0.6563,0.5659) (0.6873,0.485) 
     (0.711,0.3874) (0.7275,0.273) (0.7361,0.1546) (0.739,0.0003) (0.7427,0.0623) 
     (0.7458,0.0002) (0.7495,0.0839) (0.7533,0.0003) (0.7543,0.0306) (0.7561,0.0003) 
     (0.7608,0.1393) (0.7673,0.1804) (0.7766,0.1963) (0.7866,0.1789) (0.7937,0.1365) 
     (0.7987,0.0003) (0.8011,0.0434) (0.8031,0.0003) (0.8046,0.0447) (0.8071,0.0004) 
     (0.8116,0.1271) (0.8172,0.1629) (0.8251,0.1777) (0.8323,0.1646) (0.8374,0.1303) 
     (0.8415,0.0003) (0.8432,0.0301) (0.8441,0.0003) (0.848,0.0875) (0.8517,0.0002) 
     (0.8543,0.0606) (0.8574,0) (0.8628,0.2093) (0.8822,0.3965) (0.8961,0.4728) 
     (0.9161,0.555) (0.9403,0.6301) (0.9644,0.6889) (0.9964,0.7509) (1.0272,0.7984) 
     (1.067,0.8467) (1.1044,0.8818) (1.152,0.9149) (1.1961,0.9358) (1.2433,0.9492) 
     (1.2936,0.9539) (1.3453,0.9489) (1.3939,0.935) (1.4393,0.9133) (1.4815,0.8847) 
     (1.5206,0.8499) (1.5622,0.8019) (1.5994,0.7466) (1.6324,0.6843) (1.661,0.6153) 
     (1.6822,0.5507) (1.7028,0.469) (1.7171,0.3932) (1.7371,0.2075) (1.7426,0) 
     (1.7457,0.0559) (1.7481,0.0004) (1.7494,0.0752) (1.7533,0.1024) (1.7576,0.0731) 
     (1.7591,0.0003) (1.76,0.0283) (1.7622,0.0003) (1.7647,0.0959) (1.7723,0.1326) 
     (1.7799,0.0963) (1.7824,0.0004) (1.7851,0.05) (1.7866,0.0003) (1.7881,0.0395) 
     (1.7898,0.0003) (1.7931,0.137) (1.8044,0.2405) (1.8239,0.3091) (1.8367,0.3287) 
     (1.8515,0.336) (1.8669,0.3282) (1.8802,0.3077) (1.9004,0.2378) (1.9122,0.1347) 
     (1.9156,0.0003) (1.9174,0.0332) (1.9186,0.0003) (1.9216,0.0692) (1.9265,0.0002) 
     (1.9304,0.0735) (1.9339,0.0003) (1.9351,0.0323) (1.9369,0.0003) (1.9391,0.1067) 
     (1.9467,0.1916) (1.9598,0.2502) (1.9684,0.2677) (1.9785,0.2745) (1.9875,0.2688) 
     (1.9952,0.253) (2.007,0.197) (2.0139,0.1111) (2.0158,0.0003) (2.0175,0.0405) 
     (2.0188,0.0003) (2.0201,0.0483) (2.0224,0.0004) (2.0245,0.0992) (2.0322,0.1447) 
     (2.0395,0.1007) (2.0416,0.0003) (2.0478,0.0969) (2.0513,0.0002) (2.0531,0.0574) 
     (2.0554,0) (2.0617,0.2543) (2.0822,0.4695) (2.0993,0.5758) (2.1205,0.677) 
     (2.146,0.7739) (2.1756,0.8669) (2.2094,0.9561) (2.2474,1.0418) (2.2895,1.1241) 
     (2.3394,1.2085) (2.3902,1.2839) (2.4494,1.361) (2.5133,1.4345) (2.5773,1.4997) 
     (2.6506,1.566) (2.7286,1.6285) (2.8115,1.6873) (2.8931,1.7387) (2.9853,1.79) 
     (3.0756,1.8343) (3.177,1.8778) (3.2761,1.9147) (3.3793,1.9478) (3.4866,1.977) 
     (3.5982,2.0021) (3.714,2.0231) (3.9491,2.0507) (4.1902,2.06) (4.3147,2.0576) 
     (4.4459,2.0498) (4.573,2.0371) (4.6962,2.02) (4.8153,1.9987) (4.9392,1.9714) 
     (5.0585,1.9399) (5.1732,1.9044) (5.2833,1.8652) (5.3961,1.8192) (5.4966,1.7728) 
     (5.5991,1.7195) (5.6964,1.6626) (5.7884,1.6021) (5.8751,1.5383) (5.9564,1.4711) 
     (6.0276,1.4055) (6.0988,1.332) (6.1646,1.2553) (6.2213,1.1808) (6.2769,1.0978) 
     (6.324,1.0174) (6.3694,0.9279) (6.407,0.8412) (6.4399,0.7511) (6.4682,0.6575) 
     (6.492,0.56) (6.5111,0.458) (6.5256,0.3504) (6.5349,0.2438) (6.5418,0) 
     (6.5447,0.0591) (6.5471,0.0002) (6.5509,0.0917) (6.5551,0.0003) (6.556,0.0295) 
     (6.5578,0.0003) (6.5609,0.1138) (6.5653,0.1478) (6.5715,0.1608) (6.5786,0.146) 
     (6.5835,0.1105) (6.5869,0.0004) (6.5897,0.0463) (6.5913,0.0003) (6.5933,0.042) 
     (6.5957,0.0003) (6.5977,0.097) (6.6037,0.163) (6.6136,0.207) (6.6211,0.2209) 
     (6.6276,0.2244) (6.6342,0.2207) (6.6419,0.2066) (6.6521,0.1622) (6.6582,0.0964) 
     (6.6602,0.0003) (6.6624,0.0313) (6.6637,0.0003) (6.6682,0.0794) (6.6729,0.0002) 
     (6.6775,0.0647) (6.6802,0.0003) (6.6814,0.0342) (6.6831,0.0003) (6.6851,0.1119) 
     (6.6922,0.2083) (6.7046,0.2895) (6.7221,0.3576) (6.7448,0.4127) (6.7727,0.4541) 
     (6.8058,0.4803) (6.839,0.4883) (6.8752,0.4791) (6.9113,0.4503) (6.9418,0.4063) 
     (6.9666,0.3496) (6.9857,0.2813) (6.9991,0.2014) (7.0069,0.1078) (7.0094,0) 
     (7.0112,0.038) (7.0129,0.0003) (7.0152,0.053) (7.0192,0.0004) (7.0216,0.081) 
     (7.0257,0.1076) (7.0303,0.1153) (7.0353,0.1067) (7.0398,0.0791) (7.0424,0.0003) 
     (7.0439,0.0272) (7.0449,0) (7.0461,0.0272) (7.0476,0.0003) (7.0502,0.0791) 
     (7.0547,0.1067) (7.0597,0.1153) (7.0643,0.1076) (7.0684,0.081) (7.0708,0.0004) 
     (7.0748,0.053) (7.0771,0.0003) (7.0788,0.038) (7.0809,0.0003) (7.0831,0.1078) 
     (7.0909,0.2014) (7.1043,0.2813) (7.1234,0.3496) (7.1482,0.4063) (7.1787,0.4503) 
     (7.2148,0.4791) (7.251,0.4883) (7.2842,0.4803) (7.3173,0.4541) (7.3452,0.4127) 
     (7.3679,0.3576) (7.3854,0.2895) (7.3978,0.2083) (7.4049,0.1119) (7.4069,0.0003) 
     (7.4086,0.0342) (7.4098,0.0003) (7.4125,0.0647) (7.4171,0.0002) (7.4218,0.0794) 
     (7.4263,0.0003) (7.4276,0.0313) (7.4298,0.0003) (7.4318,0.0964) (7.4379,0.1622) 
     (7.4481,0.2066) (7.4558,0.2207) (7.4624,0.2244) (7.4689,0.2209) (7.4764,0.207) 
     (7.4863,0.163) (7.4923,0.097) (7.4943,0.0003) (7.4967,0.042) (7.4987,0.0003) 
     (7.5003,0.0463) (7.5031,0.0004) (7.5065,0.1105) (7.5114,0.146) (7.5185,0.1608) 
     (7.5247,0.1478) (7.5291,0.1138) (7.5322,0.0003) (7.534,0.0295) (7.5349,0.0003) 
     (7.5391,0.0917) (7.5429,0.0002) (7.5453,0.0591) (7.5467,0.0002) (7.5474,0.0357) 
     (7.5482,0) (7.5482,0.0137) (7.5483,0.0003) (7.5483,0.0028)};
 \draw[draw=FigInk,line width=.72pt] plot coordinates {
     (12.0345,0.0028) (12.0345,0.0003) (12.0345,0.0138) (12.0346,0) (12.0353,0.0363) 
     (12.0358,0.0002) (12.0369,0.0574) (12.0387,0.0002) (12.0422,0.0969) (12.0484,0.0003) 
     (12.0505,0.1007) (12.0578,0.1447) (12.0655,0.0992) (12.0676,0.0004) (12.0699,0.0483) 
     (12.0712,0.0003) (12.0725,0.0405) (12.0742,0.0003) (12.0761,0.1111) (12.083,0.197) 
     (12.0948,0.253) (12.1025,0.2688) (12.1115,0.2745) (12.1216,0.2677) (12.1302,0.2502) 
     (12.1433,0.1916) (12.1509,0.1067) (12.1531,0.0003) (12.1549,0.0323) (12.1561,0.0003) 
     (12.1596,0.0735) (12.1635,0.0002) (12.1684,0.0692) (12.1714,0.0003) (12.1726,0.0332) 
     (12.1744,0.0003) (12.1778,0.1347) (12.1896,0.2378) (12.2098,0.3077) (12.2231,0.3282) 
     (12.2385,0.336) (12.2533,0.3287) (12.2661,0.3091) (12.2856,0.2405) (12.2969,0.137) 
     (12.3002,0.0003) (12.3019,0.0395) (12.3034,0.0003) (12.3049,0.05) (12.3076,0.0004) 
     (12.3101,0.0963) (12.3177,0.1326) (12.3253,0.0959) (12.3278,0.0003) (12.33,0.0283) 
     (12.3309,0.0003) (12.3324,0.0731) (12.3367,0.1024) (12.3406,0.0752) (12.3419,0.0004) 
     (12.3443,0.0559) (12.3474,0) (12.3529,0.2075) (12.3729,0.3932) (12.3872,0.469) 
     (12.4078,0.5507) (12.429,0.6153) (12.4576,0.6843) (12.4906,0.7466) (12.5278,0.8019) 
     (12.5694,0.8499) (12.6085,0.8847) (12.6507,0.9133) (12.6961,0.935) (12.7447,0.9489) 
     (12.7964,0.9539) (12.8467,0.9492) (12.8939,0.9358) (12.938,0.9149) (12.9856,0.8818) 
     (13.023,0.8467) (13.0628,0.7984) (13.0936,0.7509) (13.1256,0.6889) (13.1497,0.6301) 
     (13.1739,0.555) (13.1939,0.4728) (13.2078,0.3965) (13.2272,0.2093) (13.2326,0) 
     (13.2357,0.0606) (13.2383,0.0002) (13.242,0.0875) (13.2459,0.0003) (13.2468,0.0301) 
     (13.2485,0.0003) (13.2526,0.1303) (13.2577,0.1646) (13.2649,0.1777) (13.2728,0.1629) 
     (13.2784,0.1271) (13.2829,0.0004) (13.2854,0.0447) (13.2869,0.0003) (13.2889,0.0434) 
     (13.2913,0.0003) (13.2963,0.1365) (13.3034,0.1789) (13.3134,0.1963) (13.3227,0.1804) 
     (13.3292,0.1393) (13.3339,0.0003) (13.3357,0.0306) (13.3367,0.0003) (13.3405,0.0839) 
     (13.3442,0.0002) (13.3473,0.0623) (13.351,0.0003) (13.3539,0.1546) (13.3625,0.273) 
     (13.379,0.3874) (13.4027,0.485) (13.4337,0.5659) (13.472,0.6284) (13.5121,0.6654) 
     (13.5342,0.6758) (13.5579,0.6796) (13.579,0.6765) (13.5988,0.6677) (13.6347,0.635) 
     (13.6689,0.5771) (13.6966,0.4989) (13.7178,0.4014) (13.7326,0.2844) (13.7403,0.1616) 
     (13.743,0) (13.7456,0.0547) (13.7476,0.0004) (13.7523,0.1071) (13.7574,0.0003) 
     (13.7582,0.0279) (13.7599,0.0003) (13.7615,0.085) (13.7671,0.125) (13.7724,0.0864) 
     (13.7738,0.0004) (13.7758,0.0512) (13.7792,0.0003) (13.7827,0.1652) (13.7933,0.279) 
     (13.8109,0.357) (13.8237,0.3819) (13.8356,0.389) (13.8465,0.3828) (13.8583,0.3599) 
     (13.8746,0.2846) (13.8843,0.1699) (13.8876,0.0003) (13.8908,0.067) (13.8934,0.0002) 
     (13.8957,0.0761) (13.8997,0.0003) (13.9042,0.1727) (13.9112,0.2309) (13.9195,0.25) 
     (13.927,0.2331) (13.9333,0.1774) (13.9373,0.0003) (13.9399,0.0474) (13.9411,0.0004) 
     (13.9427,0.1084) (13.9472,0.1514) (13.9513,0.1109) (13.9527,0.0003) (13.9559,0.0945) 
     (13.9578,0) (13.9587,0.0581) (13.9599,0) (13.96,0.0137) (13.96,0.0003) 
     (13.96,0.0028)};
 \draw[paper edge] plot coordinates {
     (7.5483,0.0028) (7.5497,0.1265) (7.5551,0.2438) (7.5644,0.3504) (7.5789,0.458) 
     (7.598,0.56) (7.6218,0.6575) (7.6501,0.7511) (7.683,0.8412) (7.7206,0.9279) 
     (7.766,1.0174) (7.8131,1.0978) (7.8687,1.1808) (7.9254,1.2553) (7.9912,1.332) 
     (8.0624,1.4055) (8.1336,1.4711) (8.2149,1.5383) (8.3016,1.6021) (8.3936,1.6626) 
     (8.4909,1.7195) (8.5934,1.7728) (8.6939,1.8192) (8.8067,1.8652) (8.9168,1.9044) 
     (9.0315,1.9399) (9.1508,1.9714) (9.2747,1.9987) (9.3938,2.02) (9.517,2.0371) 
     (9.6441,2.0498) (9.7753,2.0576) (9.8998,2.06) (10.0222,2.0576) (10.1409,2.0507) 
     (10.2561,2.0396) (10.376,2.0231) (10.4918,2.0021) (10.6034,1.977) (10.7107,1.9478) 
     (10.8139,1.9147) (10.913,1.8778) (11.0144,1.8343) (11.1047,1.79) (11.1969,1.7387) 
     (11.2785,1.6873) (11.3614,1.6285) (11.4394,1.566) (11.5127,1.4997) (11.5767,1.4345) 
     (11.6406,1.361) (11.6998,1.2839) (11.7506,1.2085) (11.8005,1.1241) (11.8426,1.0418) 
     (11.8806,0.9561) (11.9144,0.8669) (11.944,0.7739) (11.9695,0.677) (11.9907,0.5758) 
     (12.0067,0.4773) (12.0198,0.3654) (12.0283,0.2543) (12.0332,0.132) (12.0345,0.0028)};
 \fill[FigBlue] (9.8998,2.06) circle (2.05pt);
 \node[below,inner sep=2.4pt,FigBlue] at (9.8998,0) {$E_*$};
 \foreach \X/\lab in {7.5483/a,12.0345/b}{
    \fill[FigBlue] (\X,0.0028) circle (1.17pt);
    \node[below,inner sep=2.4pt] at (\X,0) {$\lab$};}
\end{tikzpicture}
\end{paperdiagram}
\caption{Gap height for the Fibonacci convergent $r=987/1597$ of the
golden frequency $\alpha_*=(\sqrt5-1)/2$. The orange plateau at $u=r$
(labels $k\equiv1\pmod{1597}$) extends from $a\approx0.1891$ to $b\approx1.8742$.
On $[a,b]$, $g_r$ attains its maximum $h_r(u)\approx0.5310$ at
$E_*\approx1.0724$.
Both curves are computed by averaging over $(z,\xi)$ in
\eqref{f:floquet}.}\label{fig:gapheight}
\end{figure}

Part~(i) of Lemma~\ref{lem:levels} is the local form of the gap-labelling
formula recorded by Helffer, Kerdelhu\'e and Sj\"ostrand~\cite[p.~6,
(1.7) and the following sentence]{HKS}. The same two integers apply
throughout each connected component of the complement of the joint
spectrum. Their operator at $\lambda=1$ is $H_{1,x,\theta}/4$ in our
notation. Part~(ii) also follows from~(i), weak continuity of
$\mathcal N_x$ and \eqref{eq:zero}, together with the joint continuity
of the Lyapunov exponent at irrational frequencies proved by Bourgain
and Jitomirskaya~\cite[Theorem~1]{BJ}. Eremenko and Yuditskii~\cite[\S4]{EY}
describe the decay of slit heights in~(iii) for regular compact
subsets of $\RR$. We give direct proofs to
show how the label persists under rational approximation and how the
gap width controls the height.

\begin{lemma}[Continuity and gap labels]\label{lem:levels}
The spectrum $\Sigma_x$ is continuous in $x$ with respect to the
Hausdorff metric and $\mathcal N_x$ is weakly continuous in $x$.
Moreover, the following properties hold.
\begin{itemize}
\item[\rm (i)] If $E\notin\Sigma_x$, there exist $a,k\in\ZZ$ such that
$N_{x'}(E)=a+kx'$ for all $x'$ sufficiently close to $x$.
In particular, every bounded gap of $\Sigma_\alpha$, $\alpha\in\mathcal I$,
has rank $\{k\alpha\}$ for some $k\ne0$.
\item[\rm (ii)] For any $\alpha\in\mathcal I$ and $k\ne0$,
$\lim_{x\to\alpha} h_x(\{kx\})=h_{\alpha,k}$, where $x$ may be rational.
\item[\rm (iii)] For $\alpha\in\mathcal I$,
$\lim_{|k|\to\infty}h_{\alpha,k}=0$.
\end{itemize}
\end{lemma}

\begin{proof}
\abovedisplayskip=4pt plus 1pt minus 2pt
\belowdisplayskip=4pt plus 1pt minus 2pt
\abovedisplayshortskip=2pt plus 1pt
\belowdisplayshortskip=3pt plus 1pt minus 1pt
\emph{Continuity of the spectrum and the density of states.}
The Hausdorff continuity of $x\mapsto\Sigma_x$ follows from the
estimate of Avron, van Mouche and Simon \cite[Proposition~7.1]{AvMS}
applied in both directions with $v(t)=2\cos t$.
For each $m$, the matrix element
$\langle\delta_0,H_{1,x,\theta}^m\delta_0\rangle$ involves only sites
in $[-m,m]$. Hence the moments of $\mathcal N_x$ are continuous in $x$.
Weak continuity follows by uniform approximation on $[-4,4]$.

\medskip\noindent
\textbf{(i) Local gap labelling.}\par\nobreak
\smallskip\noindent
\emph{Step 1. Differentiability of the gap rank.}
Since $E\notin\Sigma_x$, Hausdorff continuity gives an open interval $U$ about $x$
such that a common neighborhood of $E$ is disjoint from all
$\Sigma_{x'}$ with $x'\in U$.
Choose a smooth function $\chi$ equal to $\mathbf1_{(-\infty,E]}$ on these spectra and put
$f(x')\coloneqq N_{x'}(E)=\int\chi(t)\dd\mathcal N_{x'}(t)$ for $x'\in U$.
Since $s\mapsto\chi(4\cos s)$ is smooth and even, its Fourier expansion yields
\[
 \chi(t)=\sum_{m\ge0}a_mP_m(t),\qquad |a_m|=O(m^{-6}),
\]
where $P_m(t)=\cos(m\arccos(t/4))$ is a polynomial of degree $m$
bounded by one on $[-4,4]$.
Set $F_m(x')\coloneqq\int P_m(t)\dd\mathcal N_{x'}(t)$ for $x'\in\RR$.
By finite propagation in \eqref{eq:dos}, $F_m$ is a trigonometric
polynomial of degree at most $m^2$, since each term involves at most
$m$ potential factors at sites $|n|\le m$. Moreover,
$\|F_m\|_\infty\le1$, so all its Fourier coefficients have modulus
at most one. Consequently,
\[
 \|F_m'\|_\infty\le 2\pi\sum_{|k|\le m^2}|k|=O(m^4),
 \qquad\text{and hence}\qquad
 \sum_{m\ge1}|a_m|\,\|F_m'\|_\infty<\infty.
\]
Termwise differentiation of $f=\sum_{m\ge0}a_mF_m$ gives $f\in C^1(U)$.

\smallskip\noindent
\emph{Step 2. Quantization at rational frequencies.}
Let $x'=j/N\in U$, where the fraction need not be reduced.
For each $\theta\in\mathbb T$, the operator $H_{1,x',\theta}$ is
$N$-periodic. Since $E\notin\Sigma_{x'}$, the periodic gap-labelling
theorem \cite[Theorem~1.1 and Proposition~6.1]{DF}, applied to the
cyclic shift on $\ZZ/N\ZZ$ with normalized counting measure, gives
\[
 k_{x',\theta}(E)\coloneqq
 \frac1N\sum_{n=0}^{N-1}
 \langle\delta_n,\chi(H_{1,x',\theta})\delta_n\rangle
 \in N^{-1}\ZZ.
\]
By norm continuity of $H_{1,x',\theta}$ in $\theta$ and continuous
functional calculus, $k_{x',\theta}(E)$ depends continuously on
$\theta$. Hence it is constant by connectedness of $\mathbb T$.
Translation covariance, invariance of Lebesgue measure and
\eqref{eq:dos} now yield
\[
 f(j/N)=\int_{\mathbb T}k_{x',\theta}(E)\dd\theta\in N^{-1}\ZZ.
\]

\smallskip\noindent
\emph{Step 3. Integer slope and intercept.}
Fix $y\in U$ and put $j_N\coloneqq\lfloor Ny\rfloor$.
For all sufficiently large $N$, both $j_N/N$ and $(j_N+1)/N$ lie in $U$.
By the mean value theorem and Step~2, there exists
$\xi_N\in(j_N/N,(j_N+1)/N)$ such that
\[
 f'(\xi_N)
 =N\left[f\left(\frac{j_N+1}{N}\right)
       -f\left(\frac{j_N}{N}\right)\right]\in\ZZ.
\]
Since $\xi_N\to y$ and $f'$ is continuous, $f'(y)\in\ZZ$.
Connectedness of $U$ thus implies $f'\equiv k\in\ZZ$, whence
$f(y)=a+ky$. Moreover,
\[
 Na=Nf(j_N/N)-kj_N\in\ZZ
\]
for all sufficiently large $N$, so $a=(N+1)a-Na\in\ZZ$.
On a bounded gap $0<f(\alpha)<1$, so $k\ne0$ and $a=-\lfloor k\alpha\rfloor$.

\medskip\noindent
\textbf{(ii) Continuity of the height at a fixed label.}\par\nobreak
\smallskip\noindent
\emph{Step 1. Convergence of the ranks and distribution functions.}
Fix $k\in\ZZ\setminus\{0\}$ and let $x_i\to\alpha\in\mathcal I$.
The $x_i$ may be rational. Put $m\coloneqq\lfloor k\alpha\rfloor$.
Since $k\alpha\notin\ZZ$, we have $m<kx_i<m+1$ for all large $i$.
Discarding finitely many terms, we thus have
\[
 u_i\coloneqq\{kx_i\}=kx_i-m\in(0,1),\qquad
 u_i\longrightarrow u\coloneqq\{k\alpha\}=k\alpha-m.
\]
Write $H_i\coloneqq h_{x_i}(u_i)$ and $H\coloneqq h_\alpha(u)=h_{\alpha,k}$.

To control the level sets as the frequency varies, we first show that
$N_{x_i}\to N_\alpha$ uniformly. Weak continuity of $\mathcal N_x$ and continuity of $N_\alpha$ imply
that $N_{x_i}(E)\to N_\alpha(E)$ for every $E\in\RR$.
Since each $N_{x_i}$ is nondecreasing in $E$, P\'olya's theorem gives
\[
 \|N_{x_i}-N_\alpha\|_\infty\longrightarrow0.
\]

\smallskip\noindent
\emph{Step 2. Upper bound at moving maximizers.}
Choose $E_i$ such that $N_{x_i}(E_i)=u_i$ and $g_{x_i}(E_i)=H_i$.
Since $0<u_i<1$, we have $E_i\in[-4,4]$. By \eqref{eq:zero} and
the support bound, $0\le H_i\le\log8$. Put $L\coloneqq\limsup_i H_i$.
Choose a subsequence along which $H_i\to L$ and pass to a further
subsequence, still indexed by $i$, such that $E_i\to E\in[-4,4]$.
By the uniform convergence in Step~1 and continuity of $N_\alpha$,
\[
 |N_\alpha(E)-u|\le |N_\alpha(E)-N_\alpha(E_i)|
       +\|N_\alpha-N_{x_i}\|_\infty+|u_i-u|\longrightarrow0.
\]
Hence $N_\alpha(E)=u$ and $g_\alpha(E)\le H$.

To estimate the potential at the moving point $E_i$, fix $M>0$ and set
$K_M(s,t)\coloneqq\max\{\log|s-t|,-M\}$. Then
\[
 H_i\le\int K_M(E_i,t)\dd\mathcal N_{x_i}(t).
\]
The kernel $K_M$ is uniformly continuous on $[-4,4]^2$. Thus
$K_M(E_i,\cdot)\to K_M(E,\cdot)$ uniformly on $[-4,4]$. Together
with weak convergence this gives
\[
 \begin{aligned}
 &\left|\int K_M(E_i,t)\dd\mathcal N_{x_i}(t)
         -\int K_M(E,t)\dd\mathcal N_\alpha(t)\right|\\
 &\qquad\le \sup_{t\in[-4,4]}|K_M(E_i,t)-K_M(E,t)|
      +\left|\int K_M(E,t)\dd(\mathcal N_{x_i}-\mathcal N_\alpha)(t)\right|
      \longrightarrow0.
 \end{aligned}
\]
It follows that $L\le\int K_M(E,t)\dd\mathcal N_\alpha(t)$.
Applying monotone convergence to $\log8-K_M(E,t)$ as $M\to\infty$,
we obtain
\[
 \limsup_{i\to\infty}H_i=L\le g_\alpha(E)\le H.
\]

\smallskip\noindent
\emph{Step 3. Lower bound at a fixed maximizer.}
Return to the full sequence. If $H=0$, then $\liminf_i H_i\ge H$
by nonnegativity. Suppose $H>0$. By the level set description above,
$N_\alpha^{-1}(u)=[a,b]$ with $a<b$. Since $g_\alpha$ is strictly
concave on $(a,b)$ and vanishes at both endpoints, its maximum $H$
is attained at a unique point $E_*\in(a,b)$.

We show that $E_*$ still belongs to the level set of rank $u_i$
for all large $i$. Since $E_*\notin\Sigma_\alpha$, part~(i) gives
integers $a_0,\ell$ such that $N_y(E_*)=a_0+\ell y$ for $y$ near
$\alpha$. At $y=\alpha$ we have
\[
 a_0+\ell\alpha=N_\alpha(E_*)=k\alpha-m,\qquad
 (\ell-k)\alpha=-a_0-m\in\ZZ.
\]
The irrationality of $\alpha$ implies $\ell=k$ and $a_0=-m$.
Therefore, for all large $i$,
\[
 N_{x_i}(E_*)=kx_i-m=\{kx_i\}=u_i,\qquad
 H_i\ge g_{x_i}(E_*).
\]

Put $d_*\coloneqq\dist(E_*,\Sigma_\alpha)>0$. By Hausdorff
continuity, for all large $i$,
\[
 \dist(E_*,\Sigma_{x_i})\ge d_*-d_{\rm H}(\Sigma_{x_i},\Sigma_\alpha)
 >d_*/2.
\]
Thus the continuous function
$\phi(t)\coloneqq\log\max\{|E_*-t|,d_*/2\}$ agrees with
$\log|E_*-t|$ on the supports of both $\mathcal N_{x_i}$ and
$\mathcal N_\alpha$. By weak convergence,
\[
 g_{x_i}(E_*)=\int\phi\dd\mathcal N_{x_i}
 \longrightarrow\int\phi\dd\mathcal N_\alpha=g_\alpha(E_*)=H.
\]
Since $H_i\ge g_{x_i}(E_*)$ for all large $i$, we conclude that
$\liminf_i H_i\ge\lim_i g_{x_i}(E_*)=H$. Combining the two bounds gives
\[
 H\le\liminf_{i\to\infty}H_i\le\limsup_{i\to\infty}H_i\le H.
\]
Since the sequence $x_i\to\alpha$ was arbitrary, (ii) follows.

\medskip\noindent
\textbf{(iii) Decay of the gap heights.}\par\nobreak
\smallskip\noindent
\emph{Step 1. Control by the gap width.}
Let $\omega_\alpha$ be the modulus of continuity of $g_\alpha$ on $[-4,4]$,
\[
 \omega_\alpha(r)\coloneqq
 \sup_{\substack{s,t\in[-4,4]\\ |s-t|\le r}}
 |g_\alpha(s)-g_\alpha(t)|,\qquad r\ge0.
\]
By uniform continuity, $\omega_\alpha(r)\to0$ as $r\downarrow0$.
For $k\in\ZZ\setminus\{0\}$, write
\[
 [E_k^-,E_k^+]\coloneqq N_\alpha^{-1}(\{k\alpha\}),\qquad
 \Delta_{\alpha,k}\coloneqq E_k^+-E_k^-.
\]
Both endpoints lie in $\Sigma_\alpha$, so $g_\alpha(E_k^\pm)=0$.
For every $E\in[E_k^-,E_k^+]$ we have
\[
 \min\{E-E_k^-,E_k^+-E\}\le\frac{\Delta_{\alpha,k}}2.
\]
Comparing $g_\alpha(E)$ with its value at the nearer endpoint and
then maximizing over $E$, we obtain
\[
 0\le h_{\alpha,k}\le
 \omega_\alpha\!\left(\frac{\Delta_{\alpha,k}}{2}\right).
\]

\smallskip\noindent
\emph{Step 2. Summability of the gap widths.}
Since $\alpha$ is irrational, the ranks $\{k\alpha\}$ are distinct.
The corresponding level intervals are therefore pairwise disjoint
in $[-4,4]$, so $\sum_{k\ne0}\Delta_{\alpha,k}\le8$.
Hence $\Delta_{\alpha,k}\to0$ as $|k|\to\infty$, and the estimate in
Step~1 gives $h_{\alpha,k}\to0$.
In particular, for any $\epsilon>0$ there are only finitely many
ranks $u$ for which $h_\alpha(u)\ge\epsilon$, by (i).
\end{proof}

\subsection{The slit domain and an estimate for the inverse map}

From now on we assume that $\alpha\in\mathcal I$.
For $z\in\HH\coloneqq\{z\in\mathbb C:\operatorname{Im}z>0\}$ define
\begin{equation}\label{eq:phi}
 F_\alpha(z)\coloneqq\int\operatorname{Log}(z-t)\dd\mathcal N_\alpha(t),
 \qquad \Phi_\alpha(z)\coloneqq\pi+iF_\alpha(z),
\end{equation}
where $0<\arg(z-t)<\pi$. Clearly $\operatorname{Im}\Phi_\alpha(z)=g_\alpha(z)$.
When $z\to E$ in $\HH$, $\arg(z-t)$ tends to $\pi\mathbf1_{(E,\infty)}(t)$
for $t\ne E$. Since $\mathcal N_\alpha$ has no atom at $E$, by bounded
convergence and the continuity of $g_\alpha$ we have
\[
             \Phi_\alpha(E)=\pi N_\alpha(E)+ig_\alpha(E).
\]
\begin{fixedfigure}
\centering
\begin{paperdiagram}
\begin{tikzpicture}[paper diagram,x=.00782cm,y=.00782cm,
  trace arrow/.style={postaction={decorate},
    decoration={markings,mark=at position #1 with {\arrow{stealth}}}}]
  \draw[paper axis,->] (79,0)--(867,0) node[right] {$E$};
  \draw[paper axis,->] (112,-5)--(112,488);
  \node[anchor=north west] at (129,490) {$g_\alpha(E)$};
  \draw[paper guide] (112,339)--(468,339)--(468,0);
  \node[anchor=south west] at (123,351) {$h_\alpha(u)$};
  \node[fill=white,inner sep=2.6pt] at (468,121) {$N_\alpha(E)=u$};
  \draw[FigOrange,line width=1.17pt,trace arrow=.48]
    (182,0) .. controls (189,204) and (313,339) .. (468,339);
  \draw[FigGreen,line width=1.17pt,trace arrow=.59]
    (468,339) .. controls (642,339) and (785,196) .. (807,0);
  \draw[paper axis] (468,-8)--(468,8);
  \fill[FigInk] (468,339) circle[radius=2pt];
  \foreach \xx/\lab in {182/a,807/b}{
    \fill[FigBlue] (\xx,0) circle[radius=1.96pt];
    \node[below=2.2pt] at (\xx,0) {$\lab$};}
  \node[below=2.2pt] at (468,0) {$x_u$};
  \draw[paper arrow] (921,205)--(1073,205)
    node[midway,above=3pt] {$\Phi_\alpha$};
  \fill[FigWash] (1119,0) rectangle (1950,488);
  \draw[paper graph] (1119,488)--(1119,0)--(1950,0)--(1950,488);
  \foreach \xx/\hh in {1148/27,1166/61,1193/106,1211/33,1240/152,
     1268/46,1314/226,1343/39,1361/92,1389/52,1483/67,1512/28,
     1558/28,1586/67,1632/339,1680/52,1708/92,1726/39,1754/226,
     1801/46,1829/152,1857/33,1875/106,1903/61,1921/27}
    \draw[paper slit] (\xx,0)--(\xx,\hh);
  \draw[paper graph,->] (1119,353)--(1119,269);
  \draw[paper graph,->] (1950,316)--(1950,397);
  \foreach \xx in {1272,1567,1862}
    \draw[paper graph,->] (\xx-32,0)--(\xx,0);
  \node[text=FigBlue] at (1848,435) {$\Omega_\alpha$};
  \draw[FigInk,line width=1.14pt] (1437,0)--(1437,339);
  \fill[FigInk] (1437,339) circle[radius=2pt];
  \fill[FigBlue] (1437,0) circle[radius=1.96pt];
  \node[above=3.1pt] at (1437,339) {$\pi u+ih_\alpha(u)$};
  \draw[FigOrange,line width=1.08pt,->] (1413,132)--(1413,276);
  \draw[FigGreen,line width=1.08pt,->] (1460,276)--(1460,132);
  \foreach \xx/\lab in {1119/0,1437/{\pi u},1950/{\pi}}
    \node[below=2.2pt] at (\xx,0) {$\lab$};
\end{tikzpicture}
\end{paperdiagram}
\caption{The boundary trace of $\Phi_\alpha$ as $E$ increases.
Let $N_\alpha^{-1}(u)=[a,b]$ with $a<b$, and let $x_u$ maximize $g_\alpha$
on $[a,b]$. On this interval $\Phi_\alpha(E)=\pi u+ig_\alpha(E)$.
As $E$ runs from $a$ to $x_u$, the image ascends from $\pi u$ to the slit
tip $\pi u+ih_\alpha(u)$ (orange). From $x_u$ to $b$, it retraces the same
slit down to $\Phi_\alpha(b)=\Phi_\alpha(a)=\pi u$ (green).
Only finitely many slits are shown.}
\label{fig:combtrace}
\end{fixedfigure}
The limit here is unrestricted within $\HH$. Together with the
continuity of the boundary function it gives a continuous extension
of $\Phi_\alpha$ to $\overline{\HH}$. The shaded region in Figure~\ref{fig:combtrace}
 is the comb domain $\Omega_\alpha$ defined in \eqref{eq:domain}.
For the classical comb representation,
see Eremenko and Yuditskii~\cite[\S4]{EY}. For the description of the
slit heights in terms of the integrated density of states and the Lyapunov
exponent, see Hur and Remling~\cite[Proposition~2.5 and Theorem~2.6]{HR}.
For $H_{1,\alpha,\theta}/2$ the hopping coefficient is $1/2$, so the
normalization in their disk model gives
\[
 \int\log|E/2-t/2|\dd\mathcal N_\alpha(t)-\log(1/2)=g_\alpha(E).
\]
Thus the boundary coordinate is
$e^{i\Phi_\alpha(E)}=e^{-g_\alpha(E)}e^{i\pi N_\alpha(E)}$.
At angle $\pi u$, $0<u<1$, the radial slit has length
$1-e^{-h_\alpha(u)}$.
We include a direct proof since it also yields the quantitative
estimate \eqref{eq:inverse} for the inverse map.

\begin{lemma}[The comb map and its inverse]\label{lem:comb}
The map $\Phi_\alpha$ is a conformal bijection from $\HH$ onto
\begin{equation}\label{eq:domain}
     \Omega_\alpha\coloneqq
     \{\pi u+iv:0<u<1,\ v>h_\alpha(u)\}.
\end{equation}
For $0<u<1$, denote by $x_u$ the unique maximizer of $g_\alpha$ on
$N_\alpha^{-1}(u)$. If $z\in\HH$ and $\Phi_\alpha(z)=\pi u+iv$
with $v\le H$, then
\begin{equation}\label{eq:inverse}
          |z-x_u|^2\le 2(8+e^H)^2\bigl(v-h_\alpha(u)\bigr).
\end{equation}
Moreover,
$\Phi_\alpha^{-1}(w)\to x_u$ as $w\to\pi u+ih_\alpha(u)$ in $\Omega_\alpha$.
\end{lemma}

\begin{proof}
\abovedisplayskip=5pt plus 1pt minus 2pt
\belowdisplayskip=5pt plus 1pt minus 2pt
\abovedisplayshortskip=2pt plus 1pt
\belowdisplayshortskip=3pt plus 1pt minus 1pt
Throughout the proof we suppress the subscript $\alpha$.

\smallskip\noindent
\emph{Step 1. Openness and connectedness of $\Omega$.}
The function $h$ is upper semicontinuous on $(0,1)$. Indeed, for $u_j\to u$ choose
maximizers $x_{u_j}$ along a subsequence realizing the upper limit.
A further subsequence converges to some $x_*$ with $N(x_*)=u$, so
$\limsup_j h(u_j)=g(x_*)\le h(u)$. Since $h$ is upper semicontinuous, so is the function
\[
 \psi(w)\coloneqq h\!\left(\frac{\operatorname{Re}w}{\pi}\right)-\operatorname{Im}w
\]
on the open strip $S\coloneqq\{w\in\mathbb C:0<\operatorname{Re}w<\pi\}$.
Hence its strict sublevel set
\[
 \Omega=\{w\in S:\psi(w)<0\}
\]
is open in $\mathbb C$. Since $h\leq\log 8$, any two points of $\Omega$
can be joined by two vertical segments and a horizontal segment at a
sufficiently large height. Thus $\Omega$ is connected.

\smallskip\noindent
\emph{Step 2. Univalence of $\Phi$.}
Write $z=x+iy$. The derivative of the logarithmic kernel is bounded
uniformly in $t$ on compact subsets of $\HH$, so $\Phi$ is holomorphic.
By \eqref{eq:phi},
\[
 0<\operatorname{Re}\Phi(z)<\pi,\qquad
 \operatorname{Re}\Phi'(z)=
        \int\frac{y}{(x-t)^2+y^2}\dd\mathcal N(t)>0 .
\]
For $z_1,z_2\in\HH$ with $z_1\ne z_2$, we get
\[
 \operatorname{Re}\frac{\Phi(z_1)-\Phi(z_2)}{z_1-z_2}
 =\int_0^1\operatorname{Re}\Phi'(z_2+s(z_1-z_2))\dd s>0 .
\]
This proves the univalence of $\Phi$.

\smallskip\noindent
\emph{Step 3. Image inclusion and the inverse estimate.}
Let $z=x+iy\in\HH$ and $\Phi(z)=\pi u+iv$.
If $|z|>4$, then $v=g(z)\ge\log(|z|-4)$.
Hence $|z|\le4+e^v$ in either case. Let $l_s\coloneqq x_u+s(z-x_u)$.
For any $t\in\supp\mathcal N$ and $0\le s\le1$,
$|l_s-t|\le8+e^v$. Since $\Phi(x_u)=\pi u+ih(u)$, we have
\begin{align*}
 \frac{y(v-h(u))}{|z-x_u|^2}
 &=\operatorname{Re}\frac{\Phi(z)-\Phi(x_u)}{z-x_u}\\
 &=\lim_{\varepsilon\downarrow0}
     \int_\varepsilon^1\int
            \frac{sy}{|l_s-t|^2}\dd\mathcal N(t)\dd s
 \ \ge\ \frac{y}{2(8+e^v)^2}.
\end{align*}
Here we used continuity at $x_u$ in the second equality. It follows
that $v>h(u)$, so $\Phi(\HH)\subset\Omega$. For $v\le H$ the same
inequality gives \eqref{eq:inverse}.

\smallskip\noindent
\emph{Step 4. Surjectivity.}
By the open mapping theorem, $\Phi(\HH)$ is open. Since $\Omega$ is
connected by Step~1, it suffices to prove that $\Phi(\HH)$ is relatively
closed in $\Omega$. Let
\[
 w_n=\Phi(z_n)\to w\in\Omega.
\]
Since $|z_n|\leq 4+e^{\operatorname{Im}w_n}$, passing to a subsequence
we may assume that $z_n\to z_*\in\overline{\HH}$. By continuity,
$w=\Phi(z_*)$. If $z_*\in\RR$, then
\begin{equation}\label{eq:boundaryheight}
 \operatorname{Im}w=g(z_*)\leq h(N(z_*))
 =h\!\left(\frac{\operatorname{Re}w}{\pi}\right),
\end{equation}
contradicting $w\in\Omega$. Hence $z_*\in\HH$ and $w\in\Phi(\HH)$.
By connectedness, $\Phi(\HH)=\Omega$.

\smallskip\noindent
\emph{Step 5. Boundary limits of $\Phi^{-1}$.}
Let $w_j\to\pi u+ih(u)$ in $\Omega$ and set $z_j=\Phi^{-1}(w_j)$.
Since $|z_j|\leq 4+e^{\operatorname{Im}w_j}$, the sequence $(z_j)$ is bounded.
By continuity, every accumulation point $x\in\overline{\HH}$ satisfies
\[
 \Phi(x)=\pi u+ih(u)\notin\Omega.
\]
Hence $x\in\RR$, and the boundary formula gives $N(x)=u$ and $g(x)=h(u)$.
By uniqueness of the maximizer, $x=x_u$. Thus $z_j\to x_u$, proving the
last assertion.
\end{proof}

For $h_\alpha(u)<H<\infty$ define
\begin{equation}\label{eq:arc}
 \Gamma_\alpha(u,H)\coloneqq\Phi_\alpha^{-1}
      \bigl(\{\pi u+iv:h_\alpha(u)<v\le H\}\bigr).
\end{equation}
By Lemma~\ref{lem:comb} the map $v\mapsto\Phi_\alpha^{-1}(\pi u+iv)$
extends continuously to $[h_\alpha(u),H]$, with the lower endpoint
mapped to $x_u$. Its image is compact and all other points are in $\HH$.
Thus the closure of this arc meets $\RR$ only at $x_u$.
For an open interval $I\subset(0,1)$, possibly $I=(0,1)$, put
\begin{equation}\label{eq:window}
                 \Sigma_\alpha(I)\coloneqq\Sigma_\alpha\cap N_\alpha^{-1}(I).
\end{equation}
The preimage in \eqref{eq:window} contains both endpoints of a gap
whenever its rank belongs to $I$. We use the convention $\DD\varnothing=0$.

To relate \eqref{eq:arc} to \eqref{eq:window}, let $I=(u_1,u_2)$ with
$0<u_1<u_2<1$ and suppose that both ranks correspond to open gaps.
Write $N_\alpha^{-1}(u_i)=[a_i,b_i]$ for $i=1,2$. Since $N_\alpha$
is nondecreasing and the maximizers lie in the interiors of the gaps,
\[
 a_1<x_{u_1}<b_1<a_2<x_{u_2}<b_2,\qquad
 N_\alpha^{-1}(I)=(b_1,a_2).
\]
Every $u\in I$ is attained on $\Sigma_\alpha$, since the endpoints of
$N_\alpha^{-1}(u)$ belong to $\Sigma_\alpha$. By \eqref{eq:window} and the
boundary formula $\Phi_\alpha(E)=\pi N_\alpha(E)$ on $\Sigma_\alpha$,
\[
 \Sigma_\alpha(I)=\Sigma_\alpha\cap(b_1,a_2)
 \qquad\text{and}\qquad
 \Phi_\alpha\bigl(\Sigma_\alpha(I)\bigr)=(\pi u_1,\pi u_2).
\]
In particular, $b_1$ and $a_2$ are excluded, whereas both endpoints of
each intervening gap map to the same point of $\pi I$.

Choose $H>\max\{h_\alpha(u_1),h_\alpha(u_2)\}$. As shown in
Figure~\ref{fig:window}, the lower endpoint $x_{u_i}$ of each arc
maps to the slit tip $\pi u_i+ih_\alpha(u_i)$, while the upper
endpoint maps to $\pi u_i+iH$.

\begin{figure}[!htbp]
\centering
\begin{paperdiagram}
\begin{tikzpicture}[paper diagram,y=1.06cm]
 \node[text=FigBlue] at (3.38,3.52) {$\HH$};
 \draw[paper axis] (0,0)--(6.76,0);
 \foreach \L/\R in {.08/.31,.39/.56,.72/.82,5.94/6.04,6.20/6.37,6.45/6.68}
   \draw[FigGray,line width=1.45pt,line cap=butt] (\L,0)--(\R,0);
 \foreach \L/\R in {2.02/2.23,2.32/2.58,2.81/3.06,3.14/3.62,
                        3.70/3.95,4.18/4.44,4.53/4.74}
   \draw[FigOrange,line width=1.9pt,line cap=butt] (\L,0)--(\R,0);
 \foreach \X/\lab in {.82/a_1,5.94/b_2}{
   \fill[FigGray] (\X,0) circle (1.3pt);
   \node[below=2pt] at (\X,0) {$\lab$};}
 \foreach \X/\lab in {2.02/b_1,4.74/a_2}{
   \draw[paper hole,draw=FigOrange] (\X,0) circle (2.05pt);
   \node[below=2pt] at (\X,0) {$\lab$};}
 \node[FigOrange,below=2pt] at (3.38,0) {$\Sigma_\alpha(I)$};
 \draw[paper edge] (1.43,0) .. controls (1.43,.91) and (1.10,1.76) .. (.68,2.83);
 \draw[paper edge] (5.33,0) .. controls (5.33,.91) and (5.66,1.76) .. (6.08,2.83);
 \foreach \X/\i in {1.43/1,5.33/2}{
   \draw[paper hole,draw=FigBlue] (\X,0) circle (2.05pt);
   \node[FigBlue,below=2pt] at (\X,0) {$x_{u_{\i}}$};}
 \fill[FigBlue] (.68,2.83) circle (1.85pt);
 \fill[FigBlue] (6.08,2.83) circle (1.85pt);
 \node[FigBlue,right] at (.99,2.22) {$\Gamma_\alpha(u_1,H)$};
 \node[FigBlue,left] at (5.77,2.22) {$\Gamma_\alpha(u_2,H)$};
 \draw[paper arrow] (6.80,1.66)--(7.99,1.66)
   node[midway,above=2pt] {$\Phi_\alpha$};
 \begin{scope}[xshift=8.25cm]
  \node[text=FigBlue] at (3.27,3.52) {$\Omega_\alpha$};
  \draw[paper axis] (0,3.72)--(0,0)--(6.54,0)--(6.54,3.72);
  \node[below=2pt] at (0,0) {$0$};
  \node[below=2pt] at (6.54,0) {$\pi$};
  \draw[paper guide] (0,2.83)--(6.54,2.83);
  \node[left] at (0,2.83) {$H$};
  \foreach \X/\Y in {.47/.37,1.02/.78,1.66/1.40,2.04/.34,2.50/.92,2.89/.32,
                     3.65/.32,4.04/.92,4.50/.34,4.88/1.40,5.52/.78,6.07/.37}
    \draw[paper slit] (\X,0)--(\X,\Y);
  \node[left=1pt,FigInk] at (1.66,1.40) {$h_\alpha(u_1)$};
  \node[right=1pt,FigInk] at (4.88,1.40) {$h_\alpha(u_2)$};
  \draw[FigOrange,line width=1.9pt,line cap=butt] (1.66,0)--(4.88,0);
  \foreach \X/\i in {1.66/1,4.88/2}{
    \draw[paper edge] (\X,1.40)--(\X,2.83);
    \fill[FigBlue] (\X,2.83) circle (1.85pt);
    \draw[paper hole,draw=FigBlue] (\X,1.40) circle (2.05pt);
    \draw[paper hole,draw=FigOrange] (\X,0) circle (2.05pt);
    \node[below=2pt] at (\X,0) {$\pi u_{\i}$};}
  \node[FigOrange,below=2pt] at (3.27,0) {$\pi I$};
 \end{scope}
\end{tikzpicture}
\end{paperdiagram}
\caption{The arcs in \eqref{eq:arc} and the local spectrum in
\eqref{eq:window}. The blue arcs map to vertical segments above the
gray slits. Open circles denote excluded endpoints. The boundary
extension of $\Phi_\alpha$ maps the orange part of the spectrum onto
$\pi I$. Only finitely many gaps and their slits are shown.}\label{fig:window}
\end{figure}

\section{From gap heights to Hausdorff dimension}\label{sec:rankdimension}

\subsection{A comparison criterion for two rank intervals}

In this section we prove Theorems~\ref{th:tail} and~\ref{th:local} assuming Theorem~\ref{th:heights}.
Recall the definition of $\Sigma_\gamma(I)$ in \eqref{eq:window}. To prove
Theorem~\ref{th:local} we shall compare two such sets obtained by translating
the interval $I$. For Theorem~\ref{th:tail} we need to change the frequency
as well. The following proposition applies to both cases.

\begin{proposition}[Comparison of rank intervals]\label{prop:rankintervals}
Let $\gamma,\gamma'\in\mathcal I$ and let $I,I'$ be open subintervals
of $(0,1)$, possibly equal to $(0,1)$. Assume that $T(u)=a+bu$,
$b>0$, maps $I$ onto $I'$. Put
\[
 B(u)\coloneqq \frac{h_{\gamma'}(Tu)}{b},\qquad u\in I.
\]
If
\begin{equation}\label{eq:rankcondition}
 \sum_{u\in I}\big|h_\gamma(u)^s-B(u)^s\big|<\infty
 \qquad\text{for any }s>0,
\end{equation}
then $\DD\Sigma_\gamma(I)=\DD\Sigma_{\gamma'}(I')$.
\end{proposition}

Only countably many terms in \eqref{eq:rankcondition} are nonzero, since
each positive height corresponds to a bounded gap. The factor $1/b$
accounts for the horizontal scaling under $T$.

Requiring \eqref{eq:rankcondition} for every $s>0$ ensures that the set of
spectral points discarded in the quasiconformal construction has Hausdorff
dimension zero. A mismatch between $h_\gamma(u)$ and $B(u)$ can obstruct
the comparison along certain arcs. By \eqref{eq:rankradii}, the lengths of
the intervals used to avoid these arcs have summable $s$-th powers for every
$s>0$. Their limsup has dimension zero by the Hausdorff--Cantelli lemma.
Only countably many other points are discarded. Thus we lose no Hausdorff
dimension in the comparison, as \eqref{eq:rankcover} shows.

We first estimate the Hausdorff dimension of a set on the diameter of a
half disk. We require boundary values only on this set, where they need
not be distinct. For the conformal case, see Hamilton~\cite{Hamilton}
and, for Borel sets, Fern\'andez and Pestana~\cite[Lemma~1]{FP}.
The proof below uses Makarov's estimate~\cite[\S5]{Makarov} for
arbitrary boundary sets. We write $D(z,r)$ for the open disk of
center $z$ and radius $r$.

We use quasiconformal maps to bypass the exceptional arcs while keeping
the factor $K$ in the boundary estimate \eqref{eq:rankboundary}
arbitrarily close to one.

\begin{qcdefinition}[$K$-quasiconformal mapping]
Let $U,V\subseteq\mathbb C$ be domains and let $1\leq K<\infty$.
An orientation-preserving homeomorphism $f:U\to f(U)\subseteq V$ is
called \emph{$K$-quasiconformal} if $f\in W^{1,2}_{\mathrm{loc}}(U;\mathbb C)$ and
\[
 \|Df(z)\|_{\mathrm{op}}^2\leq K J_f(z)
 \qquad\text{for almost every }z\in U.
\]
Here $Df$ is the real differential, $\|\cdot\|_{\mathrm{op}}$ is the Euclidean
operator norm and $J_f=\det Df$. The least admissible $K$ is the
\emph{maximal dilatation} $K(f)$.

At a point of differentiability where $J_f(z)>0$, choose orthogonal unit
vectors $e_1,e_2$ in the directions of greatest and least stretch.
The singular values $a=|Df(z)e_1|\geq b=|Df(z)e_2|$ are the semiaxis
lengths of the ellipse $Df(z)\mathbb D$ in Figure~\ref{fig:qcstretch}. Since $\|Df(z)\|_{\mathrm{op}}=a$
and $J_f(z)=ab$, the distortion inequality at $z$ is equivalent to $a/b\leq K$.
\end{qcdefinition}
\begin{fixedfigure}
\centering
\begin{paperdiagram}
\begin{tikzpicture}[paper diagram,scale=1.052]
  \begin{scope}[shift={(1.74,0)}]
    \path[paper domain] (0,0) circle[radius=1.62cm];
    \draw[paper guide] (-1.62,0)--(0,0)--(0,-1.62);
    \draw[paper edge,->] (0,0)--(1.62,0)
      node[midway,above=2pt,text=FigBlue] {$e_1$};
    \draw[FigOrange,line width=1.05pt,->] (0,0)--(0,1.62)
      node[midway,left=2pt,text=FigOrange] {$e_2$};
    \fill[FigInk] (0,0) circle[radius=1.4pt];
    \node[below left=2pt] at (0,0) {$0$};
    \node at (0,-2.08) {$\mathbb D$};
  \end{scope}
  \draw[paper arrow] (3.87,0)--(5.70,0) node[midway,above=3pt] {$Df(z)$};
  \begin{scope}[shift={(8.49,0)}]
    \begin{scope}[rotate=28]
      \path[paper domain] (0,0) ellipse[x radius=2.48cm,y radius=1.14cm];
      \draw[paper guide] (-2.48,0)--(0,0)--(0,-1.14);
      \draw[paper edge,->] (0,0)--(2.48,0);
      \draw[FigOrange,line width=1.05pt,->] (0,0)--(0,1.14);
      \node[text=FigBlue] at (1.19,.30) {$a$};
      \node[text=FigOrange] at (-.34,.56) {$b$};
      \fill[FigInk] (0,0) circle[radius=1.4pt];
      \node at (-.32,-.32) {$0$};
    \end{scope}
    \node at (0,-2.08) {$Df(z)\mathbb D$};
  \end{scope}
\end{tikzpicture}
\end{paperdiagram}
\caption{The differential $Df(z)$ maps the blue and orange radii of the unit disk
to the semiaxes of lengths $a$ and $b$, respectively. Wherever the distortion
bound holds and $J_f(z)>0$, the longer semiaxis is at most $K$ times as long
as the shorter one. For $K=1$ the ellipse is a disk.}
\label{fig:qcstretch}
\end{fixedfigure}

\begin{lemma}[Dimension at the boundary]\label{lem:rankboundary}
Let $B^+$ be an upper half disk with diameter on $\RR$. Let
$f:B^+\to\HH$ be an injective orientation-preserving
$K$-quasiconformal mapping. Assume that $E$ is a subset of the open
diameter and that for each $x\in E$ the limit
$f(x)\coloneqq \lim_{B^+\ni z\to x} f(z)$ exists and belongs to $\RR$. Then
\begin{equation}\label{eq:rankboundary}
 \DD E\le K\DD f(E).
\end{equation}
\end{lemma}

\begin{proof}
\abovedisplayskip=4pt plus 1pt minus 2pt
\belowdisplayskip=4pt plus 1pt minus 2pt
\abovedisplayshortskip=2pt plus 1pt
\belowdisplayshortskip=3pt plus 1pt minus 1pt
\emph{Step 1. Reduction to the unit disk.}
Since $B^+$ is simply connected, the Riemann mapping theorem gives a
conformal bijection $\chi:\mathbb D\to B^+$ from the unit disk.
Put $w_0\coloneqq f(\chi(0))$ and set
\[
 M(w)\coloneqq\frac{w-w_0}{w-\overline{w_0}},\qquad
 g\coloneqq M\circ f\circ\chi.
\]
The M\"obius map $M$ takes $\HH$ conformally onto $\mathbb D$ and sends
$w_0$ to $0$, with $M(\RR)=\partial\mathbb D\setminus\{1\}$.
Thus $g$ is injective, fixes $0$ and satisfies $K(g)=K(f)\leq K$.

As $B^+$ is a Jordan domain, Carath\'eodory's theorem extends $\chi$ to
a homeomorphism of the closures. Thus $E_0\coloneqq\chi^{-1}(E)\subset\partial\mathbb D$
is well defined. For $\zeta\in E_0$ the hypothesis on
$f$ gives the unrestricted limit
\[
 g(\zeta)\coloneqq\lim_{\mathbb D\ni z\to\zeta}g(z)
 =M(f(\chi(\zeta)))\in\partial\mathbb D.
\]
Schwarz reflection extends $\chi^{-1}$ across the open diameter.
The extension is locally univalent since the two sides map to opposite
sides of the unit circle. Thus $\chi^{-1}$ is locally bi-Lipschitz there,
as is $M$ on $\RR$ since $|M'(x)|=2\operatorname{Im}w_0/|x-\overline{w_0}|^2>0$.
Covering $E$ and $f(E)$ by countably many such neighborhoods and using
countable stability of Hausdorff dimension, we obtain
\[
 \DD E_0=\DD E,\qquad \DD g(E_0)=\DD M(f(E))=\DD f(E).
\]

\smallskip\noindent
\emph{Step 2. Factorization of $g$.}
The map $g$ need not be onto, so we first construct a disk self-homeomorphism.
Since $g(\mathbb D)$ is simply connected and contains $0$, choose a conformal bijection $h:\mathbb D\to g(\mathbb D)$ with $h(0)=0$. Then
$q\coloneqq h^{-1}\circ g$ is a $K$-quasiconformal self-homeomorphism of
$\mathbb D$ fixing $0$, and $g=h\circ q$ (Figure~\ref{fig:boundarydimension}).

\smallskip\noindent
\emph{Step 3. Mori's estimate for $q^{-1}$.}
Both $q$ and $q^{-1}$ are $K$-quasiconformal and fix the origin.
By~\cite[pp.~156--157]{Mori} (see also~\cite{Ahlfors}), they extend
to mutually inverse homeomorphisms of the closed disk.
Put $A\coloneqq q(E_0)\subset\partial\mathbb D$.
To estimate $\DD E_0$, we use the bound
\[
 |q^{-1}(z)-q^{-1}(w)|\leq16|z-w|^{1/K},\qquad z,w\in\overline{\mathbb D}.
\]
Indeed, a cover $\{U_j\}$ of $A$ in $\partial\mathbb D$ pulls back to a cover
of $E_0$ with $\operatorname{diam}q^{-1}(U_j)\leq16(\operatorname{diam}U_j)^{1/K}$.
Raising to the power $Ks$ and summing shows that $\mathcal H^s(A)=0$
implies $\mathcal H^{Ks}(E_0)=0$ for every $s>0$. Hence
\begin{equation}\label{eq:rankholder}
 \DD E_0\leq K\DD q(E_0).
\end{equation}

\smallskip\noindent
\emph{Step 4. Makarov's estimate for $h$.}
Although $g(\mathbb D)$ need not be a Jordan domain, the factorization
gives the boundary values of $h$ on $A$. If $\zeta\in E_0$ and $z\to q(\zeta)$ in $\mathbb D$,
then $q^{-1}(z)\to\zeta$. Hence
\[
 h^*(q(\zeta))\coloneqq\lim_{\mathbb D\ni z\to q(\zeta)}h(z)
 =\lim_{\mathbb D\ni z\to q(\zeta)}g(q^{-1}(z))
 =g(\zeta)\in\partial\mathbb D.
\]
In particular, the univalent map $h:\mathbb D\to\mathbb D$ has angular
limits on $A$ and $h^*(A)=g(E_0)$. For $0<s<1$, the gauge $\varphi(t)=t^s$
satisfies both hypotheses of Makarov's proposition~\cite[\S5, pp.~461--462]{Makarov},
since $\int_0^x\varphi(t)\,dt/t=x^s/s$ for $0<x\leq1$. Thus
\[
 \mathcal H^s_\infty(A)\leq C_s\,\mathcal H^s_\infty(g(E_0)),
\]
where $\mathcal H^s_\infty$ denotes Hausdorff content computed using arcs.
It has the same null sets as $\mathcal H^s$. If $\DD A>\DD g(E_0)$, choose
$\DD g(E_0)<s<\DD A\leq1$. Then the right side vanishes while the left
side is positive, a contradiction. Thus $\DD A\leq\DD g(E_0)$, and
\eqref{eq:rankholder} gives
\[
 \DD E=\DD E_0\leq K\DD q(E_0)\leq K\DD g(E_0)=K\DD f(E). \qedhere
\]
\end{proof}

\begin{figure}[!htbp]
\centering
\begin{paperdiagram}
\begin{tikzpicture}[paper diagram]
  \begin{scope}
    \path[paper domain] (0,0) circle[radius=1.42cm];
    \node[text=FigGreen] at (0,1.86) {$E_0=\chi^{-1}(E)$};
    \foreach \ang in {16,23,53,62,88,117,125,147,156,164}
      \path[paper point] (\ang:1.42) circle[radius=2pt];
    \draw[FigOrange,line width=.9pt] (0,0)--(33:1.42);
    \draw[FigOrange,line width=.9pt,->] (33:.67)--(33:1.02);
    \path[paper focus] (33:1.42) circle[radius=2.35pt];
    \node[text=FigOrange,right] at (1.28,.89) {$\zeta$};
    \node[text=FigBlue] at (-.60,.27) {$\mathbb D$};
    \node[text=FigInk] at (0,-1.99) {$\DD E_0$};
  \end{scope}
  \begin{scope}[shift={(5.86,0)}]
    \path[paper domain] (0,0) circle[radius=1.42cm];
    \node[text=FigGreen] at (0,1.86) {$q(E_0)$};
    \foreach \ang in {42.44,48.32,69.55,74.91,88.96,104.51,109.23,123.93,130.88,137.56}
      \path[paper point] (\ang:1.42) circle[radius=2pt];
    \draw[FigOrange,line width=.9pt] plot[smooth] coordinates {
        (0.0000,0.0000) (0.0732,0.0502) (0.1438,0.1040) (0.2117,0.1614)
        (0.2768,0.2223) (0.3389,0.2865) (0.3979,0.3539) (0.4537,0.4244)
        (0.5061,0.4979) (0.5551,0.5743) (0.6005,0.6535) (0.6423,0.7352)
        (0.6803,0.8194) (0.7144,0.9059) (0.7446,0.9947) (0.7707,1.0855)
        (0.7927,1.1781)};
    \draw[FigOrange,line width=.9pt,->] (.6005,.6535)--(.6803,.8194);
    \path[paper focus] (56.07:1.42) circle[radius=2.35pt];
    \node[text=FigOrange,right] at (.92,1.32) {$q(\zeta)$};
    \node[text=FigBlue] at (-.60,.27) {$\mathbb D$};
    \node[text=FigInk] at (0,-1.99) {$K\DD q(E_0)$};
  \end{scope}
  \begin{scope}[shift={(11.72,0)}]
    \draw[paper guide]
      (-1.42,0) arc[start angle=180,end angle=360,radius=1.42cm];
    \path[paper domain] (1.42,0) arc[start angle=0,end angle=180,radius=1.42cm]
      arc[start angle=225,end angle=315,radius=2.00818cm]--cycle;
    \node[text=FigGreen] at (0,1.86) {$g(E_0)=M(f(E))$};
    \foreach \ang in {25.01,33.92,63.25,70.33,88.65,108.92,115.13,135.03,144.90,154.99}
      \path[paper point] (\ang:1.42) circle[radius=2pt];
    \draw[FigOrange,line width=.9pt] plot[smooth] coordinates {
        (0.0000,-0.0000) (0.0492,0.0319) (0.1003,0.0651) (0.1535,0.0998)
        (0.2090,0.1365) (0.2669,0.1756) (0.3274,0.2176) (0.3908,0.2633)
        (0.4571,0.3136) (0.5262,0.3695) (0.5978,0.4322) (0.6710,0.5031)
        (0.7446,0.5834) (0.8168,0.6738) (0.8854,0.7745) (0.9485,0.8849)
        (1.0046,1.0036)};
    \draw[FigOrange,line width=.9pt,->] (.674,.503)--(.8168,.6738);
    \path[paper focus] (44.97:1.42) circle[radius=2.35pt];
    \node[text=FigOrange,right] at (1.08,1.16) {$g(\zeta)$};
    \node[text=FigBlue] at (-.60,.27) {$g(\mathbb D)$};
    \node[text=FigInk!87] at (0,-1.00) {$\partial\mathbb D$};
    \draw[FigInk!68,thin] (.30,-1.06)--(.55,-1.309);
    \node[text=FigInk] at (0,-1.99) {$K\DD g(E_0)$};
  \end{scope}
  \foreach \xc in {0,5.86,11.72}{
    \fill[FigInk] (\xc,0) circle[radius=1.45pt];
    \node[below=1pt,text=FigInk] at (\xc,0) {$0$};
  }
  \foreach \xc/\map/\kind/\result in
   {2.93/q/{$K$-quasiconformal}/Mori,8.79/h/{conformal}/Makarov}{
    \draw[paper arrow] (\xc-1.05,0)--(\xc+1.05,0);
    \node[above=1.5pt,text=FigInk] at (\xc,0) {$\map$};
    \node[below=2.5pt,text=FigInk] at (\xc,0) {\kind};
    \node[text=FigInk] at (\xc,-1.99) {$\leq$};
    \node[text=FigBlue] at (\xc,-1.59) {\result};
  }
\end{tikzpicture}
\end{paperdiagram}
\caption{The factorization $g=h\circ q$ in Lemma~\ref{lem:rankboundary}.
The first two panels show the full disk because $q$ maps $\mathbb D$ onto itself.
The third illustrates the case $f(B^+)\subsetneq\HH$, in which
$h(\mathbb D)=g(\mathbb D)=M(f(B^+))\subsetneq\mathbb D$.
The dashed arc completes the unit circle. The dots sample the three boundary
sets and the orange curves trace an approach to $\zeta\in E_0$ and its images.
Mori's estimate for $q^{-1}$ gives the first inequality and Makarov's theorem
gives the second since $h^*(q(E_0))\subset\partial\mathbb D$.}
\label{fig:boundarydimension}
\end{figure}

\subsection{Lifting past the exceptional arcs}

\begin{proof}[Proof of Proposition~\ref{prop:rankintervals}]
\abovedisplayskip=5pt plus 1pt minus 2pt
\belowdisplayskip=5pt plus 1pt minus 2pt
\abovedisplayshortskip=2pt plus 1pt
\belowdisplayshortskip=3pt plus 1pt minus 1pt
Let $\Lambda>1$ be arbitrary but fixed. We prove that
\[
 \DD\Sigma_\gamma(I)\leq\Lambda^2\DD\Sigma_{\gamma'}(I').
\]
Define
\[
 A_\Lambda(\pi u+iv)\coloneqq\pi Tu+ib\Lambda v,\qquad
 f_0\coloneqq\Phi_{\gamma'}^{-1}\circ A_\Lambda\circ\Phi_\gamma
\]
wherever the composition is defined.

\smallskip\noindent
\emph{Step 1. Exceptional arcs.}
By \eqref{eq:domain}, for $u\in I$ and $v>h_\gamma(u)$, the image
$A_\Lambda(\pi u+iv)$ fails to belong to $\Omega_{\gamma'}$ precisely when
\[
 h_\gamma(u)<v\leq B(u)/\Lambda.
\]
Enumerate the ranks satisfying $B(u)>\Lambda h_\gamma(u)$ as $u_j$ and put
\[
 H_j\coloneqq B(u_j)/\Lambda.
\]
There are at most countably many such ranks, since each $Tu_j$ is the
rank of an open gap. For every $s>0$, assumption \eqref{eq:rankcondition} gives
\[
 \begin{aligned}
 (\Lambda^s-1)\sum_j H_j^s
 &\leq\sum_j\bigl(B(u_j)^s-h_\gamma(u_j)^s\bigr)\\
 &\leq\sum_{u\in I}|B(u)^s-h_\gamma(u)^s|<\infty.
 \end{aligned}
\]
Since $H_j\leq(\log 8)/(b\Lambda)$, Lemma~\ref{lem:comb} gives
\[
 \Gamma_\gamma(u_j,H_j)\subset\overline{D(x_j,r_j)},\qquad
 r_j\coloneqq C\sqrt{H_j},
\]
where $x_j\coloneqq x_{u_j}$ and $C$ is independent of $j$.
Applying the preceding sum estimate with exponent $s/2$, we obtain
\begin{equation}\label{eq:rankradii}
 \sum_j r_j^s<\infty\qquad(s>0).
\end{equation}

\smallskip\noindent
\emph{Step 2. A quasiconformal lift.}
Set $\varepsilon\coloneqq(\Lambda-1)/(\Lambda+1)$ and
$c\coloneqq 1+\varepsilon^{-1}$. For $N\geq1$ let
\[
 E_N\coloneqq
 \left\{\,x\in\Sigma_\gamma(I):\ 
 \begin{array}{@{}l@{}}
 h_{\gamma'}(TN_\gamma(x))=0,\\[2pt]
 |x-x_j|\geq cr_j\quad(j\geq N)
 \end{array}\,
 \right\}.
\]
The first condition excludes at most countably many points, since $T$
is injective, only countably many target ranks have positive height
and each level of $N_\gamma$ meets the spectrum in at most two points.
By \eqref{eq:rankradii} and the Hausdorff--Cantelli
lemma~\cite[Lemma~2]{BV},
\[
 \DD\limsup_{j\to\infty}(x_j-cr_j,x_j+cr_j)=0.
\]
The limsup is empty if there are only finitely many exceptional arcs.
Hence, by countable stability,
\begin{equation}\label{eq:rankcover}
 \DD\Sigma_\gamma(I)=\sup_{N\geq1}\DD E_N.
\end{equation}

For $E_N\ne\varnothing$, let
\[
 d_N(t)\coloneqq\varepsilon\dist(t,E_N),\qquad
 \Psi_N(t+iy)\coloneqq t+i\bigl(y+d_N(t)\bigr).
\]
Then $\Psi_N(\HH)=\{t+is:s>d_N(t)\}$, as shown in Figure~\ref{fig:ranklift}.
\begin{figure}[!htbp]
\centering
\begin{paperdiagram}
\begin{tikzpicture}[paper diagram,scale=1.59]
  \def\liftpath{(0,.09)--(.18,0)--(.68,.25)--(1.18,0)--(1.28,.05)--(1.38,0)
     --(3.48,1.05)--(5.58,0)--(5.70,.06)--(5.82,0)--(6.96,.57)
     --(8.10,0)--(8.19,.045)--(8.28,0)--(8.67,.195)--(9.06,0)--(9.16,.05)}
  \fill[FigWash] \liftpath --(9.16,2.25)--(0,2.25)--cycle;
  \foreach \xx/\rr in {.68/.15,3.48/.65,6.96/.35,8.67/.115}{
     \filldraw[fill=FigWarm,draw=FigOrange,line width=.85pt] (\xx,0) circle[radius=\rr cm];
  }
  \draw[paper axis,->] (-.02,0)--(9.29,0);
  \node[below,text=FigInk] at (9.23,-.03) {$t$};
  \draw[FigOrange,densely dashed,line width=.46pt] (2.83,0)--(2.83,.65)--(4.13,.65)--(4.13,0);
  \foreach \base/\tip/\peak/\sx/\sy in
      {.68/.722/.110/.68/.064,3.48/3.308/.478/3.48/.255,
       6.96/7.056/.245/6.96/.136,8.67/8.64/.085/8.67/.051}{
    \draw[paper edge] (\base,0) .. controls (\sx,\sy) .. (\tip,\peak);
    \fill[FigBlue] (\tip,\peak) circle[radius=.92pt];
    \draw[paper hole,draw=FigBlue] (\base,0) circle[radius=1.14pt];
  }
  \node[text=FigBlue] at (3.137,.264) {$\Gamma_j$};
  \draw[FigOrange,line width=.65pt,->] (3.512,.024)--(4,.39);
  \node[text=FigOrange] at (3.883,.13) {$r_j$};
  \node[text=FigInk,below] at (3.48,-.067) {$x_j$};
  \draw[paper edge] \liftpath;
  \foreach \t in {.18,1.18,1.38,5.58,5.82,8.10,8.28,9.06}
     \fill[FigGreen] (\t,0) circle[radius=1.24pt];
  \node[below,text=FigGreen] at (1.31,-.085) {$\Psi_N(y)=y$};
  \node[below,text=FigGreen] at (5.70,-.085) {$E_N$};
  \node[text=FigBlue] at (1.30,1.83) {$\Psi_N(\HH)$};
  \node[text=FigBlue] (graphlabel) at (1.95,1.14) {$d_N(t)=\varepsilon\dist(t,E_N)$};
  \draw[FigBlue,->,thin] (graphlabel.south) -- (2.50,.56);
  \draw[paper arrow] (4.44,.94)--(4.44,1.51);
  \fill[FigInk] (4.44,.94) circle[radius=.98pt];
  \fill[FigBlue] (4.44,1.51) circle[radius=1.05pt];
  \node[right,text=FigInk] at (4.48,.94) {$z$};
  \node[above,text=FigBlue] at (4.44,1.60) {$\Psi_N(z)$};
  \draw[paper guide] (5.82,0)--(5.82,.57)--(6.96,.57);
  \node[left,text=FigInk] at (5.81,.31) {$\varepsilon\ell$};
  \node[above,text=FigInk] at (6.36,.58) {$\ell$};
  \node[text=FigBlue] at (7.35,1.83) {$\operatorname{Lip}(d_N)\leq\varepsilon$};
\end{tikzpicture}
\end{paperdiagram}
\caption{The orange auxiliary disks $\overline{D(x_j,r_j)}$ cover the blue exceptional
arcs $\Gamma_j=\Gamma_\gamma(u_j,H_j)$. On each arc, $A_\Lambda\circ\Phi_\gamma$
takes values on a slit of the target comb, outside $\Omega_{\gamma'}$.
Thus $f_0=\Phi_{\gamma'}^{-1}\circ A_\Lambda\circ\Phi_\gamma$ is undefined on $\Gamma_j$.
The lift $\Psi_N$ fixes $E_N$ pointwise and keeps the shaded image $\Psi_N(\HH)$
clear of the arcs with $j\geq N$ by avoiding the corresponding disks.
The dashed rectangle encloses the upper half of one such disk.}
\label{fig:ranklift}
\end{figure}

For the inverse change of variables flattening a Lipschitz graph, see
Weber~\cite[\S5.2, p.~42, after (5.2.5)]{Weber}.
Bishop~\cite[pp.~625--626]{Bishop} constructs a related quasiconformal
map onto a sawtooth domain fixing a prescribed compact subset of the
unit circle pointwise.

Translating each vertical line by $i d_N(t)$ gives a sense-preserving
homeomorphism of the plane that fixes $E_N$ pointwise. Since the distance
function is $1$-Lipschitz,
\[
 (1-\varepsilon)|z-w|\leq|\Psi_N(z)-\Psi_N(w)|
 \leq(1+\varepsilon)|z-w|.
\]
As a Lipschitz map, $\Psi_N$ belongs to $W^{1,2}_{\mathrm{loc}}$ and is differentiable
almost everywhere by Rademacher's theorem. At each point of differentiability,
the preceding estimate places both singular values of $D\Psi_N$ in
$[1-\varepsilon,1+\varepsilon]$. Taking their ratio gives
$K(\Psi_N)\leq(1+\varepsilon)/(1-\varepsilon)=\Lambda$.
For $j\geq N$ and $|t-x_j|\leq r_j$ we have
\[
 \varepsilon\dist(t,E_N)
 \geq\varepsilon\bigl(\dist(x_j,E_N)-|t-x_j|\bigr)
 \geq\varepsilon(c-1)r_j=r_j.
\]
Hence $\operatorname{Im}\Psi_N(t+iy)\geq y+r_j>r_j$ for $y>0$. It follows that
\begin{equation}\label{eq:rankavoid}
 \Psi_N(\HH)\cap\bigcup_{j\geq N}\overline{D(x_j,r_j)}=\varnothing.
\end{equation}

\smallskip\noindent
\emph{Step 3. Boundary comparison.}
Fix $x\in E_N$. Since $h_{\gamma'}(Tu_j)>0$ for every $j$, we have
$N_\gamma(x)\notin\{u_j\}_j$. Moreover,
\[
 \Psi_N(x)=x,\qquad \Phi_\gamma(x)=\pi N_\gamma(x).
\]
By continuity, there exists an upper half disk $B_x^+$ centered at $x$ such that
\[
 \frac{1}{\pi}\operatorname{Re}(\Phi_\gamma\circ\Psi_N)(z)
 \in I\setminus\{u_j:j<N\},\qquad z\in B_x^+.
\]
Together with \eqref{eq:rankavoid}, this excludes all exceptional arcs. In particular,
\[
 V\coloneqq\Phi_\gamma(\Psi_N(B_x^+))\subset\Omega_\gamma,\qquad
 A_\Lambda(V)\subset\Omega_{\gamma'}.
\]
Consequently, the map
\[
 f_N\coloneqq f_0\circ\Psi_N
 =\Phi_{\gamma'}^{-1}\circ A_\Lambda\circ\Phi_\gamma\circ\Psi_N
 \colon B_x^+\longrightarrow\HH
\]
is well defined. All four factors are injective on their respective domains,
so $f_N$ is injective on $B_x^+$. The two comb maps are conformal,
while $A_\Lambda$ and $\Psi_N$ have dilatation at most $\Lambda$ each.
Hence $K(f_N)\leq\Lambda^2$ (Figure~\ref{fig:rankchain}).
\begin{figure}[!htbp]
\centering
\begin{paperdiagram}
\begin{tikzpicture}[paper diagram]
  \begin{scope}[shift={(1.04,0)}]
    \node at (0,2.48) {$B_x^+$};
    \path[paper domain] (-.94,0) arc[start angle=180,end angle=0,radius=.94cm]--cycle;
    \draw[paper axis] (-1.04,0)--(1.04,0);
    \draw[paper axis] (0,.055)--(0,-.17) node[below=1.4pt] {$x$};
    \path[paper point] (-.46,0) circle[radius=2pt];
    \node[below,text=FigGreen] at (-.46,-.17) {$y$};
  \end{scope}
  \begin{scope}[shift={(4.25,0)}]
    \node at (0,2.48) {$\Psi_N(B_x^+)$};
    \path[paper domain] plot[domain=180:0,samples=95,variable=\a]
      ({.94*cos(\a)},{.94*sin(\a)+(1/3)*min(abs(.94*cos(\a)+.46),abs(.94*cos(\a)),abs(.94*cos(\a)-.72))})
      --(.72,0)--(.36,.12)--(0,0)--(-.23,.076667)--(-.46,0)--(-.94,.16)--cycle;
    \draw[paper axis] (-1.04,0)--(1.04,0);
    \path[paper point] (-.46,0) circle[radius=2pt];
    \node[below,text=FigGreen] at (-.46,-.17) {$y$};
  \end{scope}
  \def\windowshape{(-.82,.29)
     .. controls (-.86,.79) and (-.47,1.02) .. (-.12,1.01)
     .. controls (.40,1.00) and (.81,.84) .. (.82,.29)
     --(.66,0)--(.40,.31)--(.10,0)--(-.10,.17)--(-.35,0)--(-.57,.42)--cycle}
  \begin{scope}[shift={(7.46,0)}]
    \node at (0,2.48) {$V\subset\Omega_\gamma$};
    \begin{scope}[yscale=.8]
       \path[paper domain] \windowshape;
    \end{scope}
    \draw[paper axis] (-1,1.76)--(-1,0)--(1,0)--(1,1.76);
    \foreach \t/\h in {-.90/.48,-.57/.24,-.10/.08,.40/.175,.91/.58}
        \draw[paper slit] (\t,0)--(\t,\h);
    \path[paper point] (-.35,0) circle[radius=2pt];
    \node[below,text=FigGreen] at (-.35,-.17) {$\pi u$};
  \end{scope}
  \begin{scope}[shift={(10.67,0)}]
    \node at (0,2.48) {$A_\Lambda(V)\subset\Omega_{\gamma'}$};
    \begin{scope}[yscale=1.6]
        \path[paper domain] \windowshape;
    \end{scope}
    \draw[paper axis] (-1,1.76)--(-1,0)--(1,0)--(1,1.76);
    \foreach \t/\h in {-.90/.67,-.57/.56,-.10/.17,.40/.36,.91/.46}
       \draw[paper slit] (\t,0)--(\t,\h);
    \path[paper point] (-.35,0) circle[radius=2pt];
    \node[below,text=FigGreen] at (-.35,-.17) {$\pi Tu$};
  \end{scope}
  \begin{scope}[shift={(13.88,0)}]
    \node at (0,2.48) {$f_N(B_x^+)$};
    \path[paper domain] (-.85,.18)
      .. controls (-1.02,.69) and (-.80,1.23) .. (-.15,1.34)
      .. controls (.65,1.48) and (1.02,.93) .. (.86,.28)
      .. controls (.78,.13) and (.70,.015) .. (.58,0)
      .. controls (.44,.02) and (.32,.33) .. (.19,.22)
      .. controls (.09,.17) and (.075,0) .. (-.04,0)
      .. controls (-.15,0) and (-.20,.15) .. (-.28,.105)
      .. controls (-.37,.03) and (-.39,0) .. (-.47,0)
      .. controls (-.64,0) and (-.73,.26) .. (-.85,.18)--cycle;
    \draw[paper axis] (-1.04,0)--(1.04,0);
    \path[paper point] (-.47,0) circle[radius=2pt];
    \node[below,text=FigGreen] at (-.47,-.17) {$y'$};
  \end{scope}
  \foreach \t/\m/\k in {2.645/{\Psi_N}/{K\leq\Lambda},5.855/{\Phi_\gamma}/{K=1},
                           9.065/{A_\Lambda}/{K=\Lambda},12.275/{\Phi_{\gamma'}^{-1}}/{K=1}}{
    \draw[paper arrow] (\t-.49,.96)--(\t+.49,.96);
    \node[above,text=FigInk] at (\t,1.035) {$\m$};
    \node[below,text=FigInk,font=\scriptsize] at (\t,.875) {$\k$};
  }
  \node[text=FigInk] at (7.46,-1.04)
    {$K(f_N)\leq K(A_\Lambda)\,K(\Psi_N)\leq\Lambda^2$};
\end{tikzpicture}
\end{paperdiagram}
\caption{The four factors of $f_N$. Blue regions show successive images of
$B_x^+$ schematically. The gray slits lie outside the blue regions. The dots
track $y\in E_N\cap J_x$ with $u=N_\gamma(y)$ and $N_{\gamma'}(y')=Tu$.}
\label{fig:rankchain}
\end{figure}

Let $J_x$ be the open diameter of $B_x^+$. For every $y\in E_N\cap J_x$,
putting $u=N_\gamma(y)$, we have
\[
 \lim_{B_x^+\ni z\to y}(A_\Lambda\circ\Phi_\gamma\circ\Psi_N)(z)=\pi Tu.
\]
Since $h_{\gamma'}(Tu)=0$, the level set $N_{\gamma'}^{-1}(Tu)$
consists of a single point $y'\in\Sigma_{\gamma'}(I')$ by Section~2.1.
Lemma~\ref{lem:comb} gives
\[
 \lim_{B_x^+\ni z\to y}f_N(z)=y'\in\Sigma_{\gamma'}(I').
\]
Thus the boundary correspondence for $y\in E_N\cap J_x$ is
\[
 y\xmapsto{\ \Psi_N\ }y
 \xmapsto{\ \Phi_\gamma\ }\pi u
 \xmapsto{\ A_\Lambda\ }\pi Tu
 \xmapsto{\ \Phi_{\gamma'}^{-1}\ }y'.
\]
The last arrow denotes a limit within $\Omega_{\gamma'}$. We need injectivity
only on $B_x^+$. Applying Lemma~\ref{lem:rankboundary} to $f_N$ with
$E=E_N\cap J_x$ and $K=\Lambda^2$ yields
\[
 \DD(E_N\cap J_x)\leq\Lambda^2\DD f_N(E_N\cap J_x)\leq\Lambda^2\DD\Sigma_{\gamma'}(I').
\]
Taking a countable subcover of $E_N$ by the intervals $J_x$ and
using \eqref{eq:rankcover}, we obtain
\[
 \DD\Sigma_\gamma(I)\leq\Lambda^2\DD\Sigma_{\gamma'}(I').
\]
Letting $\Lambda\downarrow1$ gives the desired inequality.
The reverse inequality follows by applying the same argument to $T^{-1}$, since
\[
 \begin{aligned}
 &\sum_{v\in I'}|h_{\gamma'}(v)^s-b^sh_\gamma(T^{-1}v)^s|\\
 &\qquad=b^s\sum_{u\in I}|B(u)^s-h_\gamma(u)^s|<\infty.
 \end{aligned}
 \qedhere
\]
\end{proof}

\subsection{Local dimension by translation of ranks}

\begin{proof}[Proof of Theorem~\ref{th:local}]
\abovedisplayskip=4pt plus 1pt minus 2pt
\belowdisplayskip=4pt plus 1pt minus 2pt
\abovedisplayshortskip=2pt plus 1pt
\belowdisplayshortskip=3pt plus 1pt minus 1pt
Fix $\alpha\in\mathcal I$. For every nonempty open interval $I'\subset(0,1)$ we claim
\begin{equation}\label{eq:ranklocal}
 \DD\Sigma_\alpha(I')=D(\alpha).
\end{equation}

\smallskip\noindent
\emph{Step 1. Translation of ranks.}
For $m\in\ZZ\setminus\{0\}$ put $T_m(u)\coloneqq\{u+m\alpha\}$.
On each component $I$ of $T_m^{-1}(I')\cap(0,1)$ this is a translation.
It sends $\{k\alpha\}\in I$ to $\{(k+m)\alpha\}$, and its inverse sends
$\{\ell\alpha\}\in T_m(I)$ to $\{(\ell-m)\alpha\}$. Neither image is zero.
Thus $T_m$ matches the label ranks in $I$ and $T_m(I)$ bijectively.

\smallskip\noindent
\emph{Step 2. Bounded variation of the heights.}
Fix $s>0$ and put $a_k\coloneqq h_{\alpha,k}^s$ for $k\ne0$ and $a_0\coloneqq a_1$.
By symmetry and the first assertion of Theorem~\ref{th:heights},
\[
 a_{-k}=a_k,\qquad a_k\ge a_{k+1}\ge0\quad(k\ge1).
\]
Thus $\sum_{k\in\ZZ}|a_{k+1}-a_k|\le2a_1$. For $m>0$ we have
$|a_{k+m}-a_k|\le\sum_{j=0}^{m-1}|a_{k+j+1}-a_{k+j}|$.
Summing over $k$ gives the same bound for each $j$. For $m<0$ we
replace $k$ by $k+m$. Hence
\begin{equation}\label{eq:rankvariation}
 \sum_{k\in\ZZ}|a_{k+m}-a_k|
 \le |m|\sum_{k\in\ZZ}|a_{k+1}-a_k|\le2|m|a_1 .
\end{equation}
The heights vanish outside the set of label ranks by Lemma~\ref{lem:levels}.
It follows that the sum in \eqref{eq:rankcondition} for $T_m|_I$
is bounded by the left hand side of \eqref{eq:rankvariation}.
By Proposition~\ref{prop:rankintervals},
\[
 \DD\Sigma_\alpha(I)=\DD\Sigma_\alpha(T_m(I))
 \le\DD\Sigma_\alpha(I').
\]

\smallskip\noindent
\emph{Step 3. A finite cover of the rank circle.}
Since $\alpha$ is irrational, the translates $I'-m\alpha$,
$m\in\ZZ\setminus\{0\}$, cover $\RR/\ZZ$. Take a finite subcover
and split each of its members at $0$ if necessary. The resulting rank intervals cover $(0,1)$.
Only the two extreme points of $\Sigma_\alpha$ have ranks $0$ or $1$.
Thus Step~2 and finite stability of Hausdorff dimension give
$D(\alpha)\le\DD\Sigma_\alpha(I')$. The opposite inequality follows
from inclusion, proving \eqref{eq:ranklocal}.

\smallskip\noindent
\emph{Step 4. From rank intervals to energy intervals.}
Let $J$ be an open interval meeting $\Sigma_\alpha$. Since
$\supp\mathcal N_\alpha=\Sigma_\alpha$, we have
$\mathcal N_\alpha(J)>0$. Choose $E_1<E_2$ in $J$ such that
$N_\alpha(E_1)<N_\alpha(E_2)$. By monotonicity of $N_\alpha$,
\[
 \Sigma_\alpha\big((N_\alpha(E_1),N_\alpha(E_2))\big)
 \subset \Sigma_\alpha\cap(E_1,E_2)\subset\Sigma_\alpha\cap J.
\]
By \eqref{eq:ranklocal}, the leftmost set has dimension $D(\alpha)$,
while the rightmost set has dimension at most $D(\alpha)$. Finally,
any nonempty relatively open subset $V$ of $\Sigma_\alpha$ contains
$\Sigma_\alpha\cap J$ for some such $J$. This proves the assertion
for $V$ as well.
\end{proof}

\subsection{Changing frequency and proving tail invariance}

\begin{proof}[Proof of Theorem~\ref{th:tail}]
\abovedisplayskip=4pt plus 1pt minus 2pt
\belowdisplayskip=4pt plus 1pt minus 2pt
\abovedisplayshortskip=2pt plus 1pt
\belowdisplayshortskip=3pt plus 1pt minus 1pt
We first prove $D(S\alpha)=D(\alpha)$ and then pass to $G$.

\smallskip\noindent
\emph{Step 1. Matching the labels.}
Fix $\alpha\in\mathcal I$. Put $\beta=S\alpha=\alpha/(1+\alpha)$,
$c\coloneqq1-\beta$ and
\begin{equation}\label{eq:rankchange}
 T(u)\coloneqq\beta+cu,\qquad T:(0,1)\longrightarrow(\beta,1).
\end{equation}
Since $c\alpha=\beta$, we have
$c(\ZZ+\alpha\ZZ)=c\ZZ+\beta\ZZ=\ZZ+\beta\ZZ$.
Thus $T$ maps the label ranks in $(0,1)$ bijectively onto the label
ranks in $(\beta,1)$. For $k\ge1$, set $t_k\coloneqq\{k\alpha\}$
and $\ell_k\coloneqq k+\lfloor k\alpha\rfloor$.
Since $ct_k=\ell_k\beta-\lfloor k\alpha\rfloor$,
\begin{equation}\label{eq:ranklabels}
 T(t_k)=\{(\ell_k+1)\beta\},\qquad T(1-t_k)=\{-\ell_k\beta\}.
\end{equation}

\smallskip\noindent
\emph{Step 2. A telescoping bound for the paired labels.}
Fix $s>0$ and write $a_k\coloneqq h_{\alpha,k}^s$ and
$b_j\coloneqq(h_{\beta,j}/c)^s$. Theorem~\ref{th:heights} gives
$b_j\ge b_{j+1}$ and
\begin{equation}\label{eq:rankchain}
 b_{\ell_k+1}\le a_k\le b_{\ell_k},\qquad
 |a_k-b_{\ell_k}|+|a_k-b_{\ell_k+1}|=b_{\ell_k}-b_{\ell_k+1}.
\end{equation}
Off the label ranks, both $h_\alpha(u)$ and $h_\beta(Tu)$ vanish by
Lemma~\ref{lem:levels}(i). Pairing $t_k$ with $1-t_k$ and using
symmetry and the strict increase of $\ell_k$, we obtain
\begin{equation}\label{eq:ranktelescoping}
 \begin{aligned}
 \sum_{0<u<1}\left|h_\alpha(u)^s-
       \left(\frac{h_\beta(Tu)}{c}\right)^s\right|
 &=\sum_{k\ge1}(b_{\ell_k}-b_{\ell_k+1})\\
 &\le\sum_{j\ge1}(b_j-b_{j+1})\le b_1.
 \end{aligned}
\end{equation}

\smallskip\noindent
\emph{Step 3. Invariance under $S$.}
By \eqref{eq:ranktelescoping}, $T$ satisfies \eqref{eq:rankcondition}.
Proposition~\ref{prop:rankintervals} and reflection in the energy variable give
\begin{equation}\label{eq:rankS}
 D(\alpha)=\DD\Sigma_\beta((\beta,1))=D(\beta).
\end{equation}
Indeed, $\Sigma_\alpha((0,1))$ omits only the two extreme points of
$\Sigma_\alpha$. Since $N_\beta(-E)=1-N_\beta(E)$ and $\beta<1/2$,
$\Sigma_\beta((\beta,1))$ and its reflection together cover
$\Sigma_\beta$ except for its two extreme points.

\smallskip\noindent
\emph{Step 4. Gauss invariance and common tails.}
We now use the symmetry $D(Rx)=D(x)$ for $R(x)=1-x$ from
Section~2.1.
Since $S^m(x)=x/(1+mx)$, every inverse branch of $G$ has the form
$x\mapsto 1/(n+x)=S^{n-1}(R(Sx))$, $n\ge1$. By Step~3 each such
branch preserves $D$. Taking $x=G\alpha$ and $n=\lfloor1/\alpha\rfloor$ gives
\begin{equation}\label{eq:rankGauss}
 D(G\alpha)=D(\alpha),\qquad \alpha\in\mathcal I.
\end{equation}
If $G^m\alpha=G^n\alpha'$, iteration yields
$D(\alpha)=D(G^m\alpha)=D(G^n\alpha')=D(\alpha')$.
Conversely, $\alpha$ and $G\alpha$ share a tail.

\smallskip\noindent
\emph{Step 5. Almost sure constancy.}
By Lemma~\ref{lem:levels}, $\alpha\mapsto\Sigma_\alpha$ is continuous in the
Hausdorff metric. Since $K\mapsto\DD K$ is Borel on the space of nonempty
compact subsets of $[-4,4]$ by Mattila and Mauldin~\cite[Theorem~2.1(b)]{MM},
$D$ is Borel. By \cite[Theorem~3.7]{EW}, $G$ is ergodic with respect to
the Gauss measure
\begin{equation}\label{eq:gaussmeasure}
 d\mu(x)=\frac{dx}{(1+x)\log 2}.
\end{equation}
Thus $D$ is constant $\mu$-almost everywhere by \eqref{eq:rankGauss}.
Since $\mu$ is equivalent to Lebesgue measure, the result follows.
\end{proof}

\section{Finite interlacing and the ordering of gap heights}\label{sec:fin4}

Recall that $S\alpha=\alpha/(1+\alpha)$. Let $r/p$ be a reduced
fraction in $(0,1)$ and put $q\coloneqq p+r$. Then
\[
 S(r/p)=\frac rq,\qquad 1-S(r/p)=\frac pq.
\]
In this section we compare the absolute critical values of the Chambers
polynomials associated with $r/p$ and $r/q$. As we shall see, the main
point in passing to irrational frequencies is to keep the gap label fixed.
Since $r/q$ and $p/q$ give rise to the same polynomial, we use $r/q$
when we consider the labels and $p/q$ when we study the transfer matrices.

\subsection{Chambers polynomials and finite interlacing}

Let $0<a<b$ be relatively prime integers. In the sequel $x$ denotes
the energy and $z$ denotes the phase in radians. Write
\[
 A_x(z)\coloneqq \begin{pmatrix}x-2\cos z&-1\\1&0\end{pmatrix},\qquad
 T_{a/b}(x,z)\coloneqq A_x\bigl(z+2\pi(b-1)a/b\bigr)\cdots A_x(z).
\]
In our normalization the Chambers formula~\cite{Chambers} reads
\begin{equation}\label{f:Ch}
 \operatorname{tr} T_{a/b}(x,z)=P_{a/b}(x)-2\cos(bz),
\end{equation}
where $P_{a/b}$ is a monic polynomial of degree $b$. Indeed,
$\operatorname{tr} T_{a/b}(x,\cdot)$ is a trigonometric polynomial of
degree at most $b$. Replacing $z$ by $z+2\pi a/b$ amounts to a cyclic
permutation of the factors. Since $(a,b)=1$, the only possible Fourier
indices are $0,\pm b$. The coefficients at $\pm b$ are
\[
 (-1)^b\prod_{m=0}^{b-1}e^{\pm 2\pi ima/b}
   =(-1)^b e^{\pm i\pi a(b-1)}=-1.
\]
For the last equality we use the fact that $a$ is odd if $b$ is even.
The coefficient of $x^b$ is one. Moreover, replacing $(z,a)$ by
$(-z,b-a)$ leaves each factor unchanged. Thus $P_{(b-a)/b}=P_{a/b}$.

For $z,\xi\in\RR$, denote by $B_{a/b}(z,\xi)$ the restriction of
$H_{1,a/b,z/(2\pi)}$ to $0,\ldots,b-1$ with the boundary condition
$u_{m+b}=e^{i\xi}u_m$. The two shifts are adjoints of one another,
so this is a Hermitian matrix of norm at most $4$. Iterating the
difference equation gives
\[
 T_{a/b}(x,z)\binom{u_0}{u_{-1}}=\binom{u_b}{u_{b-1}}
             =e^{i\xi}\binom{u_0}{u_{-1}}.
\]
Conversely, the solution with any nonzero initial vector satisfying
this identity has the required boundary condition at all sites by
periodicity and uniqueness for the recurrence. As
$\det T_{a/b}(x,z)=1$, the eigenvalue equation is equivalent to
\begin{equation}\label{f:floquet}
 P_{a/b}(x)=2\cos(bz)+2\cos\xi.
\end{equation}
In fact, if $\xi\notin\pi\ZZ$, the multipliers $e^{i\xi}$ and $e^{-i\xi}$
are distinct. The initial vector $(u_0,u_{-1})^t$ belongs to the
one-dimensional eigenspace associated with $e^{i\xi}$ and determines $u$
uniquely. Thus all the eigenvalues of the Hermitian matrix $B_{a/b}(z,\xi)$
are simple. Comparing two monic polynomials of degree $b$, we get
\[
 \det(xI-B_{a/b}(z,\xi))=P_{a/b}(x)-2\cos(bz)-2\cos\xi.
\]
By continuity this holds for all $\xi$. For $b=2$ the two terms
corresponding to the two neighbors are added in the same off-diagonal
entry of $B_{a/b}$, giving $1+e^{-i\xi}$ and $1+e^{i\xi}$ in the
upper and lower entries, respectively.

Given $-4<t<4$, take $bz=\xi=\arccos(t/4)$. It follows that
$P_{a/b}(x)=t$ has $b$ simple real roots. Denote the zeros of
$P_{a/b}$ by $x_1<\cdots<x_b$ and define
\begin{equation}\label{f:peak}
 C_{a/b,j}\coloneqq \max_{x_j\le x\le x_{j+1}}|P_{a/b}(x)|,\qquad 1\le j<b.
\end{equation}
By Rolle's theorem $P_{a/b}'$ has precisely one zero in each
$(x_j,x_{j+1})$. The $b-1$ zeros so obtained exhaust its degree
and are simple. In each such interval the sign of $P_{a/b}$ is constant,
and the unique critical point realizes the maximum in \eqref{f:peak}.
In particular, $C_{a/b,j}\ge4$. Otherwise the value
of $P_{a/b}$ at this critical point would belong to $(-4,4)$ and
would have a multiple preimage. Let $J\coloneqq \operatorname{diag}(1,-1)$.
It follows from $JA_{-x}(z+\pi)J=-A_x(z)$ and \eqref{f:Ch} that
\[
 P_{a/b}(-x)=(-1)^bP_{a/b}(x),\qquad C_{a/b,b-j}=C_{a/b,j}.
\]

The following result is the main ingredient in the proof of Theorem~\ref{th:heights}.

\begin{theorem}[Finite interlacing]\label{f:finite}
Let $r,p$ be relatively prime integers with $1\le r<p$ and $p$ even. Put $q=p+r$. For
$1\le k<p/2$, let $j\in\{1,\ldots,p-1\}$ be given by $j\equiv kr\pmod p$.
Then
\begin{equation}\label{f:ineq}
 C_{p/q,j}>C_{r/p,j}>C_{p/q,j+r}.
\end{equation}
\end{theorem}

Notice that $k$ is the label, while $j$ is the position of the
critical point counted from the left. They are related by
$j/p=\{kr/p\}$. The restriction $k<p/2$ does not imply $j<p/2$.
For instance, if $p=8$, $r=5$ and $k=3$, then $j=7$.

\smallskip\noindent
\textit{An example with three peaks.}
Take $r=1$, $p=4$ and $k=1$. Then $q=5$ and $j=1$.
Taking $z=0$ and multiplying the four and five matrices, respectively,
in \eqref{f:Ch}, we get
\[
 P_{1/4}(x)=x^4-8x^2+4,\qquad
 P_{4/5}(x)=x^5-10x^3+cx,\quad
 c\coloneqq 5\bigl(3-2\cos(2\pi/5)\bigr).
\]
We have $C_{1/4,1}=|P_{1/4}(-2)|=12$. Since
$P_{4/5}(2)=-13-5\sqrt5<0$, the two positive zeros of $P_{4/5}$
lie on opposite sides of $2$. Consequently $C_{4/5,1}>12$ by
symmetry. On the other hand, $P_{4/5}'(0)>0>P_{4/5}'(1)$.
The first positive critical point $\xi$ belongs to $(0,1)$ and
\[
 C_{4/5,2}=P_{4/5}(\xi)<c\xi<c=\tfrac52(7-\sqrt5)<12.
\]
Thus $C_{4/5,1}>C_{1/4,1}>C_{4/5,2}$, as shown in
Figure~\ref{f:ex}. For $j=3$ the inequalities are reversed by
symmetry. This index corresponds to $k=-1$ modulo $4$ and lies
outside the range of labels in Theorem~\ref{f:finite}.

\begin{figure}[!htbp]
\centering
\begin{paperdiagram}
\begin{tikzpicture}[paper diagram,x=1.967cm,y=.112cm]
 \foreach \offset in {0,7.83}{
  \begin{scope}[xshift=\offset cm]
   \draw[paper axis,->] (-3,0)--(.18,0) node[right] {$x$};
   \draw[paper axis,->] (-3,0)--(-3,35);
   \foreach \xx in {-3,-2,-1,0}{
    \draw[paper axis] (\xx,0)--(\xx,-.8) node[paper tick,below] {$\xx$};}
   \foreach \yy in {12,30}{
    \draw[paper axis] (-3,\yy)--(-3.04,\yy) node[paper tick,left] {$\yy$};}
   \draw[paper guide] (-3,12)--(0,12);
  \end{scope}}
 \begin{scope}
  \node[anchor=east,text=FigBlue] at (0,34) {$|P_{1/4}(x)|$};
  \draw[paper graph] (-3,13)
    .. controls (-2.95534,10.32051) and (-2.91068,7.91613) .. (-2.86603,5.75865)
    .. controls (-2.82137,3.60118) and (-2.77671,1.6906) .. (-2.73205,0)
    .. controls (-2.67105,2.3094) and (-2.61004,4.20849) .. (-2.54904,5.76202)
    .. controls (-2.48803,7.31554) and (-2.42703,8.5235) .. (-2.36603,9.44615)
    .. controls (-2.30502,10.3688) and (-2.24402,11.00614) .. (-2.18301,11.41394)
    .. controls (-2.12201,11.82174) and (-2.061,12) .. (-2,12)
    .. controls (-1.93962,12) and (-1.87924,11.82537) .. (-1.81886,11.52151)
    .. controls (-1.75849,11.21764) and (-1.69811,10.78454) .. (-1.63773,10.26329)
    .. controls (-1.57735,9.74203) and (-1.51697,9.13263) .. (-1.45659,8.47185)
    .. controls (-1.39621,7.81108) and (-1.33584,7.09893) .. (-1.27546,6.36788)
    .. controls (-1.21508,5.63684) and (-1.1547,4.8869) .. (-1.09432,4.14622)
    .. controls (-1.03394,3.40555) and (-0.97356,2.67414) .. (-0.91319,1.97587)
    .. controls (-0.85281,1.2776) and (-0.79243,0.61246) .. (-0.73205,0)
    .. controls (-0.67105,0.6188) and (-0.61004,1.18381) .. (-0.54904,1.67933)
    .. controls (-0.48803,2.17484) and (-0.42703,2.60085) .. (-0.36603,2.94615)
    .. controls (-0.30502,3.29145) and (-0.24402,3.55604) .. (-0.18301,3.73317)
    .. controls (-0.12201,3.91031) and (-0.061,4) .. (0,4);
  \path[paper focus] (-2,12) circle (2.25pt) node[above=2.2pt,text=FigOrange] {$C_{1/4,1}$};
 \end{scope}
 \begin{scope}[xshift=7.83cm]
  \node[anchor=east,text=FigBlue] at (0,34) {$|P_{4/5}(x)|$};
  \draw[paper graph] (-3,8.72949)
    .. controls (-2.97855,5.57822) and (-2.9571,2.67532) .. (-2.93565,0)
    .. controls (-2.87176,7.96863) and (-2.80787,13.92395) .. (-2.74397,18.36357)
    .. controls (-2.68008,22.8032) and (-2.61619,25.72678) .. (-2.5523,27.55785)
    .. controls (-2.48841,29.38892) and (-2.42452,30.12714) .. (-2.36063,30.12714)
    .. controls (-2.29479,30.12714) and (-2.22895,29.34325) .. (-2.16312,28.09278)
    .. controls (-2.09728,26.8423) and (-2.03144,25.12482) .. (-1.96561,23.19179)
    .. controls (-1.89977,21.25877) and (-1.83393,19.10979) .. (-1.7681,16.9365)
    .. controls (-1.70226,14.7632) and (-1.63643,12.56518) .. (-1.57059,10.48024)
    .. controls (-1.50475,8.39531) and (-1.43892,6.42307) .. (-1.37308,4.65352)
    .. controls (-1.30724,2.88398) and (-1.24141,1.31673) .. (-1.17557,0)
    .. controls (-1.1176,1.1595) and (-1.05962,2.12552) .. (-1.00164,2.88824)
    .. controls (-0.94367,3.65096) and (-0.88569,4.2106) .. (-0.82772,4.57565)
    .. controls (-0.76974,4.94071) and (-0.71177,5.11141) .. (-0.65379,5.11141)
    .. controls (-0.59931,5.11141) and (-0.54483,4.96093) .. (-0.49035,4.6893)
    .. controls (-0.43586,4.41766) and (-0.38138,4.02502) .. (-0.3269,3.54769)
    .. controls (-0.27241,3.07036) and (-0.21793,2.5085) .. (-0.16345,1.90309)
    .. controls (-0.10897,1.29768) and (-0.05448,0.64888) .. (0,0);
  \path[paper focus] (-2.36063,30.12714) circle (2.25pt);
  \node[right,text=FigOrange] at (-2.28,30.15) {$C_{4/5,1}$};
  \path[paper focus] (-.65379,5.11141) circle (2.25pt) node[above=1.7pt,text=FigOrange] {$C_{4/5,2}$};
 \end{scope}
\end{tikzpicture}
\end{paperdiagram}
\caption{The three critical values in \eqref{f:ineq} for $r=1$, $p=4$.
The dashed lines mark height $12$. On the right, the two maxima
are approximately $30.127$ and $5.111$.}\label{f:ex}
\end{figure}

We first deduce Theorem~\ref{th:heights} from Theorem~\ref{f:finite}.
The proof of Theorem~\ref{f:finite} is given in Sections~4.4 and~4.5.

\subsection{From polynomial peaks to gap heights}

We first compare the distribution of the zeros of a Chambers polynomial
with the density of states. For the upper bound we follow the maximizing
points of the polynomials. For the lower bound we evaluate the
polynomials at a single point in the limiting gap.

\begin{lemma}[Convergence at a fixed label]\label{f:lim}
Let $a_i/b_i\to\alpha\in\mathcal I$, where $0<a_i<b_i$ and
$(a_i,b_i)=1$. Fix
$k\in\ZZ\setminus\{0\}$. For $b_i>|k|$, let
$j_i\in\{1,\ldots,b_i-1\}$ satisfy $j_i\equiv ka_i\pmod{b_i}$. Then
\begin{equation}\label{f:limEq}
 \lim_{i\to\infty}\frac1{b_i}\log C_{a_i/b_i,j_i}=h_{\alpha,k}.
\end{equation}
\end{lemma}

\begin{proof}
Let $\mu_{a/b}=b^{-1}\sum_{\nu=1}^b\delta_{x_\nu}$, where $\delta_t$
denotes the unit point mass at $t$. Write $\widehat N_{a/b}$ for the
distribution function of $\mu_{a/b}$.

\smallskip\noindent
\textit{Step 1. Compare the mass in each band.}
By \eqref{f:floquet}, the spectrum $\Sigma_{a/b}=P_{a/b}^{-1}([-4,4])$
consists of $b$ closed bands, one for each inverse branch. Their
interiors are disjoint, and each contains exactly one zero of $P_{a/b}$.
To see the mass of a band, use translation covariance in \eqref{eq:dos}
to average the diagonal matrix element over one period. Fourier
transformation in the period index then gives, for $f\in C([-4,4])$,
\[
 \int f\dd\mathcal N_{a/b}
 =\frac{1}{(2\pi)^2}\int_0^{2\pi}\!\!\int_0^{2\pi}
     \frac{1}{b}\operatorname{tr} f(B_{a/b}(z,\xi))\,d\xi\,dz .
\]
By \eqref{f:floquet}, almost every fiber has one eigenvalue
in each band, with weight $1/b$. Band contacts carry no mass since the
level sets of $2\cos(bz)+2\cos\xi$ have area zero. Thus each band has
mass $1/b$ under both measures.

The two distribution functions agree off the spectrum and both take
values in $[(j-1)/b,j/b]$ on the $j$th band. Together with the monic
factorization $P_{a/b}(x)=\prod_{\nu=1}^b(x-x_\nu)$, this gives
\begin{equation}\label{f:emp}
 \|\widehat N_{a/b}-N_{a/b}\|_\infty\le\frac1b,\qquad
 \int\log|x-t|\dd\mu_{a/b}(t)=\frac1b\log|P_{a/b}(x)|.
\end{equation}
Step~1 in the proof of Lemma~\ref{lem:levels}(ii) gives uniform convergence of
$N_{a_i/b_i}$ to $N_\alpha$. Thus
\[
 \|\widehat N_{a_i/b_i}-N_\alpha\|_\infty
 \le b_i^{-1}+\|N_{a_i/b_i}-N_\alpha\|_\infty\longrightarrow0.
\]
In particular $\mu_{a_i/b_i}$ converges weakly to $\mathcal N_\alpha$.

\smallskip\noindent
\textit{Step 2. Upper bound at a moving maximum.}
Let $x_i^*$ be the maximizing point in \eqref{f:peak} for $a_i/b_i$
and $j_i$. Exactly $j_i$ zeros lie to its left, so
\[
 \widehat N_{a_i/b_i}(x_i^*)=\frac{j_i}{b_i}
 =\left\{\frac{ka_i}{b_i}\right\}.
\]
Choose a subsequence realizing the upper limit in \eqref{f:limEq}.
By compactness of $[-4,4]$ pass to a further subsequence with
$x_i^*\to x^*$. Uniform convergence of $\widehat N_{a_i/b_i}$ and
continuity of $N_\alpha$ give
\[
 N_\alpha(x^*)=\lim_{i\to\infty}\widehat N_{a_i/b_i}(x_i^*)=\{k\alpha\}.
\]
For $M>0$ put $K_M(x,t)=\max\{\log|x-t|,-M\}$. This kernel is
continuous on $[-4,4]^2$, so $K_M(x_i^*,\cdot)$ converges uniformly
to $K_M(x^*,\cdot)$. By \eqref{f:emp} and weak convergence,
\[
 \limsup_{i\to\infty}\frac1{b_i}\log C_{a_i/b_i,j_i}
 \le\lim_{i\to\infty}\int K_M(x_i^*,t)\dd\mu_{a_i/b_i}(t)
 =\int K_M(x^*,t)\dd\mathcal N_\alpha(t).
\]
By monotone convergence applied to $\log8-K_M$, the last integral
decreases to $g_\alpha(x^*)\le h_{\alpha,k}$.

\smallskip\noindent
\textit{Step 3. Lower bound at a fixed point.}
If $h_{\alpha,k}=0$, the lower bound follows from $C_{a_i/b_i,j_i}\ge4$.
Otherwise fix the interior maximizer $E_*$ in the limiting gap.
By Lemma~\ref{lem:levels}(i) and Hausdorff continuity, $E_*$ stays
a positive distance from the approximating spectra and, eventually,
\[
 \widehat N_{a_i/b_i}(E_*)=N_{a_i/b_i}(E_*)=\{ka_i/b_i\}=j_i/b_i.
\]
Thus $E_*$ lies between zeros $j_i$ and $j_i+1$, so
$|P_{a_i/b_i}(E_*)|\le C_{a_i/b_i,j_i}$. Since the supports stay
away from $E_*$, \eqref{f:emp} and weak convergence give
\[
 \liminf_{i\to\infty}\frac1{b_i}\log C_{a_i/b_i,j_i}
 \ge\lim_{i\to\infty}\int\log|E_*-t|\dd\mu_{a_i/b_i}(t)
 =g_\alpha(E_*)=h_{\alpha,k}.\qedhere
\]
\end{proof}

\subsection{Matching the labels, ordering the heights and opening the gaps}\label{sec:ordering}

\begin{proof}[Proof of Theorem~\ref{th:heights} assuming Theorem~\ref{f:finite}]
Fix $\alpha\in\mathcal I$ and let $\beta=S\alpha$.

\smallskip\noindent
\textit{Step 1. We determine the labels in \eqref{f:ineq}.}
For $\nu\ge1$ take $p=2^\nu$ and let $r$ be the odd integer nearest
to $p\alpha$. Since $0<p\alpha<p$ is irrational and $p$ is even,
this choice is unique, $1\le r<p$ and $|r/p-\alpha|<1/p$.
Also $(r,p)=1$ since $p$ is a power of two. Thus $q=p+r$ is odd
and coprime to both $p$ and $r$. We have
\[
 \frac rp\to\alpha,\qquad \frac rq\to\beta,\qquad
 \frac pq\to1-\beta \qquad(\nu\to\infty).
\]
Fix $k\ge1$. Since $k\alpha\notin\ZZ$, for all large $\nu$,
$k<p/2$ and $\lfloor kr/p\rfloor=\lfloor k\alpha\rfloor\eqqcolon a_0$.
Let $j$ be as in Theorem~\ref{f:finite}. Recalling that
$\ell_k=k+a_0$, we get
\begin{equation}\label{f:indices}
 j=kr-a_0p=\ell_kr-a_0q,\qquad j+r=(\ell_k+1)r-a_0q.
\end{equation}
Since $1\le j<j+r\le q-1$, the two indices $j$ and $j+r$ for
the frequency $r/q$ correspond to the fixed labels $\ell_k$
and $\ell_k+1$, respectively. In fact,
\[
 \left\{\ell_k\frac rq\right\}=\frac jq,\qquad
 \left\{(\ell_k+1)\frac rq\right\}=\frac{j+r}{q}.
\]
Thus $\ell_k$ and $\ell_k+1$ are fixed as $\nu$ varies, although
$j$ depends on $\nu$.

\smallskip\noindent
\textit{Step 2. We prove \eqref{eq:heights}.}
Using $P_{p/q}=P_{r/q}$, taking logarithms in \eqref{f:ineq} and
dividing by $q$, we obtain
\begin{equation}\label{f:norm}
 \frac{\log C_{r/q,j}}q>
 \frac pq\,\frac{\log C_{r/p,j}}p>
 \frac{\log C_{r/q,j+r}}q.
\end{equation}
Both $\alpha$ and $\beta$ are irrational, since
$\alpha=\beta/(1-\beta)$. Hence we may apply Lemma~\ref{f:lim} to
all three terms with the fixed labels $\ell_k,k,\ell_k+1$, respectively.
Letting $\nu\to\infty$ gives
\[
 h_{\beta,\ell_k}\ge(1-\beta)h_{\alpha,k}\ge h_{\beta,\ell_k+1}.
\]
Observe that the factor $1-\beta$ is due to the different degrees
of the two polynomials. Passing to the limit only gives non-strict inequalities.

\smallskip\noindent
\textit{Step 3. We show that $h_{\alpha,k}\ge h_{\alpha,k+1}$.}
If $\lfloor(k+1)\alpha\rfloor=\lfloor k\alpha\rfloor$,
then $\ell_{k+1}=\ell_k+1$. Applying \eqref{eq:heights} twice, we have
\[
 (1-\beta)h_{\alpha,k}\ge h_{\beta,\ell_k+1}
   =h_{\beta,\ell_{k+1}}\ge (1-\beta)h_{\alpha,k+1}.
\]
Otherwise the two integer parts differ by one. Since
$\lfloor m(1-\alpha)\rfloor=m-1-\lfloor m\alpha\rfloor$ for $m\ge1$,
\[
 \lfloor(k+1)(1-\alpha)\rfloor-\lfloor k(1-\alpha)\rfloor
 =1-\bigl(\lfloor(k+1)\alpha\rfloor-\lfloor k\alpha\rfloor\bigr)=0.
\]
The comparison just proved applies to the pair $1-\alpha,S(1-\alpha)$
as well. The first case therefore gives
\[
 h_{\alpha,k}=h_{1-\alpha,k}\ge h_{1-\alpha,k+1}=h_{\alpha,k+1},
\]
where both equalities follow from the symmetries in Section~2.1.
\end{proof}

\begin{proof}[\hypertarget{proof-dry}{Proof of Theorem~\ref{th:dry}} (Dry Ten Martini theorem at criticality)]
Fix $\alpha\in\mathcal I$ and $k\in\ZZ\setminus\{0\}$. The zero measure assertion in
Section~1.1 and the absence of isolated points in Section~2.1 show
that $\Sigma_\alpha$ is a Cantor set, independently of any gap opening
assertion. It has infinitely many bounded gaps. Otherwise removing them
from the convex hull would leave a finite union of closed intervals,
all of which would have to be singletons by zero measure. This would
contradict the absence of isolated points.
By Section~2.1 the closures of the bounded gaps are
distinct level sets of $N_\alpha$. By Lemma~\ref{lem:levels}(i) each of them has
rank $\{m\alpha\}$ for some $m\in\ZZ\setminus\{0\}$. There are only
finitely many integers $m$ satisfying $|m|\le |k|$. Hence we can
choose a gap with $|m|>|k|$. On this gap $g_\alpha$ is strictly
concave and vanishes at the two endpoints. Thus $h_{\alpha,m}>0$.
By symmetry and Theorem~\ref{th:heights},
\[
 h_{\alpha,k}=h_{\alpha,|k|}\ge h_{\alpha,|m|}=h_{\alpha,m}>0.
\]
By Section~2.1 a positive height is equivalent to a nondegenerate
level interval, whose two endpoints are spectral points. Its interior
is therefore a gap.
\end{proof}

Only the nonincreasing order of the heights is needed here. The
argument does not require strict inequalities in \eqref{eq:heights}.

\subsection{One trace for two Chambers polynomials}

We turn to the proof of Theorem~\ref{f:finite}. In the rest of the
paper $r,p,q$ are as in that theorem. The case $p=2$ is vacuous
since there is no $k$ in the indicated range. For $1\le k<p/2$,
we have $q-(j+r)=p-j$. Hence by symmetry \eqref{f:ineq} is equivalent to
\[
 C_{p/q,j}> C_{r/p,j}=C_{r/p,p-j}> C_{p/q,p-j}.
\]
Thus we need to compare the critical values of the two polynomials
at the same index, first at $j$ and then at $p-j$. To this end we
introduce a one-parameter family of trigonometric polynomials.
One Chambers polynomial will be obtained as a limit, the other as a restriction to an energy curve.

\smallskip\noindent
\textit{Parametrization of the energy.}
Let
\[
 p=2n,\qquad \omega\coloneqq \frac{\pi r}p,\qquad \rho\coloneqq e^{2i\omega}.
\]
Write $\varphi$ for the phase in \eqref{f:Ch} and put $z=e^{i\varphi}$.
Then the rotation $\varphi\mapsto\varphi+2\pi r/p$ becomes
$z\mapsto\rho z$. For $\tau>0$ and $y\in\RR$ put
\[
 x_\tau(y)\coloneqq 2(\tau+\tau^{-1})\sin y,\qquad s\coloneqq e^{-iy}.
\]
The restriction of $x_\tau$ to $[-\pi/2,\pi/2]$ is strictly increasing,
with range $[-2(\tau+\tau^{-1}),2(\tau+\tau^{-1})]$. This interval
contains $[-4,4]$ for every $\tau>0$ and expands to $\RR$ as
$\tau$ decreases from $1$ to $0$. Thus, for any fixed $x\in\RR$ and $\tau$ small enough,
we can take
\[
 y=y_\tau(x)\coloneqq \arcsin\frac{x}{2(\tau+\tau^{-1})}.
\]
In this case $x_\tau(y)=x$ and $y\to0$ as $\tau\downarrow0$.
We use this branch in the limit at $\tau=0$.

\smallskip\noindent
\textit{The deformed transfer matrix.}
For $z\in\mathbb C\setminus\{0\}$ define
\begin{equation}\label{f:M}
 M_{y,\tau}(z)\coloneqq 
 \begin{pmatrix}
  x_\tau(y)-i\tau s-z-z^{-1} & s+i\tau z^{-1}\\
  -s-i\tau z & i\tau s
 \end{pmatrix}.
\end{equation}
For simplicity write $M=M_{y,\tau}$. Since
$x_\tau(y)=(\tau+\tau^{-1})(s^{-1}-s)/i$, we have
\[
 \det M(z)=i\tau s x_\tau(y)+(1+\tau^2)s^2-\tau^2
 =(1+\tau^2)(1-s^2)+(1+\tau^2)s^2-\tau^2=1.
\]

\smallskip\noindent
\textit{The $p$-step trace.}
Write
\[
 \operatorname{tr}\bigl(M(\rho^{p-1}z)\cdots M(z)\bigr)
 =\sum_{l=-p}^{p}c_l(y,\tau)z^l,\qquad
 \mathcal P(y,\tau)\coloneqq c_0(y,\tau).
\]
We claim that
\begin{equation}\label{f:traceM}
 \operatorname{tr}\bigl(M(\rho^{p-1}z)\cdots M(z)\bigr)
 =\mathcal P(y,\tau)-z^p-z^{-p}.
\end{equation}
Indeed, since $\rho$ is a primitive $p$th root of unity, the same
argument as for \eqref{f:Ch} gives $c_l=0$ for $0<|l|<p$.
The coefficient matrices of $-z$ and $-z^{-1}$ in $M(z)$ are
\[
 B_+\coloneqq \begin{pmatrix}1&0\\i\tau&0\end{pmatrix},\qquad
 B_-\coloneqq \begin{pmatrix}1&-i\tau\\0&0\end{pmatrix}.
\]
Since $B_\pm^2=B_\pm$ and $\operatorname{tr}B_\pm=1$, we obtain
\[
 c_{\pm p}=(-1)^p\rho^{\pm p(p-1)/2}\operatorname{tr}(B_\pm^p)
 =(-1)^p e^{\pm i\pi r(p-1)}=-1.
\]
This proves \eqref{f:traceM}.

\smallskip\noindent
\textit{Recovering the Chambers polynomial at $r/p$.}
Fix $x\in\RR$ and let $y=y_\tau(x)$. Since $s\to1$, as
$\tau\downarrow0$ we have
\[
 M_{y,\tau}(e^{i\varphi})\longrightarrow
 \begin{pmatrix}x-2\cos\varphi&1\\-1&0\end{pmatrix}
 =JA_x(\varphi)J.
\]
Using $J^2=I$ and multiplying the $p$ matrices, we see that
$M(\rho^{p-1}z)\cdots M(z)\to JT_{r/p}(x,\varphi)J$. By
\eqref{f:traceM} and \eqref{f:Ch},
\[
 \mathcal P(y_\tau(x),\tau)-2\cos(p\varphi)
  \longrightarrow P_{r/p}(x)-2\cos(p\varphi).
\]
In particular $\mathcal P(y_\tau(x),\tau)\to P_{r/p}(x)$.
The convergence is uniform for $x$ in a fixed compact interval,
since $y_\tau(x)\to0$ uniformly there and $p$ is fixed.
This limit alone does not locate the angular zeros. To compare
the critical values we need more information on
$\mathcal P(\cdot,\tau)$. The following lemma will be proved in
Section~5.

\begin{lemma}[Angular zeros and maxima]\label{f:angular}
For any $\tau>0$, $\mathcal P(\cdot,\tau)$ is a real-valued
trigonometric polynomial on $\RR$ whose zeros in $\mathbb C$ are all
real and simple. They can be labelled by real analytic functions
$y_j(\tau)$, $j\in\ZZ$, such that
\[
 y_j(\tau)>y_{j+1}(\tau),\quad y_{j+p}(\tau)=y_j(\tau)-\pi,\quad
 y_j(0+)=0\quad(1\le j\le p),
\]
where the last condition concerns the first $p$ indices only. Moreover,
for $\vartheta=\arctan\tau$ we have
\begin{align}
 \left|\frac{d}{d\vartheta}y_j(\tan\vartheta)\right|
 &\le 2,\qquad 0<\vartheta<\frac\pi2,\label{f:speed}\\
 y_{(q+1)/2}(1)&=-\omega/2.\label{f:centre}
\end{align}
Between any two consecutive zeros there is a unique critical point
and it is nondegenerate. Define
\[
 H_j(\tau)\coloneqq \max_{y_{j+1}(\tau)\le y\le y_j(\tau)}
                   |\mathcal P(y,\tau)|.
\]
Then $H_{j+p}=H_j$, $H_0(0+)=+\infty$ and
$H_j(0+)=C_{r/p,j}$ for $1\le j<p$. For $j\in\ZZ$ let $k$ be
the unique integer satisfying $1-n\le k\le n$ and $kr\equiv j\pmod p$.
We have
\begin{equation}\label{f:sign}
 H_j'(\tau)>0\quad\text{if }k>0,\qquad
 H_j'(\tau)<0\quad\text{if }k\le0.
\end{equation}
\end{lemma}

\smallskip\noindent
\textit{Recovering the polynomial at $p/q$.}
The phase increment for the frequency $p/q$ is $h=2\pi p/q$.
The idea is to choose $y$ and $\tau$ as functions of the energy so
that $M$ describes translation by $2\pi$ for the Harper equation.
Since $qh=2\pi p$, $q$ steps of length $h$ and $p$ translations by
$2\pi$ give the same displacement. The precise statement we shall
use is the following. Its proof is given in Section~6.

\begin{lemma}[Energy curve]\label{f:curve}
There exist real analytic functions $Y(E)$ and $\tau(E)>0$ on
$[-2,2]$ with $Y(0)=-\omega/2$ and $\tau(0)=1$ such that
\begin{align}
 \mathcal P(Y(E),\tau(E))&=P_{p/q}(2E),\label{f:recover}\\
 Y'(E)&>2|\vartheta'(E)|,\qquad
 \vartheta(E)\coloneqq \arctan\tau(E).\label{f:energySpeed}
\end{align}
\end{lemma}

In what follows we write $F$ for $x_\tau(y)$. In Section~5 we
also use $b=\tau^{-1}$, $d=\tau$ and $\eta=\pi/2-y$.
Notice that $2E$ in \eqref{f:recover} is the energy argument of
$P_{p/q}$. No identity $x_{\tau(E)}(Y(E))=2E$ is required. In
particular $Y$ is a real lift of an angle, with no restriction
to $[-\pi/2,\pi/2]$.

\subsection{From angular peaks to energy peaks}

Let $j,k$ be as in Theorem~\ref{f:finite}. By Lemma~\ref{f:angular},
$H_j$ and $H_{p-j}$ have the same limit $C_{r/p,j}$ at $0+$.
Since $p-j\equiv(-k)r\pmod p$, the former is strictly increasing
and the latter strictly decreasing. It remains to relate these
two functions to the critical values of $P_{p/q}$.

\begin{proof}[Proof of Theorem~\ref{f:finite} assuming Lemmas~\ref{f:angular} and~\ref{f:curve}]
By \eqref{f:recover}, for $E\in[-2,2]$ we have $P_{p/q}(2E)=0$ if
and only if $Y(E)=y_j(\tau(E))$ for some $j\in\ZZ$. We first
determine this index as an integer, without reducing it modulo $p$.

\smallskip\noindent
\textit{Step 1. We match the two families of zeros.}
Denote the zeros of $P_{p/q}(2E)$ in decreasing order by
\[
 2\ge E_1>E_2>\cdots>E_q\ge-2,
\]
where we used the bound $\|B_{p/q}(z,\xi)\|\le4$ in
\eqref{f:floquet} with $qz=\xi=\pi/2$. For $j\in\ZZ$ put
$d_j(E)\coloneqq Y(E)-y_j(\tau(E))$. For each $m$ there is a unique $j(m)$
such that $d_{j(m)}(E_m)=0$. We claim that $j(m)=m$.

Indeed, by \eqref{f:speed} and \eqref{f:energySpeed},
\begin{equation}\label{f:cross}
 d_j'(E)=Y'(E)-
 \left.\frac{d}{d\vartheta}y_j(\tan\vartheta)\right|_{\vartheta=\vartheta(E)}
 \vartheta'(E)
 \ge Y'(E)-2|\vartheta'(E)|>0.
\end{equation}
Hence each $d_j$ vanishes at most once. Moreover, $d_j(E)<d_{j+1}(E)$
for any $E$. Thus for $l\le j(m)$ we have
\[
 d_l(E_{m+1})<d_l(E_m)\le d_{j(m)}(E_m)=0,
\]
which implies $j(m+1)>j(m)$. If $j(m+1)>j(m)+1$, take $l=j(m)+1$.
Then $d_l(E_{m+1})<0<d_l(E_m)$. By the intermediate value theorem
and \eqref{f:recover}, $P_{p/q}(2E)$ has a zero in $(E_{m+1},E_m)$,
a contradiction. Consequently $j(m+1)=j(m)+1$.

Since $q$ is odd, $P_{p/q}$ is odd and $E_{(q+1)/2}=0$. By
\eqref{f:centre} and Lemma~\ref{f:curve},
\[
 Y(0)=-\omega/2=y_{(q+1)/2}(1),\qquad \tau(0)=1.
\]
This gives $j((q+1)/2)=(q+1)/2$ and proves the claim. In particular,
\[
 Y(E_m)=y_m(\tau(E_m)),\qquad 1\le m\le q.
\]

\smallskip\noindent
\textit{Step 2. We estimate $C_{p/q,j}$ in terms of $H_j$.}
Fix $1\le j<q$. Since the zeros in \eqref{f:peak} are in increasing
order, $2E_m=x_{q+1-m}$. By symmetry,
\[
 \max_{E_{j+1}\le E\le E_j}|P_{p/q}(2E)|
 = C_{p/q,q-j}=C_{p/q,j}.
\]
For $E\in(E_{j+1},E_j)$, by \eqref{f:cross},
$d_{j+1}(E)>d_{j+1}(E_{j+1})=0$ and $d_j(E)<d_j(E_j)=0$. Thus
\[
 y_{j+1}(\tau(E))<Y(E)<y_j(\tau(E)),
\]
which gives $|\mathcal P(Y(E),\tau(E))|\le H_j(\tau(E))$.
At the two endpoints the left hand side is zero.

For the lower bound, let $y_j^*(\tau)$ be the unique maximizer of
$|\mathcal P(\cdot,\tau)|$ on $[y_{j+1}(\tau),y_j(\tau)]$.
By nondegeneracy and the implicit function theorem, $y_j^*$ is
continuous. Indeed, near any fixed $\tau_0>0$ we may solve
$\partial_y\mathcal P=0$ for the critical point in the open interval.
The two endpoints depend continuously on $\tau$, so this solution
remains in the interval for $\tau$ close to $\tau_0$. Uniqueness
identifies all the local solutions on overlaps.
Since $y_{j+1}<y_j^*<y_j$, the function
$Y(E)-y_j^*(\tau(E))$ is negative at $E_{j+1}$ and positive at $E_j$.
Hence it vanishes at some $E_*\in(E_{j+1},E_j)$, see Figure~\ref{f:meeting}.
Evaluating at this point and using \eqref{f:recover}, we obtain
\begin{equation}\label{f:bounds}
 H_j(\tau(E_*))\le C_{p/q,j}
 =\max_{E_{j+1}\le E\le E_j}|\mathcal P(Y(E),\tau(E))|
 \le\max_{E_{j+1}\le E\le E_j}H_j(\tau(E)).
\end{equation}

\begin{figure}[!htbp]
\centering
\begin{paperdiagram}
\begin{tikzpicture}[paper diagram,x=1.052cm,y=.982cm]
 \fill[FigWash] (.88,.72)--(12.30,1.31)--(12.30,3.75)--(.88,3.16)--cycle;
 \draw[paper axis,->] (0,0)--(12.92,0) node[right] {$E$};
 \draw[paper axis,->] (0,0)--(0,4.03) node[above] {$y$};
 \foreach \xx/\yy/\lab in {.88/.72/{E_{j+1}},6.59/2.235/{E_*},12.30/3.75/{E_j}}{
    \draw[paper guide,densely dotted] (\xx,0)--(\xx,\yy);
    \node[below=2pt] at (\xx,0) {$\lab$};}
 \draw[FigInk,line width=.85pt] (.88,3.16)--(12.30,3.75)
   node[right=4pt] {$y_j(\tau(E))$};
 \draw[FigOrange,dashed,line width=.90pt] (.88,1.94)--(12.30,2.53)
   node[right=4pt] {$y_j^*(\tau(E))$};
 \draw[FigInk,line width=.85pt] (.88,.72)--(12.30,1.31)
   node[right=4pt] {$y_{j+1}(\tau(E))$};
 \draw[paper edge] (.88,.72)--(12.30,3.75);
 \node[text=FigBlue,above=2pt] at (3.18,1.33) {$Y(E)$};
 \foreach \xx/\yy in {.88/.72,12.30/3.75}
   \fill[FigBlue] (\xx,\yy) circle (1.85pt);
 \path[paper focus] (6.59,2.235) circle (2.35pt);
\end{tikzpicture}
\end{paperdiagram}
\caption{The comparison in \eqref{f:bounds}. At $E_*$ the curve
$Y$ (blue) meets the angular maximizer (dashed orange). The maximum in the energy
variable may be attained at another point.}\label{f:meeting}
\end{figure}

Only the lower bound uses $E_*$. At this energy the partial
derivative with respect to $y$ vanishes. By the chain rule,
\[
 \left.\frac d{dE}\mathcal P(Y(E),\tau(E))\right|_{E=E_*}
 =\partial_\tau\mathcal P(Y(E_*),\tau(E_*))\,\tau'(E_*).
\]
There is no need to assume that the right hand side vanishes.
In particular, neither estimate in \eqref{f:bounds}
requires the monotonicity of $\tau(E)$.

\smallskip\noindent
\textit{Step 3. We apply \eqref{f:bounds} to the labels $k$ and $-k$.}
Now let $1\le k<n=p/2$ and $j\equiv kr\pmod p$, $1\le j<p$.
Both $j$ and $p-j$ lie in $\{1,\ldots,p-1\}$, so both angular
maxima have finite limits at zero. For $j$ the representative
in Lemma~\ref{f:angular}
is $k>0$. By \eqref{f:sign} and the lower bound in \eqref{f:bounds},
\[
 C_{p/q,j}\ge H_j(\tau(E_*))>H_j(0+)=C_{r/p,j}.
\]
For the index $p-j$ the representative is $-k\in[1-n,-1]$. Thus
$H_{p-j}$ is strictly decreasing. Put
$\tau_{\min}\coloneqq \min\{\tau(E):E_{p-j+1}\le E\le E_{p-j}\}>0$.
The minimum is positive by continuity on this compact interval.
Thus the strict decrease gives a uniform upper bound below the
limiting peak. Using \eqref{f:bounds}, we get
\[
 C_{p/q,p-j}\le H_{p-j}(\tau_{\min})<H_{p-j}(0+)=C_{r/p,p-j}.
\]
As $q-(p-j)=j+r$, symmetry yields $C_{p/q,j+r}<C_{r/p,j}$.
This completes the proof.
\end{proof}

\section{Motion of the angular zeros and maxima}\label{sec:angular}

In this section we prove Lemma~\ref{f:angular}. Recall that $p=2n$, $q=p+r$,
$\omega=\pi r/p$ and $\rho=e^{2i\omega}$. Since $(r,p)=1$ and $p$
is even, $r$ is odd and $\rho$ has order $p$. In particular,
\[
 \sin(m\omega)=0\ \Longleftrightarrow\ m\equiv0\pmod p,\qquad
 \cos(m\omega)=0\ \Longleftrightarrow\ m\equiv n\pmod p
 \quad(m\in\mathbb Z).
\]
For the second equivalence, use $nr\equiv n\pmod{2n}$. We write
\[
 b\coloneqq\tau^{-1},\qquad d\coloneqq\tau,\qquad
 \eta\coloneqq\pi/2-y,\qquad s=e^{-iy}.
\]
Recall how the zeros and the maxima enter the proof in Section~4.5.
Together, \eqref{f:speed} and \eqref{f:energySpeed} make each difference
$Y(E)-y_j(\tau(E))$ strictly increasing, as in \eqref{f:cross}. To identify
the index of a crossing we also need the value of one zero at $\tau=1$.
For the comparison of the peaks in \eqref{f:bounds}, the relevant fact
is that $H_j$ and $H_{p-j}$ start at the same height and move in
opposite directions when $j\equiv kr\pmod p$ and $1\le k<n$.

We first put the angular variable on the diagonal of each matrix.
This gives a common sign to the terms in the angular derivative at a
zero. At a maximum the angular derivative vanishes, so a different
argument is needed. We introduce a parameter $L\ge2$, with $L=2$
corresponding to the original trace. In Sections~5.4--5.5 we show
that the derivative of each peak with respect to $\tau$ never vanishes.
We can then determine its sign at large $L$ and carry it back to $L=2$.

\subsection{Identifying the two traces by a cyclic determinant}

In \eqref{f:M} the angle occurs in both diagonal and off-diagonal
entries. To differentiate the constant Fourier coefficient
$\mathcal P$ in \eqref{f:traceM}, we realize it as the trace of a
product in which $\eta$ enters only through the diagonal phases.
The determinant of each new factor is independent of $\tau$, a fact
we shall use in Section~5.6.

For $L\geq 2$, let $\delta\coloneqq (L+b^2+d^2)^{1/2}$ and define
\begin{equation}\label{ang:K}
 K(\theta)\coloneqq
 \begin{pmatrix}
   \delta e^{i\eta}&-b+de^{i\theta}\\
   -b+de^{-i\theta}&\delta e^{-i\eta}
 \end{pmatrix},
 \qquad \det K(\theta)=L+2\cos\theta .
\end{equation}
Write $\theta_a\coloneqq\theta+2a\omega$ and
\[
 X(\theta)\coloneqq K(\theta_{p-1})\cdots K(\theta_0),
 \qquad Q(\eta,\tau,L)\coloneqq\operatorname{tr}X(\theta).
\]
To see that $Q$ is well defined, notice that
$\operatorname{tr}X(\theta+2\omega)=\operatorname{tr}X(\theta)$.
As a trigonometric polynomial in $\theta$ of degree at most $p$,
the trace can only have frequencies $0,\pm p$. The coefficients of
$e^{i\theta}$ and $e^{-i\theta}$ in $K$ are matrices whose squares
are zero. Consequently the two extreme coefficients of the trace
vanish, and $Q$ is independent of $\theta$. In particular one can
choose a convenient $\theta$ in each computation. We use real $\eta$
unless otherwise stated. Both traces in the next lemma are Laurent
polynomials in $e^{i\eta}$, so the identity also holds for complex
$\eta$.

\begin{lemma}[Cyclic determinant identity]\label{ang:dual}
For any $\tau>0$, we have
\[
 Q(\eta,\tau,2)=\mathcal P(\pi/2-\eta,\tau).
\]
\end{lemma}

\begin{proof}
The relation between the two products is easiest to see in a periodic
linear system. In one basis its transfer matrices are the original
matrices $M(\rho^a)$. In the other basis, one elimination gives
matrices conjugate to scalar multiples of $K(\theta_a)$. We choose
the phase so that all the factors $1+e^{i\theta_a}$ arising in the
elimination are nonzero and their product equals two.

Take $\theta=\pi/p$ and let $c_a\coloneqq e^{i\theta_a}$. Since
$(p,r)=1$, the $c_a$'s, $0\leq a<p$, are exactly the $p$th roots
of $-1$. Putting $z=0,-1$ in $\prod_a(z-c_a)=z^p+1$ and using
the evenness of $p$, we get
\[
 \prod_{a=0}^{p-1}c_a=1,\qquad
 \prod_{a=0}^{p-1}(1+c_a)=2.
\]
On the space of $p$-periodic sequences, define $S$ and $Z$ by
\[
 (S\psi)_a\coloneqq\psi_{a+1},\qquad
 (Z\psi)_a\coloneqq c_{a+1}\psi_{a+1}.
\]
Then $(SZ\psi)_a=c_{a+2}\psi_{a+2}
=\rho c_{a+1}\psi_{a+2}=(\rho ZS\psi)_a$ and
$Z^p=(\prod_a c_a)I=I=S^p$. Let $M=M_{y,\tau}$ be given by
\eqref{f:M}. We shall compute the determinant of
$\mathcal D\coloneqq SI_2-M(Z)$ in two ways. Here $M(Z)$ is obtained
by substituting $Z$ and $Z^{-1}$ for $z$ and $z^{-1}$, respectively.

We use the following elementary fact. Given $2\times 2$ matrices
$D_0,\ldots,D_{p-1}$, the linear map on $(\mathbb C^2)^p$ given by
$\psi\mapsto(\psi_{a+1}-D_a\psi_a)_{a=0}^{p-1}$, with $\psi_p=\psi_0$,
has determinant $\det(I_2-D_{p-1}\cdots D_0)$. Indeed, move the two
columns corresponding to $\psi_0$ to the end. This does not change the
sign of the determinant. Eliminating successively
$\psi_1,\ldots,\psi_{p-1}$ with identity diagonal blocks gives the
last diagonal block $I_2-D_{p-1}\cdots D_0$ and proves the formula.

\smallskip
\noindent\emph{Step 1.} We first diagonalize $Z$. Let $w_0(0)=1$ and
$w_0(a+1)=c_{a+1}^{-1}w_0(a)$. Since $\prod_a c_a=1$, $w_0$ is
$p$-periodic and $Zw_0=w_0$. For $w_a\coloneqq S^{-a}w_0$, we have
\[
 Zw_a=\rho^a w_a,\qquad Sw_a=w_{a-1}.
\]
Here the indices are taken modulo $p$. The eigenvalues of $Z$ are
distinct, so $w_0,\ldots,w_{p-1}$ form a basis. In this basis $\mathcal D$
maps the sequence of coordinates $(\psi_a)_a$ to
$(\psi_{a+1}-M(\rho^a)\psi_a)_a$. Since $\det M=1$, by \eqref{f:traceM} we have
\begin{equation}\label{ang:det}
 \det\mathcal D
 =2-\operatorname{tr}\big(M(\rho^{p-1})\cdots M(1)\big)
 =4-\mathcal P(y,\tau).
\end{equation}

\smallskip
\noindent\emph{Step 2.} In the canonical basis $Z^{-1}$ introduces a
backward shift. To use the same determinant formula we must eliminate
$\psi_{a-1}$ while keeping the determinant unchanged. Let
$\psi_a=(u_a,v_a)^{\mathsf t}$ and $(\mathcal D\psi)_a=(r_a,t_a)^{\mathsf t}$.
Recall that $F=2(b+d)\sin y$. By $(Z^{-1}u)_a=c_a^{-1}u_{a-1}$,
\begin{align*}
 r_a&=(1+c_{a+1})u_{a+1}-(F-isd)u_a-sv_a
                       +c_a^{-1}(u_{a-1}-idv_{a-1}),\\
 t_a&=v_{a+1}+idc_{a+1}u_{a+1}+s(u_a-idv_a).
\end{align*}
Replacing $r_a$ by $r_a-t_{a-1}/(sc_a)$ for each $a$, we eliminate
the terms involving $\psi_{a-1}$. This row operation preserves the
determinant, since all the $t$-rows are left unchanged. In fact,
\[
 \frac{t_{a-1}}{sc_a}
 =\frac{v_a}{sc_a}+\frac{id}{s}u_a
   +c_a^{-1}(u_{a-1}-idv_{a-1}).
\]
Notice that
\[
 F-isd+id/s=i(b+d)(s-s^{-1})-id(s-s^{-1})=ib(s-s^{-1}).
\]
Hence the new system is $(A_{a+1}\psi_{a+1}-B_a\psi_a)_a$, where
\[
 A_a\coloneqq\begin{pmatrix}1+c_a&0\\ idc_a&1\end{pmatrix},
 \qquad B_a\coloneqq\begin{pmatrix}
 ib(s-s^{-1})&s+c_a^{-1}/s\\ -s&isd
 \end{pmatrix}.
\]

\smallskip
\noindent\emph{Step 3.} We relate the above system to $X(\theta)$.
For $L=2$ we have $\delta=b+d$ and $e^{i\eta}=is$. Set
\[
 V\coloneqq\begin{pmatrix}1&i/s\\ id&0\end{pmatrix}.
 \quad\text{Then}\quad
 (1+c_a)A_a^{-1}V=\begin{pmatrix}1&i/s\\ id&dc_a/s\end{pmatrix}.
\]
Multiplying the last equality by $B_a$ from the left and using $bd=1$,
we get
\[
 (1+c_a)B_a A_a^{-1} V
 =\begin{pmatrix}
    i\delta s+i(-b+d/c_a)/s &-b+dc_a+\delta/s^2\\
    -d\delta s&id(-b+dc_a)
  \end{pmatrix}
 =VK(\theta_a).
\]
Each $A_a$ is invertible since $c_a\ne-1$, and $\det V=d/s\ne0$.
If $\chi_a=A_a\psi_a$, the new rows are
$\chi_{a+1}-B_aA_a^{-1}\chi_a$. Their transfer matrices satisfy
\[
 (B_{p-1}A_{p-1}^{-1})\cdots(B_0 A_0^{-1})
 =\left(\prod_a(1+c_a)\right)^{-1}V X(\theta)V^{-1}
 =\tfrac12 V X(\theta)V^{-1}.
\]
The map from $\psi$ to $\chi$ contributes the factor
$\prod_a\det A_a=2$ to the determinant of the original system.
Since $\det X(\theta)=\prod_a|1+c_a|^2=4$, the cyclic determinant
formula gives
\[
 \det\mathcal D=2\det(I_2-X(\theta)/2)
 =2-\operatorname{tr} X(\theta)+\tfrac12\det X(\theta)
 =4-Q(\eta,\tau,2).
\]
Comparing this with \eqref{ang:det}, we get the result.
\end{proof}

\subsection{Simplicity of the angular zeros and the speed bound}

We label the zeros by starting with a diagonal product, whose trace
is a cosine, and turning on the off-diagonal entries continuously.
The only possible obstruction to following the real zeros is a
multiple zero. We exclude it by comparing consecutive cyclic products.
The same comparison will control the speed of each zero.

For $0\leq\sigma\leq 1$, let $K_\sigma$ be the matrix obtained from
$K$ by multiplying the two off-diagonal entries by $\sigma$. Define
$X_\sigma$ and $Q_\sigma$ accordingly. As above, $Q_\sigma$ is
independent of $\theta$. Since matrices of the form
$\left(\begin{smallmatrix}a&c\\\bar c&\bar a\end{smallmatrix}\right)$
are closed under multiplication, for real $\theta,\eta$ we may write
\begin{equation}\label{ang:decomp}
 X_\sigma(\theta)=\tfrac12 Q_\sigma I_2+
 \begin{pmatrix}
  iu_\sigma(\theta)&v_\sigma(\theta)\\
  \overline{v_\sigma(\theta)}&-iu_\sigma(\theta)
 \end{pmatrix},
 \qquad Q_\sigma,u_\sigma(\theta)\in\mathbb R.
\end{equation}
Put $J=\operatorname{diag}(1,-1)$. As
$\partial_\eta K_\sigma=i(JK_\sigma+K_\sigma J)/2$, differentiation
of two adjacent factors gives two equal contributions with $J$
inserted between these factors. By cyclicity of the trace, this also
holds for the first and the last factors. Thus
\begin{equation}\label{ang:deriv}
 \partial_\eta Q_\sigma
 =\sum_{a=0}^{p-1}\operatorname{tr}\big(iJX_\sigma(\theta_a)\big)
 =-2\sum_{a=0}^{p-1}u_\sigma(\theta_a).
\end{equation}

\smallskip
\noindent\emph{Step 1.} We claim that if $Q_\sigma=0$, then for
$\theta=\pi/p$ all the terms $u_\sigma(\theta_a)$ have the same
strict sign. Indeed,
\[
 \det K_\sigma(\theta_a)
 =\delta^2-\sigma^2|-b+de^{i\theta_a}|^2
 \geq L+2\cos\theta_a>0,
\]
where the last inequality follows from $e^{i\theta_a}\ne-1$.
Two consecutive cyclic products can be written as $RW$ and $WR$,
where $R$ is one factor and $W$ is the product of the other factors.
Write
\[
 R=\begin{pmatrix}a&c\\ \bar c&\bar a\end{pmatrix},\qquad
 W=\begin{pmatrix}e&f\\ \bar f&\bar e\end{pmatrix}.
\]
Since $\operatorname{tr}(RW)=0$, we have
$\operatorname{Re}(ae)=-\operatorname{Re}(c\bar f)$. Let
$u_1\coloneqq\operatorname{Im}(RW)_{11}$ and
$u_2\coloneqq\operatorname{Im}(WR)_{11}$. Then
\begin{equation}\label{ang:sign}
 \begin{aligned}
 u_1u_2
 &=\big(\operatorname{Im}(ae)\big)^2
   -\big(\operatorname{Im}(c\bar f)\big)^2\\
 &=|ae|^2-|cf|^2
   =|a|^2\det W+|f|^2\det R>0 .
 \end{aligned}
\end{equation}
Here $\det W$ is the product of the other $p-1$ positive determinants
and $|a|=\delta>0$. Applying this inequality around the cycle proves
the claim. In particular, by \eqref{ang:deriv}, all real zeros of
$Q_\sigma$ are simple.

\smallskip
\noindent\emph{Step 2.} We label the zeros and the critical points.
For $\sigma=0$, $Q_0=2\delta^p\cos(p\eta)$. Its zeros are
$(j-1/2)\pi/p$, $j\in\mathbb Z$. By Step~1, each of them can be
continued as a simple real zero up to $\sigma=1$. Indeed, modulo
$2\pi$ the zero set for $0\leq\sigma\leq1$ is compact, and the
implicit function theorem applies at each of its points.
More explicitly, $|\partial_\eta Q_\sigma|$ has a positive minimum
on this set. Thus the derivative of every real lift with respect
to $\sigma$, given by $-\partial_\sigma Q_\sigma/\partial_\eta Q_\sigma$,
is bounded. Each lift has a finite limit at a putative endpoint
and can be continued there. Denote by $\eta_j^\sigma$ the lift
starting at $(j-1/2)\pi/p$. Local uniqueness prevents two lifts
from meeting and gives $\eta_{j+2p}^\sigma=\eta_j^\sigma+2\pi$.
Thus $\eta_j^\sigma<\eta_{j+1}^\sigma$ and any $2p$ consecutive
lifts remain distinct modulo $2\pi$.

For any $\sigma$, the terms of order $\pm p$ in $Q_\sigma$ are
$\delta^p e^{\pm ip\eta}$. Thus $e^{ip\eta}Q_\sigma$ is a polynomial
of degree $2p$ in $e^{i\eta}$ with nonzero constant term. The $2p$
distinct zeros obtained above in one period account for all the
zeros of this polynomial, counted with multiplicity. They all lie
on the unit circle in the $e^{i\eta}$-plane. Thus a complex zero
of $Q_\sigma$ must satisfy $e^{-\operatorname{Im}\eta}=1$, i.e.,
$\eta$ is real.
By Rolle's theorem there is at least one zero of
$\partial_\eta Q_\sigma$ between any two consecutive zeros of
$Q_\sigma$. Applying the same degree bound to the derivative, we
see that there is exactly one such zero and that it is simple.

Write $\eta_j=\eta_j(\tau,L)\coloneqq\eta_j^1$. Let $\xi_j=\xi_j(\tau,L)$ and
$H_j(\tau,L)$ be given by
\begin{equation}\label{ang:max}
 \eta_j<\xi_j<\eta_{j+1},\qquad \partial_\eta Q(\xi_j,\tau,L)=0,
 \qquad H_j(\tau,L)\coloneqq |Q(\xi_j,\tau,L)|.
\end{equation}
The labels just chosen depend continuously on $(\tau,L)$. Indeed,
for any fixed $(\tau_0,L_0)$ cover the lifted path over $0\leq\sigma\leq1$
by finitely many implicit-function neighborhoods, subdividing the
path into consecutive subarcs in these neighborhoods. For parameters
close to $(\tau_0,L_0)$ the local branches still agree at the common
endpoints by uniqueness, and the starting value is unchanged. This
also proves real analyticity at $\sigma=1$, including one-sided
restriction at $L=2$ since the coefficients extend across $L=2$.
By simplicity and $Q(\xi_j,\tau,L)\ne0$, the same assertions hold
for $\xi_j$ and $H_j$. In particular, $H_j$ equals the maximum of
$|Q|$ on $[\eta_j,\eta_{j+1}]$, since the endpoints are zeros and
there is just one critical point in between. Since
$K_\sigma(\theta;\eta+\pi)=-JK_\sigma(\theta;\eta)J$ and $p$ is
even, $Q_\sigma$ is $\pi$-periodic in $\eta$. By continuation,
$\eta_{j+p}=\eta_j+\pi$. It follows from Lemma~\ref{ang:dual} that
\[
 y_j(\tau)=\pi/2-\eta_j(\tau,2),\qquad
 y_{j+p}(\tau)=y_j(\tau)-\pi,\qquad
 H_{j+p}(\tau)=H_j(\tau)=H_j(\tau,2).
\]

\smallskip
\noindent\emph{Step 3.} We prove \eqref{f:speed}. Take $L=2$, $\sigma=1$,
$\theta=\pi/p$ as in Step~1, and $\tau=\tan\vartheta$. Implicit differentiation at a zero compares
the derivatives in $\vartheta$ and $\eta$. Dividing each factor by
$\delta=b+d$ leaves the zeros unchanged and separates the variables.
Only the off-diagonal entries now depend on $\vartheta$. Put
$\widetilde Q(\eta,\vartheta)\coloneqq Q(\eta,\tan\vartheta,2)/\delta^p$.
We use the notation of Step~1 for the normalized matrices. For a
factor $R$ at angle $\varphi=\theta_a$,
\[
 a=e^{i\eta},\qquad
 c=\frac{-\tau^{-1}+\tau e^{i\varphi}}{\tau^{-1}+\tau}
   =-\cos^2\vartheta+e^{i\varphi}\sin^2\vartheta .
\]
Consequently
\[
 \partial_\vartheta c=\sin(2\vartheta)(1+e^{i\varphi}),\qquad
 \det R=1-|c|^2=\sin^2(2\vartheta)\cos^2(\varphi/2),
\]
and $|\partial_\vartheta c|=2\sqrt{\det R}$. Differentiating only $R$
in the product $RW$, we have
\[
 \operatorname{tr}\big((\partial_\eta R)W\big)=-(u_1+u_2),\qquad
 \operatorname{tr}\big((\partial_\vartheta R)W\big)
       =2\operatorname{Re}\big((\partial_\vartheta c)\bar f\big).
\]
At a zero, by \eqref{ang:sign},
\[
 \big|2\operatorname{Re}\big((\partial_\vartheta c)\bar f\big)\big|
 \leq 4|f|\sqrt{\det R}<4\sqrt{u_1u_2}\leq 2|u_1+u_2|.
\]
The strict inequality uses $|a|^2\det W>0$ also after the
normalization. Each derivative in $\eta$ contributes $-(u_1+u_2)$
with $u_1,u_2$ taken at adjacent positions of the same cycle. By
Step~1 all these contributions have the same sign. Summing over
the $p$ factors, we obtain
$|\partial_\vartheta\widetilde Q|<2|\partial_\eta\widetilde Q|$.
Differentiating $\widetilde Q(\pi/2-y_j(\tan\vartheta),\vartheta)=0$
gives
\[
 \left|\frac{d}{d\vartheta}y_j(\tan\vartheta)\right|
 =\left|\frac{\partial_\vartheta\widetilde Q}
              {\partial_\eta\widetilde Q}\right|_{\eta=\eta_j(\tan\vartheta,2)}
 <2.
\]

\subsection{The limiting peaks and the index of the central zero}

Two choices of $\tau$ serve different purposes. As $\tau\downarrow0$
the relevant angular intervals shrink to the origin. Returning to the
energy variable separates them and identifies their limiting peaks.
At $\tau=1$ we use a symmetry to locate the crossing at $E=0$ in
Section~4.5. Its index fixes the numbering of all the crossings.

\emph{The limit as $\tau\downarrow0$.}
We first locate the $p$ consecutive zeros which converge to $y=0$.
Let $L=2$. At $\eta=0$ we have, uniformly in $\sigma$ and $\theta$,
\[
 \frac{K_\sigma(\theta)}{\delta}\longrightarrow
 \begin{pmatrix}1&-\sigma\\-\sigma&1\end{pmatrix},\qquad
 \frac{Q_\sigma(0,\tau,2)}{\delta^p}\longrightarrow
 (1+\sigma)^p+(1-\sigma)^p\geq 2.
\]
By periodicity, for $\tau$ sufficiently small, neither $0$ nor $\pi$
is a zero during the continuation in $\sigma$. Hence the zeros in
$(0,\pi)$ are precisely $\eta_1,\ldots,\eta_p$. Since
$\eta_0<0<\eta_1$ and $\delta\to\infty$, we have
\[
 H_0(\tau)\geq |Q(0,\tau,2)|\longrightarrow\infty .
\]

For $F$ in a fixed compact interval, put
$y=y(F,\tau)\coloneqq\arcsin(F/(2(b+d)))$. As $\tau\downarrow0$,
$s\to1$ and $d\to0$ uniformly in $F$. By \eqref{f:M},
\[
 M_{y,\tau}(e^{i\varphi})\longrightarrow
 \begin{pmatrix}F-2\cos\varphi&1\\-1&0\end{pmatrix}=JA_F(\varphi)J.
\]
Since $J^2=I_2$, taking the trace of the product and comparing
\eqref{f:traceM} with \eqref{f:Ch}, we get
\[
 \mathcal P(y(F,\tau),\tau)\longrightarrow P_{r/p}(F)
 \quad\text{locally uniformly in }F .
\]
Let $x_1<\cdots<x_p$ be the zeros of $P_{r/p}$. Choose disjoint
intervals about these zeros, with endpoint values of opposite signs.
For $\tau$ small each interval is contained in
$(-2(b+d),2(b+d))$ and contains at least one zero of the left hand
side, by uniform convergence at its endpoints. As
$F=2(b+d)\cos\eta$ is strictly decreasing on $(0,\pi)$, these $p$
disjoint intervals exhaust all the zeros found above, in reverse
order. In particular each interval contains precisely one zero.
Shrinking the intervals, we obtain
\[
 F_j(\tau)\coloneqq2(b+d)\cos\eta_j(\tau,2)\longrightarrow x_{p+1-j},
 \qquad y_j(\tau)\longrightarrow 0,\quad 1\leq j\leq p .
\]
For $1\leq j<p$, the endpoints of $[F_{j+1}(\tau),F_j(\tau)]$
converge to $x_{p-j}$ and $x_{p+1-j}$. To pass to the maxima put
$F_\tau(v)=(1-v)F_{j+1}(\tau)+vF_j(\tau)$ for $0\le v\le1$.
Then $\mathcal P(y(F_\tau(v),\tau),\tau)$ converges uniformly to
$P_{r/p}((1-v)x_{p-j}+v x_{p+1-j})$, since $P_{r/p}$ is uniformly
continuous on a fixed compact interval containing the ranges of
all these $F_\tau$ for small $\tau$. Taking the supremum norms
on $[0,1]$ yields
\[
 \lim_{\tau\downarrow0}H_j(\tau)
 =\max_{x_{p-j}\leq F\leq x_{p+1-j}} |P_{r/p}(F)|
 =C_{r/p,p-j}=C_{r/p,j}.
\]

\emph{The central zero at $\tau=1$.}
Take $\tau=1$ and $\eta=\eta_*\coloneqq(\pi+\omega)/2=q\pi/(2p)$.
Let
\[
 D_0(\theta)\coloneqq
 \operatorname{diag}\big(e^{i(\theta-\omega)/2},e^{-i(\theta-\omega)/2}\big).
\]
Since $b=d=1$ and $e^{2i\eta_*}=-e^{i\omega}$, direct computation gives
\[
 K_\sigma(\theta)
 =-D_0(\theta+2\omega)\overline{K_\sigma(\theta)}D_0(\theta)^{-1}.
\]
Now $p$ is even and $r$ is odd, so
$D_0(\theta+2p\omega)=(-1)^rD_0(\theta)=-D_0(\theta)$.
Multiplying the $p$ identities and taking the trace, we have
$Q_\sigma=-\overline{Q_\sigma}$. Thus $Q_\sigma(\eta_*,1,2)=0$
for all $\sigma$, since the trace is real. At $\sigma=0$ this zero
has index $(q+1)/2$ since $p\eta_*/\pi=q/2$. By simplicity the
constant path at $\eta_*$ is the unique lift with this initial
value. Hence
$y_{(q+1)/2}(1)=\pi/2-\eta_*=-\omega/2$, which proves \eqref{f:centre}.

\subsection{Fourier equations and first variations}

We turn to \eqref{f:sign}. At a critical point $\eta=\xi_j$, the
motion of $\xi_j$ contributes nothing to the derivative of the peak,
since $\partial_\eta Q=0$ there. Our first task is therefore to rule
out simultaneous vanishing of $\partial_\eta Q$ and $\partial_\tau Q$.
The trace is independent of $\theta$, but the individual entries of
$X(\theta)$ retain useful information. Averaging the two derivatives
will involve only three Fourier coefficients, and the product relation
for $X$ will connect them to a nonzero coefficient at the edge of
the Fourier support.

In what follows $\sigma=1$, and we omit the subscript $\sigma$. Write
\[
 u(\theta)=\sum_{\ell\in\mathbb Z}U_\ell e^{i\ell(\theta-\omega)},
 \qquad v(\theta)=\sum_{\ell\in\mathbb Z}V_\ell e^{i\ell(\theta-\omega)}.
\]
Since $K(-\theta)=K(\theta)^{\mathsf t}$, reversing the order of the
product gives $X(-\theta)=X(\theta+2\omega)^{\mathsf t}$. Consequently
$u(2\omega-\theta)=u(\theta)$ and
$v(2\omega-\theta)=\overline{v(\theta)}$. Thus $u(\omega+x)$ is
real and even in $x$, and $v(\omega-x)=\overline{v(\omega+x)}$.
Uniqueness of the Fourier coefficients gives
$U_{-\ell}=U_\ell=\overline{U_\ell}$ and
$V_\ell=\overline{V_\ell}$. Moreover,
\begin{equation}\label{ang:support}
 U_\ell=0\quad (|\ell|>n),\qquad
 V_\ell=0\quad (\ell\notin[1-n,n]),\qquad |U_n|=1 .
\end{equation}
Indeed, in each term of the matrix product, upper and lower
off-diagonal entries occur alternately. In a diagonal entry the
numbers of these two choices are equal. In the upper right entry
there is one more upper choice than lower choices. This gives the
first two assertions. To get frequency $n$ in $X_{11}$, one must
choose $de^{i\theta_a}$ from each of $n$ upper entries and $-b$ from
each of $n$ lower entries. Reading the product from right to left,
the upper choices occur precisely at $a=1,3,\ldots,2n-1$. Hence the
coefficient of $e^{in\theta}$ in $X_{11}$ is
\[
 (-bd)^n\exp\!\left(2i\omega\sum_{m=1}^n(2m-1)\right)
 =(-1)^n e^{i\pi rn}=1.
\]
By \eqref{ang:decomp} the same coefficient equals $iU_ne^{-in\omega}$.
In particular $U_n=\sin(n\omega)$, independently of $\eta,\tau,L$.

To propagate information from the low modes to $U_n$, we shift the
starting point of the product by one factor. This gives equations
valid also when an individual factor is singular.

For $\ell\in\mathbb Z$, denote
\[
 R_\ell\coloneqq\sin(\eta-\ell\omega),\quad
 A_\ell\coloneqq\cos(\eta-\ell\omega),\quad
 B_\ell\coloneqq\cos(\ell\omega)U_\ell .
\]
We claim that
\begin{align}
 \delta R_\ell V_\ell&=dB_{\ell-1}-bB_\ell,\label{ang:link}\\
 2\delta\sin(\ell\omega)U_\ell
 &=bA_{-\ell}V_{-\ell}+dA_{\ell+1}V_{\ell+1}
            -bA_\ell V_\ell-dA_{1-\ell}V_{1-\ell}.\label{ang:diag}
\end{align}
For a function $f$ of $\theta$ write $f^+(\theta)=f(\theta+2\omega)$.
Set $c=c(\theta)\coloneqq-b+de^{i\theta}$. Since
$K(\theta_p)=K(\theta)$, we have $KX=X^+K$ by direct multiplication,
even when $K$ is singular. Comparing its two upper entries and
cancelling the scalar part of $X$, we get
\begin{align*}
 \delta(e^{i\eta}v-e^{-i\eta}v^+)&=ic(u+u^+),\\
 i\delta e^{i\eta}(u-u^+)&=v^+\bar c-c\bar v.
\end{align*}
The coefficients of $e^{i\ell\theta}$ in $u+u^+$ and $u-u^+$ are
$2B_\ell$ and $-2i\sin(\ell\omega)U_\ell$, respectively.
The corresponding coefficient in $e^{i\eta}v-e^{-i\eta}v^+$
is $2iR_\ell V_\ell$. Thus the first equality gives
\eqref{ang:link}. In the second one,
the coefficient on the right hand side is
\[
 -b e^{i\ell\omega}V_\ell+d e^{i(\ell+1)\omega}V_{\ell+1}
 +b e^{-i\ell\omega}V_{-\ell}-d e^{i(1-\ell)\omega}V_{1-\ell}.
\]
Multiplying the coefficient identity by $e^{-i\eta}$ and taking
real parts, we get \eqref{ang:diag}.

\begin{lemma}[First variations of the trace]\label{ang:var}
Write $\dot Q\coloneqq\tau\partial_\tau Q$, where $\eta$ and $L$
are fixed. Then
\begin{equation}\label{ang:variations}
 \partial_\eta Q=-2pU_0,\qquad
 \dot Q=\frac{2p}{\delta}(bA_0V_0+dA_1V_1).
\end{equation}
\end{lemma}
\begin{proof}
Denote by $\langle f\rangle$ the mean of $f$ with respect to $\theta$
over $[0,2\pi]$. Taking the mean in \eqref{ang:deriv}, we get the first
identity. For the second, we want to keep the full cyclic product
$X$ inside the trace so that averaging will pick out its Fourier
coefficients. We therefore write $\dot K$ as the sum of a left and
a right multiple of $K$. Put
\[
 g(\theta)\coloneqq b+de^{i\theta},\qquad
 W(a)\coloneqq\begin{pmatrix}0&a\\ \bar a&0\end{pmatrix}.
\]
Applying $\tau\partial_\tau$ to $c$ and $\delta$, we have
$\dot c=g$ and $\delta\dot\delta=d^2-b^2=\operatorname{Re}(g\bar c)$.
Consequently
\begin{equation}\label{ang:split}
 2\delta\dot K=W(e^{i\eta}g)K+KW(e^{-i\eta}g).
\end{equation}
Indeed the upper left entry on the right is
$e^{i\eta}(g\bar c+c\bar g)=2\delta\dot\delta e^{i\eta}$ and the
upper right entry is $2\delta g$. The other entries follow by
complex conjugation.

To apply the product rule, write $K_a=K(\theta_a)$ and read the
indices cyclically. At the position between $K_a$ and $K_{a-1}$,
the first term of \eqref{ang:split} for $K_{a-1}$ and the second
for $K_a$ insert the sum
$W_a=W(e^{i\eta}g(\theta_{a-1})+e^{-i\eta}g(\theta_a))$.
For $1\le a<p$ the resulting trace is
\[
 \operatorname{tr}(K_{p-1}\cdots K_a W_a K_{a-1}\cdots K_0)
 =\operatorname{tr}(W_a K_{a-1}\cdots K_0 K_{p-1}\cdots K_a)
 =\operatorname{tr}(W_a X(\theta_a)).
\]
For $a=0$ the insertion is between the last and first factors in the
cyclic product, giving $\operatorname{tr}(W_0 X(\theta_0))$. Thus
\begin{align*}
 2\delta\dot Q &=\sum_{a=0}^{p-1}
       \operatorname{tr}\big(W(w(\theta_a))X(\theta_a)\big),\\
 w(\theta)&\coloneqq e^{i\eta}g(\theta-2\omega)+e^{-i\eta}g(\theta)
          =2\big(bA_0+dA_1e^{i(\theta-\omega)}\big).
\end{align*}
Taking the mean is legitimate since $Q$ is independent of $\theta$.
Each summand has the same mean by translation invariance. Using
$\operatorname{tr}(W(w)X)=2\operatorname{Re}(w\bar v)$ and the
orthogonality of the Fourier modes gives
\[
 2\delta\dot Q=2p\operatorname{Re}\langle w\bar v\rangle
              =4p(bA_0V_0+dA_1V_1).
\]
This proves the lemma.
\end{proof}

\subsection{Forward recursion and nonvanishing at a critical point}

If both derivatives vanish, \eqref{ang:variations} gives $U_0=0$
and one relation between $V_0$ and $V_1$. Solving \eqref{ang:link}
for a single $V_\ell$ could entail division by zero. Instead we
solve for the pair $V_{-\ell},V_{\ell+1}$ together with $B_{\ell+1}$.
The determinant of this system is independent of $\eta$.

\begin{lemma}[Nonvanishing of the gradient]\label{ang:nonzero}
For any $\eta\in\mathbb R$, $\tau>0$ and $L\geq2$, the two
derivatives in \eqref{ang:variations} cannot vanish simultaneously.
\end{lemma}
\begin{proof}
Assume to the contrary that $\partial_\eta Q=\dot Q=0$.
Then $U_0=B_0=0$ and $bA_0V_0+dA_1V_1=0$.

\smallskip
\noindent\emph{Step 1.} We show successively that
$V_{-\ell}=V_{\ell+1}=B_{\ell+1}=0$ for $0\leq\ell<n$.
Assume $U_\ell=0$ and $V_i=0$ for $1-\ell\leq i\leq\ell$.
For $\ell=0$ the latter condition is empty. By
\eqref{ang:link} at $-\ell$ and $\ell+1$, using $B_{-i}=B_i$, we get
the first two rows of the following system,
\begin{equation}\label{ang:system}
 \begin{pmatrix}
  \delta R_{-\ell}&0&-d\\
  0&\delta R_{\ell+1}&b\\
  bA_{-\ell}&dA_{\ell+1}&0
 \end{pmatrix}
 \begin{pmatrix}V_{-\ell}\\ V_{\ell+1}\\ B_{\ell+1}\end{pmatrix}=0.
\end{equation}
For $\ell=0$ the last row follows from $\dot Q=0$. For $\ell\geq1$
it follows from \eqref{ang:diag}, since $U_\ell$,
$V_\ell$ and $V_{1-\ell}$ all vanish by the induction hypothesis.
The determinant of the matrix in \eqref{ang:system} is
\[
 \delta(R_{\ell+1}A_{-\ell}-R_{-\ell}A_{\ell+1})
 =-\delta\sin((2\ell+1)\omega)\ne0,
\]
since $1\leq2\ell+1\leq p-1$ and $(p,r)=1$. Thus all three unknowns
are zero. If $\ell+1<n$, then $\cos((\ell+1)\omega)\ne0$, so
$U_{\ell+1}=0$. Moreover the interval of vanishing $V_i$ has
expanded to $[-\ell,\ell+1]$. This completes the induction.

\smallskip
\noindent\emph{Step 2.} We have exhausted the support of $V$ in
\eqref{ang:support}. Since $\cos(n\omega)=0$, we cannot conclude
$U_n=0$ directly from $B_n=0$. However, by \eqref{ang:diag} at $n$,
$2\delta\sin(n\omega)U_n=0$. As $|\sin(n\omega)|=1$, this contradicts
$|U_n|=1$.
\end{proof}

By \eqref{ang:max}, $\partial_\eta Q$ vanishes at $\xi_j$, and so
\[
 \tau\partial_\tau H_j(\tau,L)
 =\operatorname{sgn}\big(Q(\xi_j,\tau,L)\big)\dot Q(\xi_j,\tau,L).
\]
The term containing $\partial_\tau\xi_j$ vanishes in the chain
rule. By Lemma~\ref{ang:nonzero}, the continuous function
$\partial_\tau H_j$ never vanishes. Thus its sign is constant on the
connected set $(0,\infty)\times[2,\infty)$ for each fixed $j$.

\subsection{Backward recursion and the sign of each variation}

It now suffices to compare $H_j(\tau_1,L)$ and $H_j(\tau_2,L)$
for two fixed values $\tau_1<\tau_2$ at a single $L$. We let $L$
grow because the diagonal part then determines the limiting position
of the peak. At this position just one of the factors $R_\ell$ in
\eqref{ang:link} tends to zero for $1-n\le\ell\le n$. This singles
out the Fourier coefficient that will decide the comparison.

Fix $\tau>0$. We study $H_j(\tau,L)$ as $L\to\infty$. Dividing
the matrices $K_\sigma$ by $\delta$ and taking the product, we have
\[
 \delta^{-p}Q_\sigma(\eta,\tau,L)\longrightarrow 2\cos(p\eta)
 \quad\text{in } C^2(\mathbb R/2\pi\mathbb Z)
\]
uniformly in $\sigma\in[0,1]$. Indeed, each normalized factor is
$\operatorname{diag}(e^{i\eta},e^{-i\eta})+O(\delta^{-1})$ in this
norm. Choose disjoint neighborhoods of the zeros of $\cos(p\eta)$
modulo $2\pi$. On their complement the normalized trace is bounded
away from zero for $L$ large, uniformly in $\sigma$. Each lift
therefore stays in the neighborhood of its initial value. Shrinking
the neighborhoods, we have $\eta_j(\tau,L)\to(j-1/2)\pi/p$. Since
the derivative of the limit has only one zero on the closed interval
between these limiting consecutive zeros, \eqref{ang:max} and the
convergence of the derivatives give $\xi_j(\tau,L)\to j\pi/p$.

In the sequel we evaluate all the Fourier coefficients at $\eta=\xi_j$.
Let $k$ be the unique integer in $[1-n,n]$ such that $kr\equiv j\pmod p$.
Then $R_k\to0$, while for all the other indices $\ell$ in this
interval, $|R_\ell|$ is bounded away from zero for $L$ large. Indeed, the limit
of $R_\ell$ is $\sin((j-\ell r)\pi/p)$ and there are just $p$
indices in $[1-n,n]$. Denote
by $\|U\|$ and $\|V\|$ the Euclidean norms of the two sequences of
coefficients. We have
\begin{equation}\label{ang:small}
 \|U\|=O(\delta^{-1}\|V\|),\qquad
 V_\ell=O(\delta^{-2}\|V\|)\quad(\ell\ne k).
\end{equation}
Indeed $U_0=0$ by \eqref{ang:variations}, while for $0<|\ell|\leq n$,
$\sin(\ell\omega)\ne0$. Thus \eqref{ang:diag} gives the first estimate.
Applying \eqref{ang:link} to $\ell\ne k$ in the support of $V$, we
obtain the second one. In particular $\|V\|$ cannot vanish as
$|U_n|=1$. All constants in these estimates may depend on the fixed
$\tau$.

To see what this concentration means for the peak, we subtract a
quantity common to all values of $\tau$ at the same $L$.
By \eqref{ang:K},
\[
 \Delta(L)\coloneqq\langle\det X(\theta)\rangle
 =\left\langle\prod_{a=0}^{p-1}(L+2\cos\theta_a)\right\rangle
\]
is independent of $\tau$. At $\eta=\xi_j$, taking the determinant
in \eqref{ang:decomp} and then averaging over $\theta$, we get by
Parseval's identity and \eqref{ang:small},
\[
 \begin{aligned}
 \frac{H_j(\tau,L)^2}{4}-\Delta(L)
 &=\langle |v|^2-u^2\rangle=\|V\|^2-\|U\|^2\\
 &=|V_k|^2\big(1+O(\delta^{-2})\big).
 \end{aligned}
\]
Indeed $\sum_{\ell\ne k}|V_\ell|^2=O(\delta^{-4}\|V\|^2)$ and
$\|U\|^2=O(\delta^{-2}\|V\|^2)$. Thus it suffices to find the leading
term of $|V_k|$. The forward recursion started at the middle of the
Fourier support. We now start at its edge, where $|U_n|=1$, and stop
at the first pair $(V_\ell,V_{1-\ell})$ containing $V_k$. This is
precisely the pair with $\ell=\max\{k,1-k\}$.

\begin{lemma}[Leading term of the resonant coefficient]\label{ang:leading}
Let $t\coloneqq\max\{k,1-k\}$. There exists a constant $c_k>0$,
independent of $\tau$, such that
\begin{equation}\label{ang:asym}
 \lim_{L\to\infty}\delta^{-(p-2t+1)}|V_k|
 =c_k\begin{cases}
       \tau,& k>0,\\
       \tau^{-1},& k\leq0 .
      \end{cases}
\end{equation}
\end{lemma}

\begin{proof}
The pair $(V_\ell,V_{1-\ell})$ has a different degree bound at each
step of the recursion. We first determine the powers of $\delta$ by
counting the factors needed to produce each Fourier mode. After this
rescaling we can pass to the limit in \eqref{ang:link} and
\eqref{ang:diag} and work backwards from $U_n$ to the pair containing
$V_k$.

\smallskip
\noindent\emph{Step 1.} For fixed $\eta$ and $\tau$, the Fourier
coefficients are polynomials in $\delta$. For $1\leq\ell\leq n$,
frequency $\ell$ in a diagonal entry requires at least $2\ell$
off-diagonal entries in the product. Either frequency $\ell$ or
$1-\ell$ in the upper right entry requires at least $2\ell-1$.
Only diagonal entries contribute powers of $\delta$. Thus the degrees
of $U_\ell$ and of $V_\ell,V_{1-\ell}$ are bounded by $p-2\ell$
and $p-2\ell+1$, respectively. The coefficients of these polynomials
are continuous in $\eta$. Since $\xi_j\to j\pi/p$, the limits
\[
 u_\ell\coloneqq\lim_{L\to\infty}\frac{U_\ell}{\delta^{p-2\ell}},
 \qquad (x_\ell,z_\ell)\coloneqq
 \lim_{L\to\infty}\frac{(bV_\ell,dV_{1-\ell})}{\delta^{p-2\ell+1}}
\]
exist. Since $U_0=0$ at $\eta=\xi_j$ by \eqref{ang:variations}, set
$u_0=0$ and $C_\ell^*\coloneqq\cos(\ell\omega)u_\ell$ for $0\le\ell\le n$.

\smallskip
\noindent\emph{Step 2.} By \eqref{ang:link} at $\ell$ and $1-\ell$,
\begin{align*}
 \delta R_\ell bV_\ell&=B_{\ell-1}-b^2 B_\ell,\\
 \delta R_{1-\ell}dV_{1-\ell}&=d^2 B_\ell-B_{\ell-1}.
\end{align*}
Divide both equalities by $\delta^{p-2\ell+2}$ and divide
\eqref{ang:diag} by $\delta^{p-2\ell+1}$. By Step~1 the normalized
terms containing $B_\ell$ are $O(\delta^{-2})$. For $\ell<n$, Step~1
at $\ell+1$ gives the same bound for the terms containing $V_{-\ell}$
and $V_{\ell+1}$. For $\ell=n$, both coefficients vanish by
\eqref{ang:support}. In the following formulas $R_i,A_i$ are evaluated
at $\eta=j\pi/p$. Letting $L\to\infty$,
we obtain
\[
 R_\ell x_\ell=C_{\ell-1}^*=-R_{1-\ell}z_\ell,\qquad
 A_\ell x_\ell+A_{1-\ell}z_\ell=-2\sin(\ell\omega)u_\ell .
\]
Since $A_\ell R_{1-\ell}-A_{1-\ell}R_\ell=\sin((2\ell-1)\omega)\ne0$,
we have
\begin{equation}\label{ang:rec}
 (x_\ell,z_\ell,C_{\ell-1}^*)
 =\frac{-2\sin(\ell\omega)u_\ell}{\sin((2\ell-1)\omega)}
       (R_{1-\ell},-R_\ell,R_\ell R_{1-\ell}).
\end{equation}

\smallskip
\noindent\emph{Step 3.} By \eqref{ang:support}, $|u_n|=1$.
For $t<\ell\leq n$, both $R_\ell$ and $R_{1-\ell}$ are nonzero.
As $\cos((\ell-1)\omega)\ne0$, the last component in \eqref{ang:rec}
determines $u_{\ell-1}$ from $u_\ell$ by a nonzero factor independent
of $\tau$. It follows by induction that $|u_t|$ is positive and
independent of $\tau$. When $t=n$ this conclusion follows at once
from $|u_n|=1$, without using a recursion step.

If $k>0$, then $k=t$ and $R_t=0$, $R_{1-t}\ne0$. The first component
of \eqref{ang:rec} gives $|x_t|>0$, independent of $\tau$.
By the definition of $x_t$, the limit in \eqref{ang:asym} equals
$|x_t|/b=|x_t|\tau$. If $k\leq0$, then $k=1-t$ and $R_{1-t}=0$,
$R_t\ne0$. Similarly, $|z_t|>0$ is independent of $\tau$, and
the limit is $|z_t|/d=|z_t|\tau^{-1}$. In particular the case $k=0$
uses $t=1$ and $z_1$. Replacing $j$ by $j+p$
leaves $|V_k|$ unchanged, since the corresponding $\xi_j$ increases
by $\pi$ and $X$ is conjugated by $J$. Thus the constant depends
only on $k$ for fixed $p,r$. This proves the lemma.
\end{proof}

\begin{proof}[Completion of the proof of Lemma~\ref{f:angular}]
We return to the expression for $H_j(\tau,L)^2/4-\Delta(L)$
obtained above. The scale $\delta$ depends on $\tau$, so we first
pass to a common scale for comparing two values of $\tau$. Since
$\delta^2/L\to1$,
Lemma~\ref{ang:leading} implies that
\[
 \lim_{L\to\infty}
 \frac{H_j(\tau,L)^2/4-\Delta(L)}{L^{p-2t+1}}
 =c_k^2\begin{cases}
         \tau^2,& k>0,\\
         \tau^{-2},& k\leq0 .
        \end{cases}
\]
Fix $0<\tau_1<\tau_2$. Subtracting the two formulas at the same
$L$ eliminates $\Delta(L)$. Only pointwise convergence at these
two parameters is needed. The limiting difference is nonzero,
and both $H_j$ are positive. Thus for all sufficiently large $L$,
\[
 \begin{cases}
 H_j(\tau_2,L)>H_j(\tau_1,L),& k>0,\\
 H_j(\tau_2,L)<H_j(\tau_1,L),& k\leq0 .
 \end{cases}
\]
By the mean value theorem and Lemma~\ref{ang:nonzero}, the sign of
$\partial_\tau H_j$ is positive for $k>0$ and negative for $k\leq0$
throughout $(0,\infty)\times[2,\infty)$. Taking $L=2$, we obtain
\eqref{f:sign}. This completes the proof.
\end{proof}

\section{The energy curve from Harper monodromy}\label{sec:energycurve}

In this section we prove Lemma~\ref{f:curve}. Recall that $q=p+r$. Write
\[
 c\coloneqq \frac qp,\qquad h\coloneqq \frac{2\pi}{c},\qquad Z=Z(z)\coloneqq e^{icz}.
\]
We consider the Harper equation
\begin{equation}\label{e6:harper}
 \frac12\big(f(z+h)+f(z-h)\big)+\cos z\,f(z)=Ef(z).
\end{equation}
The two sides of \eqref{f:recover} arise from the same translation.
A step of length $h$ has transfer matrix $A_{2E}(z)$. Translation
by $2\pi$ preserves \eqref{e6:harper}, so it acts on a fundamental
system by a matrix of $h$-periodic coefficients. Since $qh=2\pi p$,
the two products for this displacement will have the same trace.
Our task is to choose a basis in which the second matrix takes the
form $M_{Y(E),\tau(E)}(Z)$ of \eqref{f:M}.

There is also a condition on how this basis varies with $E$.
For the crossings in \eqref{f:cross} we need
$Y'(E)>2|\vartheta'(E)|$, where $\vartheta=\arctan\tau$.
We shall obtain the two signs in this inequality from the even and
odd parts of a single solution about $z=\pi$. This is why we need to
follow the same normalized solution through every energy in $[-2,2]$.

\subsection{Minimal solutions and the Buslaev--Fedotov matrix}

The choice of solution is dictated by the phase calculation in
Section~6.3. Along the line $z=\pi+iw$ we want the even and odd
parts to have one oscillatory coefficient in common. We therefore choose the minimal
solution $\psi_D$ for which the periodic coefficient of $g_-$ in
the lower expansion has zero constant Fourier term.

We use the Harper equation and the canonical phases of Buslaev and
Fedotov~\cite[(166)--(168), p.~1163]{BF} with
\[
 \lambda=1,\qquad \xi=0,\qquad \phi_+=\phi_-=-\pi.
\]
Indeed, the two degrees equal one, the upper right entry of $A_{2E}$ is
$-1$ and $\phi_+-\phi_-=0$ satisfies the consistency condition
\cite[(18)]{BF}. Thus \cite[Theorem~1.2]{BF} gives a minimal entire
solution $\psi_D$. Since $c>1$, we have
$\operatorname{Im}\xi=0>-\pi+h/2$, as required in
\cite[Proposition~3.1, p.~1130]{BF}.

The first component $f(z,E)$ of $\psi_D$ is meromorphic in $E$ by
\cite[Theorem~7.3, p.~1165]{BF}. We often omit $E$. Let $f_\pm$ and
$g_\pm$ denote the first components of the canonical bases at $+i\infty$
and $-i\infty$, respectively. By \cite[\S\S1.7--1.8, (19)--(20)]{BF}, we have
\begin{equation}\label{e6:expansions}
 \begin{aligned}
 f(z)&=(A+O(Z))f_+(z)+(B+O(Z))f_-(z)
       &&(\operatorname{Im}z\to+\infty),\\
 f(z)&=(C+O(Z^{-1}))g_+(z)+(D_1 Z^{-1}+O(Z^{-2}))g_-(z)
       &&(\operatorname{Im}z\to-\infty).
 \end{aligned}
\end{equation}
The four coefficient functions in these representations are $h$-periodic
in $z$. This periodicity follows by expanding the column $(f(z),f(z-h))^{\mathsf t}$ in the two solution columns and translating the expansion by $h$. All three columns are multiplied by the same invertible matrix, so the coefficients remain unchanged. The choice of the solution $\psi_D$ means precisely that the four periodic
coefficients are bounded at the respective ends and the coefficient of
$g_-$ tends to zero. Thus they extend holomorphically to the origin
in the variables $Z$ and $Z^{-1}$, respectively. In particular, the
coefficient of $g_-$ has zero constant term.
We write $D_1$ for its first Fourier coefficient, denoted by $D_D$ in
\cite[\S1.8]{BF}. By \cite[Theorems~1.1a and~1.1b, (10), (13)]{BF},
uniformly for $\operatorname{Re}z$ in any bounded interval,
\begin{equation}\label{e6:bases}
 \begin{aligned}
 f_\pm(z)&=\exp\left(\pm\frac{i}{2h}(z-\pi)^2+\frac{iz}2\right)(1+o(1))
 &&(\operatorname{Im}z\to+\infty),\\
 g_\pm(z)&=\exp\left(\pm\frac{i}{2h}(z-\pi)^2-\frac{iz}2\right)(1+o(1))
 &&(\operatorname{Im}z\to-\infty).
 \end{aligned}
\end{equation}

We use the remaining lower coefficient $C$ to fix the scalar
normalization. The two combinations $f(\pi+iw)\pm f(\pi-iw)$ will
then have leading coefficient pairs $(A\mp1,B)$. We first identify
the entries of the translation matrix at energies where this
normalization is available.

For generic $E$ we normalize $f$ by $C=1$ as in
\cite[\S7.1, p.~1163]{BF}. Here and below, generic means outside a
discrete set of energies. Since $\sigma$ in \cite[(169)]{BF} interchanges the two
components, the first component of $\psi_B$ in \cite[(176)]{BF} is $f(2\pi-z)$.
By \cite[Theorem~7.3 and its proof, pp.~1165--1166]{BF}, the Wronskian
of the two solutions is meromorphic in $E$ and does not vanish identically.
Define
\[
 \mathcal F(z)\coloneqq \begin{pmatrix}
 f(z)& f(z-h)\\
 f(2\pi-z)&f(2\pi-z+h)
 \end{pmatrix}.
\]
The rows of $\mathcal F$ correspond to the two solutions, and its
columns to the two consecutive arguments. Hence a step of length $h$
acts on the columns, whereas translation by $2\pi$ combines the rows.
In fact, by \eqref{e6:harper},
$\mathcal F(z+h)=\mathcal F(z)A_{2E}(z)^{\mathsf t}$.
In the convention of \cite[\S1.10, p.~1113, display preceding (23)]{BF},
the fundamental matrix is $\mathcal F(z)^{\mathsf t}$ and translation by
$2\pi$ acts on its right by $M(Z)^{\mathsf t}$. Thus
\cite[Theorem~7.3, (178) and the formulas below it]{BF} gives
\begin{equation}\label{e6:mono}
 \mathcal F(z+2\pi)=M(Z)\mathcal F(z),\qquad
 t=-A,\qquad s=-D_1/B .
\end{equation}
In fact, put $t=i\tau$ and $F=(\tau+\tau^{-1})(s^{-1}-s)/i$. Then
\[
 \frac{1-s^2-t^2}{st}=F-i\tau s,\qquad st=i\tau s.
\]
The two off-diagonal entries in \cite[(178)]{BF} are $s+tZ^{-1}$
and $-s-tZ$. Hence we obtain \eqref{f:M}, provided that $\tau>0$ and
$s=e^{-iy}$ for some $y\in\RR$. We will verify both conditions for
every $E\in[-2,2]$. In Section~6.4 we also derive \eqref{e6:mono}
directly from the two expansions, including the energies at which the
original normalization may be singular.

The flux identity below will place $A(E)$ on the imaginary axis for
real $E$. Once zeros have been excluded, the value at a single energy
decides the sign of $\tau$ throughout the interval. At $E=0$ the integral equation in
\cite[p.~1166, proof of Theorem~7.3]{BF} reduces to $\psi=m$.
Write $C_*\coloneqq 2\sqrt{\pi h}\exp(-i\pi^2/(4h)+ih/16)$. By
\cite[(75)--(77), (79), p.~1130, and \S3.5, item~6, pp.~1135--1136]{BF},
the corresponding coefficients are
$a_0=iC_*$ and $c_0=-C_*$. To identify them, take
$\operatorname{Re}z=\pi-h/4$ in the upper expansion. The ratio of the
moduli of the minus and plus exponentials is $e^{-\operatorname{Im}z/2}$.
In the lower expansion take $\operatorname{Re}z=\pi$. The exponentials
have the same modulus there, and the second term has the additional
factor $Z^{-1}$. Division by the respective plus exponentials gives
the two constants for $m$. Consequently, under the normalization $C=1$,
\begin{equation}\label{e6:zero}
 A(0)=a_0/c_0=-i.
\end{equation}

\subsection{Reflection and removal of the exceptional energies}

The coefficient $s=-D_1/B$ involves data from opposite ends of
the complex plane. A reflection taking $E$ to $-E$ will express
$D_1(E)$ in terms of $A(E)$ and $B(-E)$. This reduces the subsequent
phase estimates to the two upper coefficients. To use the reflection
at every energy, we also have to remove the possible singularities
of the normalization $C=1$.

\begin{lemma}[Regularity of the normalized solution]\label{l6:regular}
For any $E\in[-2,2]$ there exists a unique entire solution of
\eqref{e6:harper} satisfying \eqref{e6:expansions} with $C=1$,
where the coefficients in the two bases are $h$-periodic as above.
This solution and its leading coefficients are holomorphic in $E$ in a
neighborhood of $[-2,2]$, where $A$ does not vanish. Moreover, for
$\chi\coloneqq \pi^2/(2h)$, we have
\begin{equation}\label{e6:reflection}
 A(-E)=-\frac{1}{A(E)},\qquad
 B(-E)=-e^{-2i\chi}\frac{D_1(E)}{A(E)}.
\end{equation}
\end{lemma}

\begin{proof}
Suppose that the normalized solution had a pole at $E_0$. Its leading
Laurent coefficient would be a nonzero solution at $E_0$ with lower
coefficient $C=0$, since the normalized coefficient is identically one.
Steps~1 and~2 rule out such a solution in the class \eqref{e6:expansions}.
Steps~3 and~4 justify the two points implicit in this argument. The
leading coefficient must be an entire solution in $z$, and it must
have the required behavior at both imaginary ends.

\smallskip
\noindent\textit{Step 1. The action of the reflection on the coefficients.}
The reflection $z\mapsto2\pi-z$ used in Section~6.1 preserves the
energy. To reverse its sign we reflect about $\pi/2$ instead. This
changes the sign of the cosine, and the exponential factor below
changes the signs of both shifts.
For any solution $f$ satisfying \eqref{e6:expansions}, define
\begin{equation}\label{e6:operator}
 (\mathcal R_h f)(z)\coloneqq e^{-i\pi z/h}f(\pi-z).
\end{equation}
Since $e^{-i\pi(z\pm h)/h}=-e^{-i\pi z/h}$ and
$\cos(\pi-z)=-\cos z$, $\mathcal R_h f$ solves \eqref{e6:harper}
with energy $-E$. We claim that its coefficients are given by
\begin{equation}\label{e6:swap}
 (A,B,C,D_1)\longmapsto
 (-ie^{-i\chi}C,\,-ie^{-3i\chi}D_1,\,ie^{-i\chi}A,\,ie^{i\chi}B).
\end{equation}
Indeed, $Z(\pi-z)=e^{4i\chi}Z(z)^{-1}$. Substituting $\pi-z$ for $z$ in
\eqref{e6:bases}, we get, as $\operatorname{Im}z\to+\infty$,
\[
 \frac{(\mathcal R_h g_+)(z)}{f_+(z,-E)}\longrightarrow -ie^{-i\chi},
 \qquad
 \frac{\mathcal R_h(Z^{-1}g_-)(z)}{f_-(z,-E)}
       \longrightarrow -ie^{-3i\chi}.
\]
Here the second ratio uses the factor
$Z(\pi-z)^{-1}=e^{-4i\chi}Z(z)$, which changes the linear term
in the exponential. The other two factors follow from
$\mathcal R_h^2=e^{-2i\chi}I$.

The asymptotic ratios compare individual solutions. To read off
the coefficients in \eqref{e6:swap} we must also show that reflection
does not mix the two basis solutions. A periodic Wronskian detects
any such mixing, even if one term is exponentially small.
Suppose that $u,v$ solve the same equation and have the same upper
plus asymptotics in \eqref{e6:bases}. Their Wronskian
\[
 W(z)\coloneqq u(z)v(z-h)-u(z-h)v(z)
\]
is $h$-periodic by \eqref{e6:harper}. For $z=x+iy$ the modulus of the
upper plus exponential equals $\exp((-1/2-(x-\pi)/h)y)$. Given $N>0$,
choose $x_0$ sufficiently large. Then $W(x+iy)=O(e^{-Ny})$ uniformly
for $x\in[x_0,x_0+h]$ as $y\to+\infty$. By periodicity this estimate
holds for all $x$. Viewed as a function of $Z$, $W$ is holomorphic in a
punctured disk. On $|Z|=e^{-cy}$ its Laurent coefficient of order $l$
is bounded by $O(e^{(cl-N)y})$. Taking $N>cl$ and letting $y\to+\infty$
shows that this coefficient vanishes. Thus $W\equiv0$ and $u/v$ is
$h$-periodic with limit one. For the upper minus sign we take $x_0$
sufficiently negative. At the lower end we reverse the two directions,
first multiplying by $Z$ when comparing with $Z^{-1}g_-$.
Indeed, in each case the denominator is nonzero sufficiently far out
in one strip of width $h$, by the prescribed asymptotics. The ratio
then extends periodically to a half-plane. As a function of $Z$ or
$Z^{-1}$ it has a removable singularity at the origin with value one.
The resulting periodic factors and their reciprocals have constant
term one. They preserve the leading coefficients and the missing constant
term in \eqref{e6:expansions}. This proves \eqref{e6:swap}.

\smallskip
\noindent\textit{Step 2. Nonvanishing of $A$ and $C$.}
By reflection, either vanishing condition gives a solution with
upper coefficient $A=0$. The gain in decay then permits a Fourier
transform on the imaginary axis. In that representation the shift
term and the potential each contribute at least the squared norm,
with a strict inequality for the potential.
Fix $E\in[-2,2]$. Suppose that a nonzero solution satisfying
\eqref{e6:expansions} has $A=0$ or $C=0$. In the first case put
$u_0=f$ and $E'=E$. In the second case put $u_0=\mathcal R_hf$ and
$E'=-E$. By \eqref{e6:swap}, the upper plus coefficient of $u_0$
has zero constant term in either case. We claim that for $|x|\le h$
and $|v|$ large,
\begin{equation}\label{e6:decay}
 |u_0(x+iv)|\le C_0\exp\left[-\left(\frac{c+1}{2}
                                  -\frac{|x|}{h}\right)|v|\right].
\end{equation}
Indeed, for $v>0$ the coefficients of $f_+,f_-$ are $O(e^{-cv})$
and $O(1)$, respectively. Since $\pi/h=c/2$, the corresponding
exponents in \eqref{e6:bases}, after multiplication, are
$(-(c+1)/2-x/h)v$ and $(-(c+1)/2+x/h)v$. For $v<0$ we use that the
coefficients of $g_+,g_-$ are $O(1)$ and $O(e^{-c|v|})$, respectively.
This gives the same two bounds in the reverse order.

Let $w_0(v)\coloneqq u_0(iv)$. By \eqref{e6:decay}, $w_0$ decays exponentially
in the closed strip $|\operatorname{Im}v|\le h$ with rate at least
$(c-1)/2>0$. On the real axis the rate is $(c+1)/2>1$. In particular,
$\cosh(v)w_0(v)\in L^2(\RR)$. By \eqref{e6:harper},
\[
 \tfrac12\big(w_0(v+ih)+w_0(v-ih)\big)+\cosh(v)w_0(v)=E'w_0(v).
\]
For the Fourier transform with kernel $(2\pi)^{-1/2}e^{-iv\xi}$,
we can shift the contour in this strip. For fixed real $\xi$ the two
vertical integrals at $\pm R$ are bounded by
$O(h e^{h|\xi|-(c-1)R/2})$. Thus
$\widehat{w_0(\,\cdot\,\pm ih)}(\xi)=e^{\mp h\xi}\widehat w_0(\xi)$,
and both weighted Fourier transforms belong to $L^2(\RR)$.
Taking the inner product with $w_0$ and using Plancherel's identity, we get
\begin{equation}\label{e6:contradiction}
 \begin{aligned}
 E'\|w_0\|_2^2
 &=\int_{\RR}\cosh(h\xi)|\widehat w_0(\xi)|^2\,d\xi
   +\int_{\RR}\cosh(v)|w_0(v)|^2\,dv\\
 &>2\|w_0\|_2^2.
 \end{aligned}
\end{equation}
Here we used that $\cosh(v)>1$ almost everywhere and $w_0\not\equiv0$.
This contradicts $E'\le2$. Hence $AC\ne0$ for any such nonzero
solution. Taking the difference of two solutions with $C=1$ proves
uniqueness. Dividing the four coefficients in \eqref{e6:swap} by
$ie^{-i\chi}A$ gives \eqref{e6:reflection} whenever the normalized
solutions exist.

\smallskip
\noindent\textit{Step 3. A common bound on the order of a pole.}
Fix $E_0\in[-2,2]$. To extract one Laurent coefficient satisfying
the difference equation, we must use the same power of $E-E_0$ at
$z-h$, $z$ and $z+h$ for every $z$. We first obtain such a power on
a single contour from the analytic Fredholm theorem. We then check
that continuation off the contour introduces no further poles.
For this we use the construction in \cite[\S\S4.1--4.2, pp.~1137--1140]{BF}.

As in \cite[(99)--(100)]{BF}, take $\Gamma=\{\gamma(v)+iv:v\in\RR\}$
with $\gamma$ smooth, equal to $0$ near $-\infty$ and to $\pi$ near
$+\infty$. The perturbation $w$ in \cite[(89)]{BF} is the constant $2E$.
Condition~(91) of \cite[p.~1137]{BF} holds since $2i\xi=0$, whereas
every element of the exceptional set in that condition has absolute
value at least $2\pi+h$.
Taking $\mu=1/2$ in \cite[(90), (102), (104)]{BF}, we put
\[
 p_0(v)\coloneqq e^{(\pi/h)\max(0,-v)},\qquad
 \varpi(v)\coloneqq e^{|v|/2}p_0(v)^2,\qquad
 H\coloneqq L^2(\Gamma,\varpi\,|d\zeta|).
\]
For generic $E$, the unnormalized first component $\psi$ constructed
in \cite[proof of Theorem~7.3, p.~1166]{BF} satisfies
$\psi=m+E\widetilde K\psi$ on $\Gamma$ by \cite[(92)--(94)]{BF}.
The operator $\widetilde K$ is independent of $E$ and is Hilbert--Schmidt
on $H$ by \cite[\S4.1.5, after (105), p.~1139]{BF}, hence compact. Also,
$|m(\gamma(v)+iv)|\le C e^{-|v|/2}/p_0(v)$ by \cite[(101)]{BF},
so that $m\in H$. Since $I-E\widetilde K$ is invertible at $E=0$,
the analytic Fredholm theorem gives a disk $U$ about $E_0$ and
$d\ge0$ such that
\[
 \Psi(\cdot,E)\coloneqq (E-E_0)^d(I-E\widetilde K)^{-1}m
\]
is holomorphic on $U$ with values in $H$, the inverse existing on
$U\setminus\{E_0\}$. The exceptional energies in \cite[Theorem~7.3]{BF}
and the zeros of the normalizing coefficient are discrete. Shrinking
$U$ if necessary, we may assume that every $E\in U\setminus\{E_0\}$ is
generic.

We claim that the same disk and exponent work for the continuation
in $z$. Let $S_h=\{x+iv:|x-\gamma(v)|<h\}$ and write $K(z,\zeta)$ for
the kernel of $\widetilde K$ with respect to $d\zeta$. By \cite[(93)--(94)]{BF},
it is a constant multiple of
\[
 \left(\cot\frac{\pi(\zeta-z)}{h}+i\right)
 \big(m(z)\widetilde m(\zeta)-m(\zeta)\widetilde m(z)\big),
\]
where $\widetilde m$ is the second entire solution in
\cite[(95)--(98)]{BF}. For $z\in S_h$ and $\zeta\in\Gamma$ the
only possible pole $\zeta=z$ is removable. For $z$ in a compact subset
of $S_h$ the cotangent stays bounded on the tails. By
\cite[(101)--(103)]{BF}, with $v=\operatorname{Im}\zeta$,
\[
 |m(\zeta)|+|\widetilde m(\zeta)|=O(e^{-|v|/2}p_0(v)),\qquad
 |K(z,\zeta)|/\sqrt{\varpi(v)}=O(e^{-3|v|/4}).
\]
Hence integration against this kernel is a bounded functional on $H$,
locally uniformly in $z$. It depends holomorphically on $z$, by Cauchy's
formula on small disks and the same bound. It follows that
\[
 \Psi(z,E)=(E-E_0)^dm(z)+E\int_\Gamma K(z,\zeta)\Psi(\zeta,E)\,d\zeta
\]
gives a jointly holomorphic representative on $S_h\times U$.

The current strip has width $2h$, so it contains no triple
$z-h,z,z+h$ at a common height. A slight enlargement will give
an overlap on which the difference equation can be used to continue
the solution. To obtain this overlap, we follow the contour
deformation in \cite[proof of Proposition~4.1, p.~1140]{BF}.
Fix any bounded open interval of heights $J$. Take a smooth
function $\eta$ of compact support, equal to $h/2$ on $J$ and satisfying
$0\le\eta\le h/2$. In the last integral replace $\gamma$ in turn by
$\gamma+\eta$ and $\gamma-\eta$, using the representative on $S_h$
on the moved arcs. This defines holomorphic functions on the two
corresponding strips of radius $h$, with the same $U$. On the overlap
of either strip with $S_h$, $z$ lies at horizontal distance less than
$h$ from each intermediate contour. Thus no pole at $\zeta=z+kh$,
$k\in\ZZ\setminus\{0\}$, is crossed. Cauchy's theorem on the compact
region between the contours proves agreement there. At each height in
$J$ the union now contains $|x-\gamma(v)|<3h/2$.

On the punctured disk the continuation satisfies
\[
 \Psi(z+h,E)=2(E-\cos z)\Psi(z,E)-\Psi(z-h,E)
\]
by \cite[Proposition~4.2, p.~1140]{BF}. The identity extends to $U$ wherever
the three values are defined in the strip. It therefore continues
$\Psi$ holomorphically by steps of length $h$ to the right and to the
left, with agreement on each overlap. This covers any prescribed
compact subset of the $z$-plane by taking $J$ sufficiently large and
does not increase $d$.

The lower plus coefficient of $\psi$ is a meromorphic scalar function
which is nonzero at $E=0$. Its reciprocal is meromorphic as well. Thus
the normalized solution $f$ has a common bound on the order of its
poles at $E_0$, and its Laurent expansion, obtained by integration
along a fixed circle in $U$, has entire coefficients in $z$. Denote by $\nu_0$ the least exponent in the
Laurent expansion of $f$ at $E_0$ for which the coefficient does not
vanish identically in $z$. Set
\begin{equation}\label{e6:clear}
 f^\circ(z,E)\coloneqq (E-E_0)^{-\nu_0}f(z,E),\qquad
 f_*\coloneqq f^\circ(\cdot,E_0)\not\equiv0.
\end{equation}
Then $f_*$ is entire in $z$ and satisfies \eqref{e6:harper} at $E_0$.

\smallskip
\noindent\textit{Step 4. The Fourier coefficients at the exceptional energy.}
To apply Step~2 to $f_*$, it remains to verify \eqref{e6:expansions} at
$E_0$. So far the convergence in Step~3 is uniform only on compact sets.
We replace the conditions at infinity by the vanishing of Laurent
coefficients. These can be tested on fixed circles by Cauchy's formula
and hence continued in $E$. To keep the circles fixed we first
construct bases on two half-planes independent of $E$ near $E_0$.

Consider the upper end. Translation by $h$ rotates $w=e^{iz}$
by $\zeta=e^{ih}$ and leaves $Z=e^{icz}$ unchanged. We use $w$
to construct the solutions and $Z$ afterwards to read off their
periodic coefficients. Passing first to the quotient of consecutive
values reduces the construction to a fixed point problem near $w=0$.
For a nonvanishing solution $u$ the quotient $R(z)=u(z+h)/u(z)$ satisfies
\[
 R(z)+\frac{1}{R(z-h)}=2E-w-w^{-1}.
\]
The quotients of the two upper exponentials in \eqref{e6:bases} are
$-\zeta w$ and $-1/w$. We thus look for
$R_-=-a(w)/w$ and $R_+=-\zeta wb_*(w)$. Substitution gives
\begin{equation}\label{e6:quotients}
 \begin{aligned}
 a(w)&=1-2Ew+w^2-\frac{\zeta^{-1}w^2}{a(\zeta^{-1}w)},\\
 \frac{1}{b_*(\zeta^{-1}w)}&=1-2Ew+w^2-\zeta w^2 b_*(w).
 \end{aligned}
\end{equation}
Replacing $w$ by $\zeta w$ in the second equation gives the second
fixed point map explicitly,
\[
 b_*(w)=\big(1-2E\zeta w+\zeta^2w^2-\zeta^3w^2b_*(\zeta w)\big)^{-1}.
\]
On the closed ball $\|u-1\|_\infty\le1/2$ in the disk algebra of
$|w|\le r_0$, each of the two maps so obtained is $1+O(r_0)$ and has
Lipschitz constant $O(r_0^2)$, uniformly for $E$ close to $E_0$.
For $r_0$ small enough both are contractions of this ball into itself.
Iteration starting from $1$ gives fixed points holomorphic in $w$ and $E$.

It remains to recover the solutions from the quotients. Multiplying
a model exponential by $e^{u(z)}$ adds $u(z+h)-u(z)$ to the logarithm
of its quotient. On the mode $w^l$ this difference acts by $\zeta^l-1$,
which vanishes precisely when $q\mid l$. For these modes a factor
linear in $z$ supplies the missing difference. Write
$\sum_{l\ge1}c_lw^l$ for the logarithm of $a$ or $b_*$ vanishing
at zero and set
\begin{equation}\label{e6:correction}
 u(z)\coloneqq \sum_{\substack{l\ge1\\q\nmid l}}
            \frac{c_lw^l}{\zeta^l-1}
       +\frac zh\sum_{\substack{l\ge1\\q\mid l}} c_lw^l.
\end{equation}
The nonzero denominators are bounded away from zero. For any smaller
disk in $w$ the coefficients of the two logarithms satisfy uniform
Cauchy estimates for $E$ in a compact neighborhood of $E_0$. Thus
the series converge locally uniformly and, for bounded real parts,
$u(z)=O(|w|+|z|\,|w|^q)=o(1)$ as $\operatorname{Im}z\to+\infty$,
uniformly in $E$. For $q\mid l$
the monomial $w^l$ is unchanged under the shift by $h$, while $z/h$
increases by one. Hence
\[
 u(z+h)-u(z)=\sum_{l\ge1}c_lw^l.
\]
Multiplying each upper exponential in \eqref{e6:bases} by the
corresponding $e^{u(z)}$ gives nonvanishing solutions $u_\pm$ with the
prescribed quotients $R_\pm$. Since
$|R_+/R_-|\le3|w|^2<1$ for small $r_0$, we have
\[
 \det\begin{pmatrix}u_+(z)&u_-(z)\\u_+(z+h)&u_-(z+h)\end{pmatrix}
 =u_+(z)u_-(z)(R_-(z)-R_+(z))\ne0.
\]
Shifting by $-h$ gives the same conclusion for the values at $z,z-h$.
The functions $-u_\pm(2\pi-z)$ give a lower basis. By Step~1 these
solutions agree with the canonical ones up to $h$-periodic factors
tending to one at the corresponding end.

Expanding $f^\circ$ in these bases yields $h$-periodic coefficients
holomorphic in $z$ and $E$, by inversion of the above matrices. Each
coefficient $a^\circ$ defines a holomorphic function on a fixed punctured
disk in the variable $w_*=Z$ at the upper end and $w_*=Z^{-1}$ at the
lower end. For $r_*>0$ sufficiently small the Laurent coefficients
\begin{equation}\label{e6:integral}
 a_l^\circ(E)=\frac1{2\pi i}
 \int_{|w_*|=r_*} a^\circ(w_*,E)w_*^{-l-1}\,dw_*
\end{equation}
are holomorphic near $E_0$. By \eqref{e6:expansions} they vanish for
$l<0$ at every generic energy. For the coefficient of $g_-$ the same
holds for $l=0$. The identity theorem shows that all these coefficients
vanish also at $E_0$. Thus $f_*$ satisfies \eqref{e6:expansions}.

By Step~2 the lower plus constant $C^\circ(E_0)$ of $f_*$ is nonzero.
Since $C^\circ(E)=(E-E_0)^{-\nu_0}$ for generic $E$, holomorphy and
nonvanishing at $E_0$ force $\nu_0=0$. This proves that the normalized
solution extends holomorphically across $E_0$. Formula \eqref{e6:integral}
gives the holomorphy of the leading coefficients as well. By compactness
we may shrink to a symmetric neighborhood of $[-2,2]$ so that $A$
has no zeros there. The reflection identities extend to this neighborhood
by the identity theorem.

We record a uniformity consequence. In the bases just constructed, the
coefficients of the normalized solution on $|w_*|=r_*$ are bounded
uniformly for $E$ in a smaller closed disk about $E_0$. Their Taylor
series have uniform remainder estimates on $|w_*|\le r_*/2$, by
\eqref{e6:integral}. Together with the estimates for \eqref{e6:correction}
this proves that \eqref{e6:expansions} and \eqref{e6:bases} hold in
these bases locally uniformly in $E$.
\end{proof}

\subsection{The flux identity and the two phase inequalities}

The next calculation converts an estimate of moduli into an estimate
of phase velocities. We need both $\varphi'-\vartheta'>0$ and
$\varphi'+\vartheta'>0$, where $\varphi$ is the argument of $B$.
The two combinations below produce the ratios $B/(A-1)$ and
$B/(A+1)$. The flux identity will give their moduli on the real
axis and their first variations in the imaginary direction. The
Cauchy--Riemann equations then give the two derivatives of the
arguments along the real axis.

From now on $C=1$. For $\epsilon\in\{1,-1\}$, define
\[
 v_\epsilon(w,E)\coloneqq f(\pi+iw,E)+\epsilon f(\pi-iw,E),\qquad
 a_\epsilon(E)\coloneqq A(E)-\epsilon .
\]
Then $v_\epsilon(-w,E)=\epsilon v_\epsilon(w,E)$. Since
$\cos(\pi\pm iw)=-\cosh w$, by \eqref{e6:harper} we have
\begin{equation}\label{e6:vertical}
 v_\epsilon(w+ih,E)+v_\epsilon(w-ih,E)
       =2(E+\cosh w)v_\epsilon(w,E).
\end{equation}
It follows from \eqref{e6:expansions} and \eqref{e6:bases} that,
as $\operatorname{Re}w\to+\infty$ with $\operatorname{Im}w$ bounded,
\begin{equation}\label{e6:verticalexp}
 v_\epsilon(w,E)
 =i e^{-w/2}\left[(a_\epsilon+o(1))e^{-iw^2/(2h)}
                        +(B+o(1))e^{iw^2/(2h)}\right].
\end{equation}
Indeed, the leading coefficients of $f_+(\pi+iw)$ and $g_+(\pi-iw)$
have factors $e^{i\pi/2}=i$ and $e^{-i\pi/2}=-i$, respectively.
Thus the first coefficient in brackets is $A-\epsilon C+o(1)$.
The coefficient of $g_-(\pi-iw)$ is $O(e^{-c\operatorname{Re}w})$,
which is absorbed into the second $o(1)$. By parity,
$v_\epsilon(\cdot,E)\in L^2(\RR)$. More precisely, for $w\in\RR$
we have $|v_\epsilon(w,E)|\le C e^{-|w|/2}$ locally uniformly in $E$,
by the last assertion in the proof of Lemma~\ref{l6:regular} and
continuity on bounded intervals in $w$. Hence the $L^2$ norm is
continuous in $E$ by dominated convergence.

\begin{lemma}[Flux and phase speed]\label{l6:flux}
For complex $E$ in a neighborhood of $[-2,2]$, we have
\begin{equation}\label{e6:flux}
 2\operatorname{Im}E\,\|v_\epsilon(\cdot,E)\|_2^2
       =h\left(|A(E)-\epsilon|^2-|B(E)|^2\right).
\end{equation}
For $E\in[-2,2]$, $A=-i\tau$ with $\tau>0$ and $|B|^2=1+\tau^2$.
Let $\varphi$ be a continuous argument of $B$ and put
$\vartheta\coloneqq \arctan\tau$. Then
\begin{equation}\label{e6:speed}
 \varphi'(E)>|\vartheta'(E)|.
\end{equation}
\end{lemma}

\begin{proof}
\textit{Step 1.} To express the integral of $|v_\epsilon|^2$ in terms of
the coefficients at infinity, we use a discrete Wronskian. Pairing the equation with its complex conjugate
cancels the potential and leaves the factor $E-\overline E$.
Fix $E$ and $\epsilon$. Write $v(w)=v_\epsilon(w,E)$,
$v^*(w)=\overline{v(\bar w)}$ and define
\[
 J_0(w)\coloneqq v^*(w)v(w+ih)-v^*(w+ih)v(w).
\]
Notice that $v^*$ satisfies \eqref{e6:vertical} with $E$ replaced by
$\overline E$. Thus
\[
 \begin{aligned}
 J_0(w)-J_0(w-ih)
 &=v^*(w)\big(v(w+ih)+v(w-ih)\big)\\
 &\quad-v(w)\big(v^*(w+ih)+v^*(w-ih)\big)\\
 &=4i\operatorname{Im}E\,v^*(w)v(w).
 \end{aligned}
\]
Integrate over $[-R,R]$. Since $J_0$ is entire, the integral on the
left equals $i\int_0^h(J_0(R-it)-J_0(-R-it))\,dt$. By parity,
$J_0(-R-it)=-J_0(R-i(h-t))$. Consequently
\begin{equation}\label{e6:rectangle}
 4i\operatorname{Im}E\int_{-R}^{R}|v(w)|^2\,dw
     =2i\int_0^h J_0(R-it)\,dt .
\end{equation}

\smallskip
\noindent\textit{Step 2.} On the vertical side of the rectangle the
two oscillatory terms in \eqref{e6:verticalexp} can grow at different
rates. We keep the products together to find the two terms that
survive integration and to control the others near the endpoints.
Put $w=R-it$ with $0\le t\le h$. Inserting
\eqref{e6:verticalexp} into the product $v^*(w)v(w+ih)$, the factor
in front of $|a_\epsilon|^2$ is
\[
 e^{-w-ih/2}\exp\left(\frac{i}{2h}\big(w^2-(w+ih)^2\big)\right)=1 .
\]
In the product $v^*(w+ih)v(w)$ the factor in front of $|B|^2$ is
the same. Indeed, the two oscillatory factors $e^{\pm iw^2/(2h)}$
have moduli $e^{\pm Rt/h}$ at $w=R-it$ and $e^{\mp R(h-t)/h}$ at
$w+ih$. Including the common factor $e^{-R}$, the other three
products have moduli $e^{-2R}$, $e^{-2Rt/h}$ and $e^{-2R(h-t)/h}$
before multiplication by the bounded coefficients. Hence $J_0(R-it)$ is uniformly bounded on
$[0,h]$, and for $0<t<h$,
\[
 \lim_{R\to\infty} J_0(R-it)=|a_\epsilon|^2-|B|^2.
\]
Now \eqref{e6:flux} follows from \eqref{e6:rectangle} by dominated
convergence.

\smallskip
\noindent\textit{Step 3.} Fix $E\in[-2,2]$. Taking $\epsilon=1,-1$
in \eqref{e6:flux} gives $|A-1|=|A+1|=|B|$. Hence
$\operatorname{Re}A=0$. By \eqref{e6:zero} and Lemma~\ref{l6:regular},
$A=-i\tau$ with $\tau>0$. Consequently $|B|^2=1+\tau^2$.

To obtain a speed estimate we now approach the real interval from
above. Put $S_\epsilon\coloneqq B/(A-\epsilon)$ for each $\epsilon$. This function
is holomorphic near $[-2,2]$ and has modulus one on the interval.
Applying the Cauchy--Riemann equations to a local logarithm gives
\[
 \frac{d}{dE}\arg S_\epsilon(E)
  =-\left.\frac{\partial}{\partial\nu}
               \log|S_\epsilon(E+i\nu)|\right|_{\nu=0}.
\]
Since $|S_\epsilon(E)|=1$, the last derivative equals the negative
of half the normal derivative of $|S_\epsilon|^2$. By
\eqref{e6:flux} at $E+i\nu$ and continuity of the $L^2$ norm,
\begin{equation}\label{e6:phase}
 \frac{d}{dE}\arg S_\epsilon(E)
 =\lim_{\nu\downarrow0}\frac{1-|S_\epsilon(E+i\nu)|^2}{2\nu}
 =\frac{\|v_\epsilon(\cdot,E)\|_2^2}{h|a_\epsilon(E)|^2}>0.
\end{equation}
To see the strict inequality, suppose $v_\epsilon(\cdot,E)\equiv0$.
Multiplying \eqref{e6:verticalexp} by $-ie^{w/2+iw^2/(2h)}$ along the
positive real axis gives $a_\epsilon+B e^{iw^2/h}=o(1)$. Taking
$w=\sqrt{2k\pi h}$ and $w=\sqrt{(2k+1)\pi h}$ and letting $k\to\infty$,
we obtain $a_\epsilon+B=a_\epsilon-B=0$, a contradiction.

Finally, $-i\tau-1=-\sqrt{1+\tau^2}\,e^{i\vartheta}$ and
$-i\tau+1=\sqrt{1+\tau^2}\,e^{-i\vartheta}$. Thus \eqref{e6:phase} gives
\[
 \varphi'(E)-\epsilon\vartheta'(E)
 =\frac{\|v_\epsilon(\cdot,E)\|_2^2}{h(1+\tau(E)^2)}>0
 \qquad(\epsilon=1,-1).
\]
Taking both signs proves \eqref{e6:speed}.
\end{proof}

\subsection{Constructing the energy curve and recovering the trace}

\begin{proof}[Completion of the proof of Lemma~\ref{f:curve}]
\textit{Step 1. We construct the curve and prove \eqref{f:energySpeed}.}
We need a real lift $Y$ satisfying $s=e^{-iY}$ and $Y(0)=-\omega/2$. Eliminating $D_1$ by reflection expresses this lift as a
difference of phases at $E$ and $-E$. On differentiation the two
phase velocities add, giving the factor two in \eqref{f:energySpeed}.
By \eqref{e6:reflection} and Lemma~\ref{l6:flux}, $D_1(E)\ne0$ for all
$E\in[-2,2]$. Recalling that $s=-D_1/B$ and $A=-i\tau$, we have
\begin{equation}\label{e6:s}
 \tau(-E)=\tau(E)^{-1},\qquad
 s(E)=e^{i\pi^2/h}A(E)\frac{B(-E)}{B(E)},\qquad |s(E)|=1.
\end{equation}
Indeed,
\[
 |s(E)|^2=\tau(E)^2\,\frac{1+\tau(-E)^2}{1+\tau(E)^2}=1.
\]
Since $B$ is holomorphic and nonzero on $[-2,2]$, it has no zeros
in a sufficiently small simply connected neighborhood of this interval.
Thus its
continuous argument $\varphi$ is real analytic on this interval.
By $\pi^2/h=\pi/2+\omega/2$, we may take
\begin{equation}\label{e6:y}
 Y(E)\coloneqq -\frac{\omega}{2}+\varphi(E)-\varphi(-E),\qquad s(E)=e^{-iY(E)}.
\end{equation}
In particular $Y(0)=-\omega/2$ and $\tau(0)=1$. The first equality in
\eqref{e6:s} implies $\vartheta(-E)=\pi/2-\vartheta(E)$ and hence
$\vartheta'(-E)=\vartheta'(E)$. It follows from \eqref{e6:speed} that
\[
 Y'(E)=\varphi'(E)+\varphi'(-E)
      >|\vartheta'(E)|+|\vartheta'(-E)|=2|\vartheta'(E)|.
\]
This proves \eqref{f:energySpeed}.

\smallskip
\noindent\textit{Step 2. We prove \eqref{f:recover}.}
It remains to identify the trace along this curve. We first recover
the translation matrix from the two asymptotic expansions at a fixed
$E\in[-2,2]$. This will also verify its form at the exceptional
energies of Section~6.1. We then use $qh=2\pi p$ to compare the
two products. To form the translation matrix we need an invertible
$\mathcal F$. For any
solution $u$ write $[u](z)=(u(z),u(z-h))$ and let $U_+$ and $U_-$
be the matrices with rows $[f_+],[f_-]$ and $[g_+],[g_-]$, respectively,
using the bases of Step~4 of Lemma~\ref{l6:regular}. At the two ends,
respectively, write $\mathcal F=C_\pm U_\pm$. Since
$Z(2\pi-z)=\rho Z^{-1}$ and $g_\pm(z)=-f_\pm(2\pi-z)$, we have
\[
 \begin{aligned}
 C_+&=\begin{pmatrix}
 A+O(Z)&B+O(Z)\\
 -1+O(Z)&-\rho^{-1}D_1Z+O(Z^2)
 \end{pmatrix}
 &&(Z\to0),\\
 C_-&=\begin{pmatrix}
 1+O(Z^{-1})&D_1Z^{-1}+O(Z^{-2})\\
 -A+O(Z^{-1})&-B+O(Z^{-1})
 \end{pmatrix}
 &&(Z\to\infty).
 \end{aligned}
\]
By \eqref{e6:bases}, $\det U_+\to1$ and $\det U_-\to-1$.
For example, $f_+f_-=e^{iz}(1+o(1))$ and
$f_+(z-h)/f_+(z)=-e^{-iz}(1+o(1))$, whereas
$f_-(z-h)/f_-(z)=O(e^{iz})$ at the upper end. At the lower end
reflection interchanges the columns, so
$\det U_-(z)=-\det U_+(2\pi-z+h)$. Thus $\det\mathcal F\to B$ at
both ends. Periodicity reduces boundedness to a single strip of width
$h$, so Liouville's theorem gives $\det\mathcal F\equiv B\ne0$ by
Lemma~\ref{l6:flux}.

Put $N(Z)=\mathcal F(z+2\pi)\mathcal F(z)^{-1}$. By the transfer
relation this product is $h$-periodic in $z$, so that $N$ is holomorphic
on $\mathbb C\setminus\{0\}$ with determinant one. To determine $N$
we need its principal parts at $0$ and $\infty$ and the constant terms
of three entries. The determinant then fixes the fourth. Translation by $2\pi$
multiplies the two model exponentials at either end by $-Z$ and
$-Z^{-1}$, respectively. Dividing the translated solutions by these
$h$-periodic factors and applying the Wronskian argument in Step~1
of Lemma~\ref{l6:regular} gives, with $\delta_+=Z$ and $\delta_-=Z^{-1}$,
\[
 U_\pm(z+2\pi)=
 \operatorname{diag}\big(-Z(1+O(\delta_\pm)),
                         -Z^{-1}(1+O(\delta_\pm))\big)U_\pm(z).
\]
Denote the diagonal matrices above by $D_\pm(z)$. We have
$N(Z)=C_\pm(z+2\pi)D_\pm(z)C_\pm(z)^{-1}$. Near zero only the second
diagonal entry can produce a pole. Near infinity only the first can
do so. With $e_1,e_2$ the standard column vectors, the corresponding
rows of the inverse matrices are
\[
 \begin{aligned}
 e_2^{\mathsf t}C_+^{-1}
   &=B^{-1}(1,A)+O(Z) &&(Z\to0),\\
 e_1^{\mathsf t}C_-^{-1}
   &=\big(1+O(Z^{-1}),(D_1/B)Z^{-1}+O(Z^{-2})\big) &&(Z\to\infty).
 \end{aligned}
\]
Multiplying by the corresponding columns of $C_\pm(z+2\pi)D_\pm(z)$
gives the principal parts and the limits of the bounded entries,
\[
 \begin{aligned}
 N(Z)&=\begin{pmatrix}
 -Z^{-1}+O(1)&-A Z^{-1}+O(1)\\
 D_1/B+O(Z)&A D_1/B+O(Z)
 \end{pmatrix} &&(Z\to0),\\
 N(Z)&=\begin{pmatrix}
 -Z+O(1)&-D_1/B+O(Z^{-1})\\
 A Z+O(1)&A D_1/B+O(Z^{-1})
 \end{pmatrix} &&(Z\to\infty).
 \end{aligned}
\]
Indeed, at zero the lower right entry of $C_+(z+2\pi)$ is
$-D_1 Z+O(Z^2)$. Its product with the second diagonal entry of $D_+$
tends to $D_1$, giving the limiting bottom row $D_1(1,A)/B$.
At infinity the first column of $C_-(z+2\pi)D_-(z)$ is
$Z(-1,A)^{\mathsf t}+O(1)$. The term $(D_1/B)Z^{-1}$ in the inverse
therefore gives the limiting right column $(D_1/B)(-1,A)^{\mathsf t}$.
After subtraction of the principal parts, the remainder is holomorphic
on the Riemann sphere and hence constant. With $t=-A$ and $s=-D_1/B$
this yields
\[
 N(Z)=\begin{pmatrix}
 a-Z-Z^{-1}&s+tZ^{-1}\\ -s-tZ&st
 \end{pmatrix},\qquad
 a=\frac{1-s^2-t^2}{st},
\]
where the last equality follows from $\det N=1$ and $st\ne0$.
By Step~1 and Section~6.1, $N=M_{Y(E),\tau(E)}$.

We can now compare the two periods. Translation through $2\pi p$
acts on the rows of $\mathcal F$, while the $q$ steps of length $h$
act on its columns. Equality of the two displacements therefore
gives a conjugacy of the products.

Write $M=M_{Y(E),\tau(E)}$. Since $Z(z+2\pi)=\rho Z(z)$, iteration
of \eqref{e6:mono} and the transfer matrix relation gives
\begin{equation}\label{e6:products}
 \begin{aligned}
 \mathcal F(z+2\pi p)&=M(\rho^{p-1}Z)\cdots M(Z)\mathcal F(z),\\
 \mathcal F(z+qh)&=\mathcal F(z)
       \big(A_{2E}(z+(q-1)h)\cdots A_{2E}(z)\big)^{\mathsf t}.
 \end{aligned}
\end{equation}
As $2\pi p=qh$ and $\mathcal F(z)$ is invertible, the first product
is conjugate to the transpose of the second one. Taking traces and using
$Z^p=e^{iqz}$, we deduce from \eqref{f:traceM} and \eqref{f:Ch} that
\[
 \mathcal P(Y(E),\tau(E))-2\cos(qz)=P_{p/q}(2E)-2\cos(qz).
\]
Since $E$ was arbitrary, this proves \eqref{f:recover} on the whole
interval $[-2,2]$.
\end{proof}

Lemmas~\ref{f:angular} and~\ref{f:curve} are now proved. Section~4.5 gives
Theorem~\ref{f:finite}, and Sections~4.2 and~\ref{sec:ordering} give
Theorem~\ref{th:heights}. This completes the proofs of
Theorems~\ref{th:tail} and~\ref{th:local} in Section~3 and of
Theorem~\ref{th:dry} in Section~\ref{sec:ordering}.

\begingroup
\small\raggedright
\newcommand{\authoraddress}[3]{%
  \par\addvspace{10pt}\noindent
  \begin{minipage}{\linewidth}
  \raggedright\small
  {\scshape (#1) #2\par}
  \textit{Email address:}\enspace\href{mailto:#3}{\texttt{#3}}
  \end{minipage}\par}
\newcommand{\tsinghuaaddress}{Department of Mathematical Sciences, Tsinghua University,\\
  Beijing 100084, P.~R. China.}
\authoraddress{W.Y. Liu}{\tsinghuaaddress}{liu-wy25@mails.tsinghua.edu.cn}
\authoraddress{Y. Lv}{School of Mathematics and Statistics, Beijing Institute of Technology,\\
  Beijing 100081, China.}{3120256207@bit.edu.cn}
\authoraddress{Y.H. Qu}{\tsinghuaaddress}{yhqu@tsinghua.edu.cn}
\authoraddress{P.Y. Wang}{\tsinghuaaddress}{py-wang24@mails.tsinghua.edu.cn}
\endgroup
\end{document}